\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=26mm,bottom=26mm,left=25mm,right=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usepackage{microtype,booktabs,graphicx,array,longtable}
\usepackage[svgnames]{xcolor}
\usepackage{titlesec,fancyhdr,enumitem}
\usepackage{bm}
\usepackage[round,authoryear]{natbib}
\usepackage[unicode=true,colorlinks,linkcolor=SteelBlue,citecolor=Teal,urlcolor=Teal,
  bookmarksnumbered=true,breaklinks]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143953}
\definecolor{accent}{HTML}{046F70}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\large\sffamily\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titleformat{\part}[display]{\normalfont\Large\sffamily\bfseries\color{ink}}
    {\normalsize\color{accent}PART \thepart}{.2em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .25ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .2ex}{.55ex}
\titlespacing*{\part}{0pt}{1ex}{2ex}

\usetikzlibrary{arrows.meta}
\definecolor{graphblue}{HTML}{174C6D}
\definecolor{graphrust}{HTML}{98451F}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{keywords}{\par\smallskip\noindent\small\textbf{Keywords.} }{\par}
\author{Chengzong Zhang\\{\small Nanjing University, Nanjing, China}}
\date{\small Research preprint}
\title{The Critical Sampling Exponent for Fixed-Step\\Gradient Descent in Rank-One Matrix Completion}
\hypersetup{pdfauthor={Chengzong Zhang},pdftitle={The Critical Sampling Exponent for Fixed-Step Gradient Descent in Rank-One Matrix Completion},pdfsubject={Random initialization and recovery on a fixed observation graph}}
\newcommand{\vx}{\bm{x}}
\newcommand{\xs}{\vx^\star}
\newcommand{\Ms}{\bm{M}^\star}
\newcommand{\xt}[1]{\vx^{(#1)}}
\newcommand{\Adj}{\bm{A}}
\newcommand{\obs}{\mathcal P_\Omega}
\newcommand{\miss}{\mathcal P_{\Omega_{\mathrm{miss}}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\id}{\bm I}
\newcommand{\D}[1]{\bm D_{#1}}
\newcommand{\tr}{^{\top}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\vX}{\bm X}
\newcommand{\vU}{\bm U}
\newcommand{\vV}{\bm V}

\newcommand{\cP}{\bm P}
\newcommand{\cM}{\bm M}
\newcommand{\cJ}{\bm J}
\newcommand{\Del}{\bm\Delta}

\newcommand{\law}{\exp(-n^{1-o(1)})}
\newenvironment{namedproof}[1]{\renewcommand{\proofname}{#1}\begin{proof}}{\end{proof}}
\allowdisplaybreaks[2]
\newcommand{\appref}[2]{\ref{#1}}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
How many more entries does gradient descent need than suffice to
identify a rank-one matrix? We draw the truth and initialization independently from the unit sphere
and reuse one Bernoulli sample of off-diagonal pairs. At sampling probability $2\log n/n$,
the observed products identify the factor up to sign with high probability.
Yet for every fixed step size in $(0,1/64]$ in our normalization,
the iterates diverge and their largest absolute cosine with the truth
over all time tends to zero in probability. For each such step we
determine the critical exponent in $np=(\log n)^\gamma$.
Below two the probability of ever reaching factor error $1/(100n)$
tends to zero. Above two recovery takes $O(\log n)$ steps followed
by geometric convergence with high probability. The endpoint remains
open. The lower bound tracks a local instability that concentrates
the iterates on a small set of vertices. The upper bound controls
the same neighborhood energies by matching auxiliary trajectories
at the end of the initial period of weak alignment.
\end{abstract}

\section{Introduction}
Suppose we observe products $x_i^\star x_j^\star$ along the edges of
a graph. On a triangle, the three products determine
\[
 (x_i^\star)^2=\frac{(x_i^\star x_j^\star)(x_i^\star x_k^\star)}
                         {x_j^\star x_k^\star}.
\]
For nonzero coordinates, an odd cycle gives the same information by
alternating multiplication and division. Connectivity then determines
all coordinates up to one common sign \citep[Lemmas 9--10]{workers}.
For independent edges with probability $p=2\log n/n$, both graph
properties hold with high probability. A simple reconstruction procedure
therefore succeeds using about $n\log n$ observed products.

Classical recovery guarantees concern convex relaxation
\citep{crecht,ctao,incoherent}, spectral methods \citep{kes}, or alternating minimization
\citep{jain,gamarnik}. Here we fit the observed products directly by
minimizing the squared residuals over a single factor. Analyses of gradient descent (GD) for completion
often start with a direction extracted from the observations
\citep{spectral} or a small initial norm \citep{kim,fattahi}.
Suppose instead that we know the norm exactly and draw the initial
direction uniformly and independently of the data. The expected squared
cosine with the true direction is then $1/n$. We ask the following question.
\begin{center}
\emph{How many more observations does fixed-step GD need than suffice for identification?}
\end{center}

\paragraph{The sampling exponent.}
We take the truth uniform on the unit sphere and reuse a single sample
of unordered off-diagonal pairs. Write $d=np$. For each fixed $0<\eta\le1/64$ on
the loss in \eqref{eq:loss}, the critical exponent in $d=(\log n)^\gamma$
is two. At every fixed $\gamma>2$, GD recovers the factor up to sign
in logarithmic time and then converges geometrically. For $1\le\gamma<2$
the norm diverges and even the best normalized iterate has vanishing
absolute correlation with the truth. These conclusions hold with high
probability. At $d=2\log n$ both divergence and loss of direction hold for
every fixed step in $(0,1/64]$. Thus adding a growing power of
$\log n$ to the identification scale can still leave GD unable to
recover a direction. The case $d=C(\log n)^2$ remains open.

\paragraph{Why does GD fail?}
A large norm alone would leave open the possibility of learning the
direction. A separate explanation for failure in completion is convergence
to a bad local optimum, as can happen under semi-random sampling
\citep{cheng}. Here the sampling is independent and the trajectory
escapes to infinity. We show that a small set of vertices eventually carries
almost all the squared mass of every subsequent iterate. Before this
happens, the sign symmetry of the initial coordinates prevents even
the best linear combination of the early iterates from recovering the
signal. The distinction matters for prediction. Every unscaled iterate
performs worse than zero on the unobserved pairs, and allowing a
different time and scale for each column improves on zero by at most
a vanishing amount in squared Frobenius error.

\paragraph{How does the sample size enter the proof?}
The multiplier of a coordinate depends on the current squared mass
of its observed neighbors. Below the critical exponent, many individually
small deviations can grow together and make this multiplier large
before the trajectory aligns with the truth. Above it, controlling all
neighborhoods requires accounting for the reuse of the very edges
that generated the iterates. Our comparison deletes one row and adjusts
the auxiliary initialization to match the signal projection at the end
of the weakly aligned phase. Sections~\ref{sec:analysis}--\ref{sec:rec} follow the local instability,
its consequences for learning the direction, and the recovery mechanism.

\paragraph{Two initialization assumptions: scale and alignment.}
Two closely related convergence results use small initialization
\citep{kim,fattahi}. The distinction is consequential
because rescaling the factor by $r$ multiplies the fitted term of the
gradient by $r^3$ and its data term by $r$. Our divergence proof
extends to every fixed initial radius in $(0,1]$ with constants depending
on the radius. It does not apply uniformly to vanishing radii.
There is a second distinction for a single search column.
Condition~1 of \citet{fattahi} requires
$|\langle\xt0/\|\xt0\|_2,\xs\rangle|\ge c$ for a fixed $c>0$.
An independent uniform direction meets this condition with probability
at most $1/(nc^2)$ by the second moment bound. Their Gaussian
sufficient condition in Lemma~1 uses many columns.

\paragraph{Development of the argument.}
A preliminary version of this work \citep{zhang2026} gave the separation
at $d=2\log n$ and introduced the bridge and centers. Extending the
argument to every power below two requires tracking longer
branches. We control their response relative to the growing center.
A two-step estimate then keeps the mass localized forever. On the
recovery side, terminal matching replaces the earlier high-density
comparison. Appendix~\ref{ap:literature} records the earlier bounds.
All proofs needed here are included.

\section{Problem setup and main results}\label{sec:model}\label{sec:main}
\subsection{Observations and iteration}
Let $\xs$ and $\xt0$ be independent and uniform on $\mathbb S^{n-1}$. Independently of these vectors, draw a graph $G=([n],E)$ with independent Bernoulli$(p)$ edges ($0<p\le1$) on unordered pairs of distinct vertices. There are no self-loops. The graph is drawn once. Put $\ell=\log n$ and $d=np$, with natural logarithms throughout. High probability means probability tending to one under this joint law along the specified sequence of densities.

Write $\Adj$ for the adjacency matrix and $m=|E|$ for the sample count. Set $\Ms=\xs(\xs)\tr$ and let $\Omega$ contain both orientations of each edge. The observation is $\bm Y=\obs(\Ms)$, where $\obs$ sets entries outside $\Omega$ to zero. The expected degree is $(n-1)p$.

We follow the factor notation of \citet[Section 2]{kim}. With unordered edges our loss and gradient are
\begin{align}
 f(\vx)&=\frac1{4p}\sum_{\{i,j\}\in E}(x_ix_j-M^\star_{ij})^2
 =\frac1{8p}\|\obs(\vx\vx\tr-\Ms)\|_{\F}^2,\label{eq:loss}\\
 \nabla f(\vx)&=\frac1{2p}\obs(\vx\vx\tr-\Ms)\vx .\nonumber
\end{align}
Indeed an incident edge contributes $(x_ix_j-M^\star_{ij})x_j/(2p)$ at $i$. We use $\xt{t+1}=\xt t-\eta\nabla f(\xt t)$ with fixed $0<\eta\le1/64$. Writing $h=\eta/2$ and $j\sim i$ for adjacency gives
\begin{equation}\label{eq:update}
 x_i^{(t+1)}=\left(1-\frac hp\sum_{j\sim i}(x_j^{(t)})^2\right)x_i^{(t)}
 +\frac hp x_i^\star\sum_{j\sim i}x_j^\star x_j^{(t)}.
\end{equation}
The equivalent step for the symmetric Frobenius loss with prefactor $1/(4p)$ is $h=\eta/2$. 

\paragraph{Performance criteria.}
For $\Omega_{\mathrm{miss}}=\{(i,j):i\ne j,\ A_{ij}=0\}$ define
\begin{align*}
 e_t&=\dist(\xt t,\xs)=\min_{\sigma=\pm1}\|\xt t-\sigma\xs\|_2,\\
 \bm R^{(t)}&=\xt t(\xt t)\tr-\Ms,\qquad
 f_t^{\mathrm{mat}}=\|\bm R^{(t)}\|_{\F},\qquad u_t^{\mathrm{miss}}=\|\miss(\bm R^{(t)})\|_{\F}.
\end{align*}
The zero estimates have errors $1,1,\|\miss(\Ms)\|_{\F}\le1$, respectively. Both matrix errors count both orientations, and the missing-entry error excludes the diagonal. The operator norm is $\|\cdot\|_{\op}$.

Put $r_n^{\mathrm{tar}}=1/(100n)$ and $T_n=\lceil40\ell/h\rceil$. A hit means $e_t\le r_n^{\mathrm{tar}}$ for some integer $t\ge0$. Recovery means that for one sign $\sigma$,
\begin{equation}\label{eq:recover}
 \|\xt{T_n}-\sigma\xs\|_2\le r_n^{\mathrm{tar}},\qquad
 \|\xt{t+1}-\sigma\xs\|_2\le(1-\eta/4)\|\xt t-\sigma\xs\|_2\quad(t\ge T_n).
\end{equation}

The sign in \eqref{eq:recover} may depend on the trajectory. The update uses no clipping, normalization, restart or resampling.

\begin{table}[htbp]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Rank-one guarantees, with $\mu=n\|\xs\|_\infty^2$ and $\ell=\log n$.
The first two masks include diagonal entries. Ordered entries in row three
are sampled independently before symmetrization. Our mask omits
the diagonal. Bounds are sufficient conditions in the respective models.}\label{tab:starts}
\begin{tabular}{@{}p{.225\linewidth}p{.201\linewidth}p{.135\linewidth}p{.183\linewidth}p{.17\linewidth}@{}}
\toprule
Work & Start & Mask & $np$ & Outcome\\\midrule
\citet{spectral} & Spectral & Symmetric & $\gtrsim\mu^3\ell^3$ & Convergence\\
\citet{kim} & Small Gaussian & Symmetric & $\gtrsim\mu^5\ell^{22}$ & Basin entry\\
\citet{fattahi} & Small, aligned & Ordered & $\gtrsim\mu^4\ell^8$ & Convergence\\
This paper & Haar, unit & Symmetric & $[\ell/2,\ell^{2-\epsilon}]$ & Divergence and direction loss\\
 & & & $\ge K\ell^2\log\ell$ & Recovery\\
\bottomrule
\end{tabular}
\par\smallskip
Here $0<\epsilon<1$ is fixed.
For further assumptions see Appendix~\ref{ap:literature}.
\end{table}

\subsection{Critical sampling exponent}
For nonzero
$\vx$ let $\operatorname{corr}(\vx)=|\langle\vx,\xs\rangle|/\|\vx\|_2$,
with $\operatorname{corr}(\bm0)=0$.

\begin{theorem}[Critical sampling exponent]\label{thm:main}
Fix $0<\eta\le1/64$ and $\gamma\in\mathbb R$. Set $d=\ell^\gamma$ for all sufficiently large $n$, so $p=d/n\le1$.
If $\gamma<2$, the probability of ever hitting the target tends to zero.
If $\gamma>2$, recovery in \eqref{eq:recover} holds with high probability.
Moreover, for $1\le\gamma<2$,
$\sup_{t\ge0}\operatorname{corr}(\xt t)\to0$ in probability and,
with high probability, $\|\xt t\|_2\to\infty$ as $t\to\infty$ and
$\inf_{t\ge0}\min\{e_t,f_t^{\mathrm{mat}},u_t^{\mathrm{miss}}\}>1$.
\end{theorem}

By comparison, for any fixed $\delta>0$, the data identify the factor up to sign among all real factors with high probability when $d\ge(1+\delta)\ell$. When $d\le(1-\delta)\ell$ there is ambiguity even among unit vectors, with high probability. Appendix~\appref{sec:id}{A} proves both statements. Table~\ref{tab:results} compares the two questions. Since $\EE m=(n-1)d/2$, the exponents one and two refer to powers of $\log n$ multiplying a linear sample count.

\begin{table}[htbp]
\centering\small
\caption{Identification and GD on the same sample, with high probability. Fix $0<\eta\le1/64$.}\label{tab:results}
\medskip
\begin{tabular}{@{}lll@{}}
\toprule
Sampling parameter & Identification & GD from the unit sphere\\\midrule
$\ell^\gamma,\ \gamma<1$ & Ambiguous & Never hits\\
$2\ell$ & Unique up to sign & Diverges, all errors exceed baseline\\
$\ell^\gamma,\ 1<\gamma<2$ & Unique up to sign & Diverges, all errors exceed baseline\\
$C\ell^2,\ C>0$ fixed & Unique up to sign & Open\\
$\ell^\gamma,\ \gamma>2$ & Unique up to sign & Recovers and contracts\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Divergence and the limits of early stopping}
\begin{theorem}[Uniform separation over time]\label{thm:lower}
Fix $0<\eta\le1/64$, $1<\alpha<2$, and $1-1/\alpha<a<1/2$. Uniformly for $\ell/2\le d\le\ell^\alpha$, there is a deterministic horizon $H\asymp d^a\log d$ and a constant $c>0$ such that, except with probability at most $\law$,
\begin{equation}\label{eq:gap}
 \lim_{t\to\infty}\|\xt t\|_2=\infty,\qquad
 \inf_t e_t\ge1+c/H,\qquad
 \inf_t f_t^{\mathrm{mat}}\ge\inf_t u_t^{\mathrm{miss}}\ge1+c/H^2 .
\end{equation}
\end{theorem}

The lower bound holds separately for each fixed step size. Shrinking the step to a smaller positive constant therefore cannot prevent failure in this range. The theorem makes no claim about a step size chosen as a function of the data or of $n$.

Two features of \eqref{eq:gap} are worth emphasizing. First, the errors are separated from their baselines by a positive margin uniform in time at each sufficiently large $n$. The margin can vanish with $n$. Second, $u_t^{\mathrm{miss}}$ measures prediction only on the pairs that GD never sees. Thus the conclusion applies even to an oracle selecting a single iterate after observing the truth. 
\paragraph{Can rescaling or averaging help?}
Lemma~\ref{th:early} and Theorem~\ref{th:late} in Appendix~\ref{ap:direction}
answer two distinct questions. In the range of Theorem~\ref{thm:lower},
for $T=o(\ell/\log d)$ and $X_T=[\xt0,\ldots,\xt T]$, with high probability
\[
 \inf_{a\in\R^{T+1}}\|X_Ta-\xs\|_2^2\ge1-n^{-1+o(1)},\qquad
 \inf_{t\ge0,\,b\in\R}\|b\xt t-\xs\|_2^2\ge1-o(1).
\]
The first bound permits arbitrary linear combinations of the early iterates.
The second permits one iterate at any time. Even if each column can
independently choose either rule after seeing the truth, the total
reduction in squared error on missing pairs relative to zero is $o(1)$.
The zero coefficient attains the baseline. We make no claim for arbitrary
signed combinations of late iterates.

\subsection{Recovery from an independent direction}
\begin{theorem}[Recovery on a fixed graph]\label{thm:upper}
For each fixed $0<\eta\le1/64$ there exists $K=K(\eta)$ such that for $K\ell^2\log\ell\le d\le n$, \eqref{eq:recover} holds with probability at least $1-O(n^{-38})$.
\end{theorem}

At $\eta=1/64$ the time is $\lceil5120\ell\rceil$ and the contraction factor is $255/256$. The constants need not be uniform as $\eta$ tends to zero.

The bounds are uniform over the stated densities, with probability evaluated at each density separately. Appendix~\appref{ap:explicit}{G} sharpens the sparse range by tracking logarithmic factors.

\begin{namedproof}{Proof of Theorem~\ref{thm:main}}
If $\gamma<1$, take the first isolated vertex, which exists with high probability by Appendix~\appref{sec:id}{A}. Its coordinate never moves. Conditional on the graph and truth, the initial coordinate has density bounded by $C\sqrt n$ for large $n$ by the sphere marginal formula. The two intervals of radius $r_n^{\mathrm{tar}}$ around the signed targets have total probability $O(n^{-1/2})$. This bound holds for the event of \emph{ever} hitting the target.

For $1\le\gamma<2$, choose $\gamma<\alpha<2$ and apply Theorem~\ref{thm:lower}. Its factor bound rules out every hit. For the directional assertion,
$d(\log\ell)^{66}/\ell^2=\ell^{\gamma-2}(\log\ell)^{66}\to0$,
so Theorem~\ref{th:late} applies. For $\gamma>2$, the ratio $d/(\ell^2\log\ell)=\ell^{\gamma-2}/\log\ell$ tends to infinity, so Theorem~\ref{thm:upper} applies.
\end{namedproof}

\paragraph{A separation on the same sample.}
At $d=2\ell$ the failure event of Theorem~\ref{thm:lower} and the identification event hold simultaneously with high probability by a union bound. The same argument works throughout $(1+\delta)\ell\le d\le\ell^\alpha$ for any fixed $\delta>0$ and $1<\alpha<2$. The observation graph can thus contain ample information for exact recovery while every GD iterate predicts worse than zero.

\paragraph{Can the loss diagnose failure?}
At $\eta=1/64$, share the truth, start and edge uniforms between
$d=2\ell$ and $d=\ell^3$. Both training losses decrease strictly and
nearly halve over the first 992 updates, yet only the denser run recovers
(Proposition~\ref{thm:paired}). Radial shrinkage explains their common
leading behavior. Smaller fluctuations may still differ.

\section{How a local instability leads to divergence}\label{sec:analysis}

The update \eqref{eq:update} depends on two local statistics. For a vector $\vx$, put
\[
 Q_i(\vx)=\frac1p\sum_{j\sim i}x_j^2,\qquad
 K_i(\vx)=\frac1p\sum_{j\sim i}x_j^\star x_j .
\]
The multiplier of the old coordinate is $1-hQ_i(\vx)$, and the additive term is $h x_i^\star K_i(\vx)$. Replacing the two statistics by their full-vector analogues gives the comparison map
\begin{equation}\label{eq:population}
 \mathcal G(\vx)=(1-h\|\vx\|_2^2)\vx+h\ip{\xs}{\vx}\xs .
\end{equation}
This map includes the diagonal. The proofs account for the missing diagonal and the reuse of the data. For $\vx=a\xs+\bm z$ with $\bm z\perp\xs$ and $r=\|\vx\|_2$, the two components under $\mathcal G$ are
\[
 a^+=(1+h-hr^2)a,\qquad \bm z^+=(1-hr^2)\bm z .
\]
As the radius falls below one, the component along the truth grows. This suggests logarithmic time to amplify a projection of order $n^{-1/2}$. The obstacle is that even at a small global radius, a single $Q_i$ above $2/h$ makes the local multiplier less than $-1$.

\paragraph{Before the instability.}
At $\eta=1/64$, write $r_0=1$ and $r_{t+1}=r_t(1-hr_t^2)$.
For both runs in Proposition~\ref{thm:paired}, uniformly through the initial
interval there,
\[
 \xt t=r_t\xt0+o_{\mathbb P}(1),\qquad
 8f(\xt t)=1+r_t^4+o_{\mathbb P}(1).
\]
Thus the fitted products shrink while the direction stays close to its
random start. Proposition~\ref{thm:descent} bounds the initial row
energies. We next explain how the iteration itself can drive them past
the instability threshold and sustain growth thereafter.

\subsection{How a local instability becomes permanent}

To see what it takes for an overshoot to persist, rescale $s_i=x_i/\sqrt p$ and $\tau_i=x_i^\star/\sqrt p$. For a vertex set $I$, write $S_i^I=\sum_{j\sim i,\,j\in I}s_j^2$ and $S_i=\sum_{j\sim i}s_j^2$. The following deterministic observation lets us stop tracking the exterior of a neighborhood once it becomes unstable.

\paragraph{An escape criterion.}
Suppose that at time $m$ every $i\in I$ satisfies
\begin{equation}\label{eq:escape-main}
 \sum_{j\sim i}\tau_j^2<4,\qquad h S_i^I>6,\qquad
 |s_i|\sqrt{S_i^I}>16|\tau_i|.
\end{equation}
Then for every $j\ge0$ and $i\in I$,
\[
       |s_i^{(m+j)}|\ge 2^{(3^j-1)/2}|s_i^{(m)}|.
\]
Indeed, by Cauchy--Schwarz and $S_i\ge S_i^I$,
\[
 |s_i^+|\ge(h S_i-1)|s_i|-2h|\tau_i|\sqrt{S_i}
             \ge (hS_i/2-1)|s_i|.
\]
If all internal magnitudes are at least $A\ge1$ times their values at $m$, then the last inequality in \eqref{eq:escape-main} persists and $hS_i>6A^2$. The next common factor is at least $A(3A^2-1)\ge2A^3$. Iterating this inequality from $A=1$ proves the claim. No upper bound on exterior iterates enters the estimate.

\paragraph{Reaching the criterion.}
The central issue is the probability of reaching \eqref{eq:escape-main}. A typical scaled coordinate has size $d^{-1/2}$. Forcing it to be of constant order directly at initialization has Gaussian cost $\exp(-\Theta(d))$, too small for even $n$ opportunities when $d\gg\ell$. Instead the construction starts from many smaller deviations and lets the dynamics amplify them.

Choose a vertex $o$ and $k$ of its neighbors, called centers, and put $I$ equal to these $k+1$ vertices. For $a$ as in Theorem~\ref{thm:lower} and $0<b<a-(1-1/\alpha)$, set
\[
              u=d^{-a},\qquad k=\lceil d^b/u\rceil,\qquad
              H\asymp u^{-1}\log d.
\]
We ask that the truth and initialization of each center be close to $u$ in scaled coordinates. At first the total energy of the centers is only of order $ku^2=o(1)$. Each center induces a response in its own descendants along their truth coordinates. This response is correlated with the truth and feeds back through $K_i$. Lemma~\appref{lem:trigger}{7} shows that the centers can reach magnitudes at least $\sqrt u/8$ together while the common vertex is still small. Their combined energy is then at least $ku/64$, which grows as $d^b$. The common vertex now has a large negative multiplier. Choosing its initial amplitude in a suitable interval delays its growth until the centers are ready. After one large step the common vertex itself supplies the energy needed at the centers.

Figure~\ref{fig:bridge} shows the local arrangement. Two dependencies matter in this argument. First, the centers alter their own descendants. Appendix~\appref{ap:trees}{B} compares two branches with different parent paths using weights that decay faster at greater depth. This controls feedback after the parent edge is restored. Second, the choice of the small initial amplitude depends on the realized branches. Appendix~\appref{ap:trigger}{C} obtains a whole interval of successful values by continuity and a derivative bound. It integrates the conditional probability of this interval, so a single specially chosen initial point does not suffice.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,edge/.style={line width=.6pt,black!60},sub/.style={draw=black!60,fill=black!4,line width=.55pt},tip/.style={-{Stealth[length=2.2mm]},line width=1pt,graphblue}]
\node[draw=graphblue,circle,line width=1pt,fill=graphblue!8,inner sep=3pt] (o) at (3.1,2.6) {$o$};
\node[anchor=west,graphblue] at (3.5,2.6) {bridge};
\foreach \i/\x/\lab in {1/0.6/1,2/2/2,3/4.0/k}{
  \node[circle,draw=graphblue,fill=graphblue!9,inner sep=2pt] (c\i) at (\x,1.34) {$i_{\lab}$};
  \draw[edge] (o)--(c\i);
  \draw[edge] (c\i)--(\x,.76);
  \draw[sub] (\x,.76)--++(-.44,-.6)--++(.88,0)--cycle;
}
\node at (3,1.34) {$\cdots$};
\node[draw=graphrust,fill=graphrust!6,rounded corners=1.5pt,inner sep=3.5pt] (a) at (5.76,1.34) {control};
\draw[edge] (o)--(a);
\draw[edge] (a)--(5.76,.76);
\draw[sub] (5.76,.76)--(5.32,.16)--(6.2,.16)--cycle;
\draw[edge,dashed] (o)--(1.7,2.85) node[left,black] {others};
\node[anchor=north] at (3.3,.1) {ordinary subtrees};
\draw[black!25] (6.85,-.22)--(6.85,2.95);
\node[anchor=west,font=\small\bfseries,graphblue] at (7.2,2.66) {Center amplitudes};
\node[anchor=west] at (7.2,2.05) {$|s_i^{(0)}|\approx u$};
\draw[tip] (9.4,2.05)--(10.2,2.05);
\node[anchor=west] at (10.3,2.05) {$|s_i|\ge\sqrt u/8$};
\node[anchor=west,font=\small\bfseries,graphblue] at (7.2,1.22) {Energy at the bridge};
\node[anchor=west] at (7.2,.59) {$S_o^I\approx ku^2$};
\draw[tip] (9.4,.59)--(10.2,.59);
\node[anchor=west] at (10.3,.59) {$S_o^I\ge ku/64$};
\end{tikzpicture}
\caption{The bridge $o$ and its $k$ centers $i_1,\ldots,i_k$ form the expanding set $I$. The control vertex lies outside $I$ and keeps the early bridge multipliers away from zero. Once the centers supply enough energy, a single bridge update can sustain their growth in return.}
\label{fig:bridge}
\end{figure}

\subsection{The exponent in the lower bound}
Generate the two random directions from independent standard Gaussian columns. Before applying the two common normalization factors, the scaled marks are independent $N(0,1/d)$ variables. Forcing the $2k$ center marks into intervals of width $2d^{-2}$ around $u$ costs $O(dku^2+k\log d)$ in negative log probability. Including the small interval at the common vertex and the neighborhood exploration, a sufficient budget is
\begin{equation}\label{eq:main-price}
 S=dku^2+k\log d+H\log^2 d=O(d^{1-a+b}).
\end{equation}

\paragraph{Trigger bound (Lemma~\ref{lem:trigger}).}
On the marked Poisson tree, with probability at least $e^{-CS}$,
the root satisfies $|s_o|>1$ and the set $I$ satisfies
\eqref{eq:escape-main} at a common time $m\le H$.
This holds simultaneously for both column multipliers within
$d^{-40(N+5)}$ of one, where $H=2N+20$ as in Appendix~B. The cost in Appendix~C uses
$H\log d$ in place of $H\log^2 d$.

Since $a<1/2$, the first term dominates. We also have $H(\log d)^q/\sqrt d\to0$ for every fixed $q$, as needed in the tree comparison. For $d\le\ell^\alpha$ we can pay $S=o(\ell)$ if $\alpha(1-a+b)<1$. Thus a positive $b$ can be chosen precisely when
\[
                     1-\frac1\alpha<a<\frac12 .
\]
For $\alpha>1$ the interval is nonempty exactly when $\alpha<2$. This explains the exponent attainable by the construction.

How can a rare local pattern occur with overwhelming probability?
Only a single ball needs to be coupled to a Poisson tree to estimate
the expected number of triggers. Require every degree in a passing
ball to be at most $2d$. Changing one edge can then affect at most
$\exp(O(H\log d))=n^{o(1)}$ passing roots, by counting short paths
from its endpoints. Appendix~\appref{ap:graph}{D} uses this fact to concentrate
both the trigger count and the early prediction statistics.

\paragraph{Why early stopping fails.}
For $t\le H$, Appendix~\appref{ap:graph}{D} gives a large set of ordinary vertices $G_0$ on which the restrictions $\bm v=\xt t|_{G_0}$ and $\bm z=\xs|_{G_0}$ satisfy
\[
 \|\bm v\|_2^2=(1+o(1))\rho_t,\quad \|\bm z\|_2^2\ge1-O(d^{-6}),\quad
 |\bm v\tr\bm z|=O(d^{-3}),\qquad \rho_t\asymp (1+ht)^{-1}.
\]
The squared factor error is at least $\|\bm z\|_2^2+\|\bm v\|_2^2-2|\bm v\tr\bm z|$. For prediction, the corresponding identity is
\[
 \|\bm v\bm v\tr-\bm z\bm z\tr\|_{\F}^2
   =\|\bm v\|_2^4+\|\bm z\|_2^4-2(\bm v\tr\bm z)^2 .
\]
Deleting the diagonal and observed pairs on this set costs $o(H^{-2})$ in squared error. Thus the excesses in the two norms are at least of order $H^{-1}$ and $H^{-2}$, respectively.

For late times, take two successful roots. Each has magnitude greater than one in scaled coordinates at its trigger time. After both have grown for at least $j$ steps, their unobserved product has magnitude at least $p\,2^{3^j-1}$ in the original coordinates. With $j=\lceil4\log d\rceil$ this diverges because $d\ge\ell/2$. The construction triggers by time $N+1$ with $H=2N+20$, and $N\gg\log d$. The late estimate therefore starts before the early one expires. This overlap is what upgrades divergence to a guarantee for every stopping time.

\section{Why direction recovery fails}\label{sec:direction}
Divergence alone is compatible with $\xt t=c_t\xs$ and $c_t\to\infty$.
Such a trajectory could be repaired by rescaling. For any nonzero
$\vx$, however,
\[
 \min_{b\in\mathbb R}\|b\vx-\xs\|_2^2=1-\operatorname{corr}(\vx)^2.
\]
In the range $\ell/2\le d=o(\ell^2/(\log\ell)^{66})$,
Theorem~\ref{th:late} bounds the squared correlation simultaneously
over all times by $\exp(-cH\log^2 d)$ with probability $1-O(d^8/n^2)$,
using the refined horizon in Appendix~G. The proof changes at $L=2H$.

\paragraph{Symmetry in disjoint neighborhoods through time $L$.}
Put $T=L$. Up to time $T$, each row of $X_T$ depends on initial signs in a ball
of radius $T$. Color vertices so that balls of the same color are disjoint.
On each color, reversing the signs in one ball negates a single row.
The column space has dimension at most $T+1$, so random signs control
its projection onto the truth even for coefficients chosen after seeing it.

More precisely, the number of colors is at most $(1+32d)^{2L}$
on the degree event. Summing the squared projections onto the color
blocks costs at most $C(L+1)\ell^2(1+32d)^{2L}/n=n^{-1+o(1)}$
since $L\log d=o(\ell)$. The same bound holds when restricting to
the missing entries in any column.

\paragraph{Two-step boundary control after time $L$.}
Let $R_t=\max_i |s_i^{(t)}|\sqrt{S_i^{(t)}}$ and
$y_i(t)=|s_i^{(t)}|/\sqrt{R_t}$. For the cubic part alone,
$R_{t+1}\ge h^2 R_t^3$ since each neighbor sees the maximizing
coordinate. With $B_t=\max_i|s_i^{(t)}|$, the actual update gives
$R_{t+1}\ge h^2R_t^3-d^{O_h(1)}B_t^2(1+R_t)$.
At $L$, the trigger makes $\log R_L$ grow at least as fast as
$3^{3L/4}$ up to a constant, while
$\log^+(B_L/\sqrt{R_L})=O_h(2^L\log d)$ by Appendix~\ref{ap:direction}.
The resulting errors are summable, giving
$y_i(t)y_i(t+1)\le1+\epsilon_t$ with $\sum_{t\ge L}\epsilon_t<\infty$.
The ordinary tree estimate leaves at most $n\exp(-cL\log^2 d)$
exceptional vertices at $L$. Appendix~\ref{ap:direction} enlarges this set
until each boundary vertex has exactly one neighbor inside and none on
the boundary. Call the enlarged set $C$, at most nine times the original size. For a boundary vertex $i$ with unique
neighbor $j$ in $C$, the leading multiplier in the normalized update
is $y_j(t)^2$. It can be large at one step. At the next step it comes
from the same $j$, so the product over two steps is at most
$(1+\epsilon_t)^2$. Vertices farther out have only small neighbors.
Accounting for their contribution gives, for the boundary maximum
$b_k$ at time $L+k$,
\[
 b_{k+2}\le(1+q_k)b_k+q_k,\quad q_k=e^{-(6+k)D},\qquad D=(21/10)^L.
\]
Both starting values are at most $e^{-30D}$. Summing on each parity
keeps the entire exterior below $e^{-4D}$. The normalization ensures
$\max_i y_i\ge\Delta^{-1/4}$ for maximum degree $\Delta$, so almost
all squared mass stays inside $C$.

\paragraph{What can a prediction rule retain?}
The truth has vanishing energy even on $C$ and its neighbors together.
For a column outside this enlarged set, restricting to its missing
rows preserves the whole core. The remaining columns have negligible
total truth weight. Summing the projection bounds with weights
$(x_j^\star)^2$ rules out a nonvanishing improvement over zero even
if each column chooses its own time and scale. This argument does
not cover arbitrary combinations of late iterates.

\section{Recovery on a single observation graph}\label{sec:rec}

Leave-one-out arguments control dependence in matrix completion
\citep{spectral,kim,fattahi} and in the analysis of random starts for
phase retrieval \citep{chenphase}. Here a small change in the initial
projection can grow throughout the weakly aligned phase. To control
this change we vary the initial projection and prescribe its terminal
value in the comparison. The high-probability estimates cover a continuum of initial conditions. Conditional on the truth, write the initial point as
\[
  \xt0(a)=a\xs+\sqrt{1-a^2}\,\bm u,\qquad -1\le a\le1,
\]
where $\bm u$ is a uniform unit vector orthogonal to $\xs$. The scalar $a$ is independent of the graph and these two directions. Its density is bounded by $C\sqrt n$. We use the same arc for every comparison.

\paragraph{Why a global bound alone is insufficient.}
For a candidate iterate $\vx$, let $\bm y$ be a comparison vector. By the reverse triangle inequality,
\begin{equation}\label{eq:local-cost}
 \left|\sqrt{Q_i(\vx)}-\sqrt{Q_i(\bm y)}\right|
 \le\sqrt{Q_i(\vx-\bm y)}\le\sqrt{n/d}\,\|\vx-\bm y\|_2 .
\end{equation}
Even a bound of order $n^{-1/2+o(1)}$ on the global difference need not make the last expression small for polylogarithmic $d$. We therefore control the middle expression directly in this regime.

For vertex $i$, isolate it by deleting all its incident edges, keeping the same divisor $p$ in the update. Run an auxiliary iteration on this graph from each point of the arc. For a fixed starting parameter the resulting vectors are independent of the withheld row, conditional on the two directions and the other edges. Uniform estimates over the arc allow us to choose the parameter later, using the withheld row. Auxiliary caps in Appendix~\appref{ap:dense}{E} ensure that these tests are bounded. The argument below excludes activation of the caps on the original trajectory.

\paragraph{Terminal signal matching (Appendix E).}
Consider a time $t$ up to which all earlier rows have passed the required bounds. Let $w$ be the first time the signal magnitude reaches a small fixed constant, or $t$ if it has not yet done so. The auxiliary trajectories from $\pm\xs$ are fixed. Continuity in the starting parameter therefore gives a trajectory $\bm y^{(j)}$ whose signal projection agrees with the original one at $w$.

Only the signal projections need agree at $w$ (Figure~\ref{fig:match}). The benefit of this choice can be seen from a scalar recursion. If $\theta_{j+1}=a_j\theta_j+\varepsilon_j$ with $a_j\ge1+c h$ and $\theta_w=0$, then
\[
             |\theta_j|\le\sum_{r=j}^{w-1}(1+ch)^{-(r-j+1)}|\varepsilon_r|.
\]
For GD we can handle both components at once. Put
$\bm d_j=\xt j-\bm y^{(j)}$, $\theta_j=\ip{\xs}{\bm d_j}$ and
$P_j=\|\bm d_j\|_2^2-2\theta_j^2$.
Let $R=(\log\ell)/\ell$ for $d>\ell^{A_*}$ and $R=1/(K\log\ell)$
otherwise, with $A_*$ sufficiently large. On the comparison event
of probability $1-O(n^{-50})$, assume
$\max_i|\sqrt{Q_i(\xt j)}-\|\xt j\|_2|\le B_*\sqrt R$ for $j<t\le T_n$.
With $F_j=\max_i Q_i(\xt j)+\|\xt j\|_2^2+R$ and
$\varepsilon_0=C(\ell+\ell^3/\sqrt d)/\sqrt n$, after a fixed warm-up
and before $w$ we have
\[
 P_{j+1}\le(1+ChF_j)P_j-h\theta_j^2/2+Ch\varepsilon_0^2/R,
 \qquad h\sum_{j<w}F_j\le C_{B_*}\ell R.
\]
The initial slope gives an upper bound forward. Matching gives
$P_w\ge0$, hence a lower bound backward. Together these bounds control
$\theta_j^2$ and then $\|\bm d_j\|_2^2$. Including the contraction
after capture, we obtain
\[
 \max_{j\le t}\|\xt j-\bm y^{(j)}\|_2
          \le n^{-1/2}\exp(C\ell R).
\]
For $d>\ell^{A_*}$, the exponential is polynomial in $\ell$, so \eqref{eq:local-cost} suffices. The remaining range requires a local estimate.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,arr/.style={-{Stealth[length=2.1mm]},line width=.85pt}]
\draw[arr] (0,0)--(6.2,0) node[right] {$j$};
\draw[arr] (0,0)--(0,2.8) node[right] {signal projection};
\draw[densely dotted] (5.42,0)--(5.42,2.25);
\draw[graphblue,line width=1.15pt] (.05,.58) .. controls (2,.67) and (4,.70) .. (5.42,2.25);
\draw[graphrust,line width=1.15pt,dashed] (.05,1.15) .. controls (2,1.14) and (3.9,.95) .. (5.42,2.25);
\node[graphblue] at (2,.32) {$\langle\xs,\xt j\rangle$};
\node[graphrust] at (2.12,1.5) {$\langle\xs,\bm y^{(j)}\rangle$};
\fill (5.42,2.25) circle (2pt);
\node[above] at (5.42,2.25) {$\theta_w=0$};
\node[below] at (5.42,0) {$w$};
\node[below] at (0,0) {$0$};
\draw[black!25] (6.95,-.22)--(6.95,2.86);
\node[anchor=west] at (7.55,2.55) {Lower bound on $P_j$};
\draw[arr,graphrust] (12.9,1.93)--(7.68,1.93);
\node[anchor=west] at (7.55,.91) {Upper bound on $P_j$};
\draw[arr,graphblue] (7.68,.34)--(12.9,.34);
\node[below] at (7.68,.31) {$0$};
\node[below] at (12.9,.31) {$w$};
\end{tikzpicture}
\caption{Terminal matching (schematic, with the gap exaggerated). The original path (solid) and a path with row $i$ removed (dashed) agree in projection at $w$. The arrows show the directions of the two estimates. Both trajectories run forward.}
\label{fig:match}
\end{figure}

\paragraph{Neighborhood propagation (Appendix F).}
For $K\ell^2\log\ell\le d\le\ell^{A_*}$, on the joint comparison event
and under the same hypothesis through $t-1$, the matched path satisfies
\[
 \sqrt{Q_i(\bm d_t)}\le C\sqrt R,\qquad
 \left|\sqrt{Q_i(\bm y^{(t)})}-\|\bm y^{(t)}\|_2\right|\le C\sqrt R .
\]
The constants here can be chosen before $B_*$.
Deleting row $i$ directly changes its neighbors. The proof in Appendix~\appref{ap:rows}{F} separates this direct response from the effect that travels further into the graph and returns. It bounds the direct response using the squared mass of the coordinatewise maximum of the auxiliary trajectory over a time interval. Taking the maximum before the row sum is important because different neighbors may attain their largest values at different times. A weighted energy inequality controls propagation beyond the first layer.

On coordinates of moderate size, the operator norm of the weighted graph fluctuation is bounded by a constant times the following quantity (Appendix E)
\[
                \ell\sqrt{\frac{\log\ell}{d}} .
\]
This quantity is at most $1/\sqrt K$ when $d\ge K\ell^2\log\ell$ and tends to zero at every fixed power above two. The contributions of larger coordinates require a separate energy bound. Combining these estimates with the matched row test, the argument excludes the first violation of
\[
 \max_i\left|\sqrt{Q_i(\xt j)}-\|\xt j\|_2\right|\le B_*\sqrt R
\]
through $T_n$, for a fixed constant $B_*$. This completes the comparison on the original sample. In particular, the loss of independence from using the same graph is handled before we estimate the probability of successful alignment.

\subsection{From alignment to recovery}\label{sec:clock}

It remains to explain why the trajectory acquires appreciable alignment soon enough. Fix a graph and two directions satisfying the preceding estimates. Consider all parameters $a$ whose trajectories have signal magnitude below a small fixed threshold through step $j$. Appendix~\appref{ap:rows}{F} shows that for any two such parameters the longitudinal difference expands by a factor of at least $1+\widetilde h$ per step after a bounded initial period, where $\widetilde h=(1-10^{-5})h$. As the two final projections are bounded, the entire set has diameter at most $C(1+\widetilde h)^{-j}$. This argument does not require the set to be an interval.

Once the signal crosses the threshold, a bounded number of steps suffice to enter a fixed neighborhood of one signed target, followed by contraction by a factor at most $1-\widetilde h$ through $T_n$. Reserve these steps by taking
\[
 j=T_n-\left\lceil\frac{\log(100n)}{-\log(1-\widetilde h)}\right\rceil-C_0
\]
for a sufficiently large integer $C_0$. The density bound for $a$ makes the conditional probability of remaining weak at most $C\sqrt n(1+\widetilde h)^{-j}=O(n^{-38})$, since
\[
 \left(\frac{40}{h}-\frac{1}{-\log(1-\widetilde h)}\right)\log(1+\widetilde h)-\frac12>38.
\]
The exceptional probability for the graph and directions is $O(n^{-50})$. Inside the target ball an exact factorization of the error update gives contraction by $1-h/2=1-\eta/4$ for all future times. In particular, the infinite tail needs no union bound over time.

\section{Discussion and related work}

\paragraph{Why the exponents agree.}
For a sparse power $d=\ell^\alpha$, the trigger must be inexpensive
enough to occur among $n$ roots and fast enough for the tree comparison.
On the recovery side we must keep the weighted fluctuation small.
The two requirements read
\[
 \underbrace{1-1/\alpha<a<1/2}_{\text{trigger cost and duration}},
 \qquad
 \underbrace{\ell\sqrt{\log\ell/d}
 =\ell^{1-\gamma/2}\sqrt{\log\ell}}_{\text{row control at }d=\ell^\gamma}.
\]
The interval exists for $1<\alpha<2$, while the fluctuation bound
vanishes for $\gamma>2$. At $d=C\ell^2$ neither argument decides
the outcome. Does the recovery probability have a transition in $C$,
or is a further logarithmic correction necessary?

\paragraph{Where the truth distribution matters.}
The trigger uses more than an upper bound on incoherence
\citep{incoherent,metric}. Each center requires a truth coordinate of
order $\sqrt p\,u$, so $n(x_i^\star)^2\asymp du^2=d^{1-2a}\to\infty$
in the power construction. For a flat truth $x_i^\star=\pm1/\sqrt n$,
the scaled magnitudes are exactly $d^{-1/2}$ and the center event is
impossible. The early sign argument in Lemma~\ref{th:early} still works
conditional on such a truth. Whether the same all-time failure occurs
is open.

\paragraph{Can smaller steps help?}
In the population map, a weak projection can grow by at most
$1+h$ per step. Amplifying $n^{-1/2}$ to a constant thus requires
$\Omega(\ell/\eta)$ steps there. A fixed step makes logarithmic time
a natural benchmark. At $d=2\ell$ every fixed step in our range fails, even though the
products identify the factor. For $\eta_n\to0$, the amplification
threshold $Q_i>4/\eta_n$ increases and the time available for alignment
changes as well. Which rates, if any, give recovery in
$O(\ell/\eta_n)$ steps? The constants in our proofs do not control this
joint limit.

\paragraph{Beyond rank one.}
For a matrix factor, each row sees a neighborhood Gram matrix.
A large eigenvalue can amplify one direction, but the next row update
may rotate it. A higher-rank escape proof would have to track this
alignment. On the recovery side, matching a scalar by continuity would
have to be replaced by control of a matrix of overlaps, particularly
when the search rank exceeds the true rank \citep{fattahi}.

\section*{Use of AI}
ChatGPT and Codex (OpenAI) assisted with mathematical arguments, proof
review, writing and reference checks, and with separate formalization
drafts. The results here rely on the written proofs.
The author is responsible for all claims and citations.

\clearpage
\appendix
\numberwithin{equation}{section}

\begin{center}
{\large\bfseries Notation for the appendices}\par
\smallskip
\small
\begin{tabular}{@{}p{.255\linewidth}p{.335\linewidth}p{.35\linewidth}@{}}
\toprule
\textbf{Throughout} & \textbf{Divergence (B--D, G)} & \textbf{Recovery (E--F)}\\
\midrule
$\ell=\log n$, $d=np$ & $\lambda=\log d$, horizon $H$ & $\nu=\log\ell$, tolerance $\beta=\sqrt R$\\[3pt]
Truth $\xs$ & $\tau_i=x_i^\star/\sqrt p$ & $\vX=\sqrt n\,\xs$\\[3pt]
Iterate $\xt t$ & $s_i^{(t)}=x_i^{(t)}/\sqrt p$ & $\vV^{(t)}=\sqrt n\,\xt t$\\[3pt]
Radius and energy & $\varrho_{t+1}=\varrho_t(1-h\rho_t)$,\newline $\rho_t=\varrho_t^2$, $\varrho_0=1$ & $r_t=|\vV^{(t)}|$, $\rho_t=r_t^2$,\newline $|\bm v|=\|\bm v\|_2/\sqrt n$\\[3pt]
Coordinate envelope & $W_i=1+|g_i|+|\zeta_i|$ & $W_i=1+|X_i|+|U_i|$\\[3pt]
Local parameter $b$ & Exponent in $k=\lceil d^b/u\rceil$ & Weak signal threshold\\[3pt]
Local time $j_0$ & $\lceil 8/(hu)\rceil$ in C & $\lfloor 1/(hR)\rfloor$ in E--F\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Proof roadmap.}
Appendix A gives the identification and isolation bounds.
B controls tree responses, C constructs a trigger, and D transfers it to the graph
and proves Theorem~\ref{thm:lower}. E matches the terminal signal and F controls
neighborhood errors and proves Theorem~\ref{thm:upper}. G refines the sparse range.
H and I analyze descent and coupled runs. J combines early projections with
late concentration to complete the direction claim of Theorem~\ref{thm:main}.
K compares prior assumptions.

\paragraph{Local notation.}
In C, $M$ bounds center amplitudes. In E, $\cM$ is the signal operator
and $D_0=1+h/4$. In F, $\bm b$ is a first-layer response and $M$ in
the tail estimate is a maximum truth row energy. In I, $b$ indexes runs.
In J, $M=\Ms$, $\mathcal D_L=(21/10)^L$, and $b_k$ bounds the boundary.

\section{Identification and a weaker recovery criterion}\label{sec:id}
Almost surely every truth coordinate is nonzero. For any other real solution, the ratios to the truth at adjacent vertices are reciprocals. An odd cycle forces a ratio to equal its reciprocal, so connectivity leaves only a global sign. Conversely one may flip a component on a disconnected graph or reciprocally rescale the two sides of a connected bipartite graph.

For fixed $\delta>0$ and $d\ge(1+\delta)\ell$, a union bound over cuts gives a disconnection probability of at most $\sum_{j\le n/2,\ j\ge1}\binom nj e^{-pj(n-j)}=o(1)$. Indeed, choose $0<c<1/2$ with $(1-c)(1+\delta)>1$. Up to $cn$ use $\binom nj\le n^j$, then bound the rest by $2^ne^{-pcn^2/2}$. A union over colorings bounds bipartiteness by $2^n(1-p)^{n^2/4-n/2}$. Conversely, for fixed $0<\delta<1$ and $0<d\le(1-\delta)\ell$, let $I$ count isolated vertices. Uniformly in this range, $np^2=o(1)$ and
\[
 b=\EE I=n(1-p)^{n-1}=n\exp(-d+o(1))\ge n^\delta e^{o(1)},\qquad
 \frac{\operatorname{Var} I}{b^2}\le\frac1b+\frac{p}{1-p}=o(1).
\]
The variance bound follows because two distinct vertices share exactly one possible edge. Thus $\PP(I=0)=o(1)$ even when $d$ stays bounded or tends to zero, including every fixed $\gamma\le0$ in Theorem~\ref{thm:main}. Flipping an isolated sign preserves even the unit norm.

\paragraph{A weaker inner-product criterion.}
For $d=\ell^\gamma$ with $\gamma>2$ the optimization guarantee also implies $|\ip{\xt{T_n}}{\xs}|\ge1-r_n^{\mathrm{tar}}$. In particular the absolute inner product exceeds $0.9$ for all sufficiently large $n$ on the recovery event. This implication even allows a uniform start independent only of the observations. On the identification event the mask and $\Ms$ are measurable functions of $\bm Y$, by propagation along a deterministically chosen cycle and spanning tree. The absolute inner product event depends only on these objects and the start, so its probability on that event is unchanged. The inner product alone does not certify recovery. An unnormalized inner product can be large for a vector very far from both targets.

\section{Dynamics on ordinary branches}\label{ap:trees}
Constants in the sparse proof may depend on the fixed step and exponents.

\subsection{Scales and local coordinates}
We prove both Theorem~\ref{thm:lower} and the logarithmic refinement
in Appendix~\ref{ap:explicit} with the same construction. Put
$\lambda=\log d$. Let $\kappa$ set the desired total center energy.
Use either row of the following table, with $0<b<a-(1-1/\alpha)$ in the first:
\[
\begin{array}{c|cc}
 &u&\kappa\\ \hline
 \text{power range}&d^{-a}&d^b\\
 \text{refined range}&\lambda^{32}/\sqrt d&\lambda
\end{array}
\]
Set
\begin{equation}\label{eq:pars}
 k=\lceil\kappa/u\rceil,\quad J=\lceil16\lambda/(hu)\rceil,\quad
 N=J+\left\lceil 220J\lambda/\log\kappa\right\rceil,\quad H=2N+20 .
\end{equation}
Thus $H\asymp_h d^a\lambda$ for fixed $a,b$ in the first row.
Since $\kappa\ge\lambda$, $ku=\kappa+O(u)$ and $u\ge\lambda^{32}/\sqrt d$ eventually,
both rows give
\begin{align}
 &Nu=O_h(\lambda^2),\quad H/\sqrt d=O_h(\lambda^{-30}),\quad
 u\lambda^q=o(1)\ \text{for each fixed }q,\label{eq:conditions}\\
 &ku^2=o(1),\quad k=o(d),\quad \sqrt H u=o(1),\qquad H/\lambda\to\infty.\nonumber
\end{align}
Indeed $\kappa u=o(1)$ in both rows and $du^2\ge\lambda^{64}$.
The branch estimates use only these common bounds.

Write $\tau_i=x_i^\star/\sqrt p$, $s_i^{(t)}=x_i^{(t)}/\sqrt p$, $w_i^{(t)}=\sqrt d\,s_i^{(t)}$. Use a superscript $+$ for the next state and suppress time for current states. Then
\begin{equation}\label{eq:s}
 s_i^+=(1-hS_i)s_i+h\tau_i\sum_{v\sim i}\tau_v s_v,\qquad
 S_i=\sum_{v\sim i}s_v^2,\quad Q_i^\star=\sum_{v\sim i}\tau_v^2 .
\end{equation}
First use independent standard normal marks $g_i,\zeta_i$ with $\tau_i=g_i/\sqrt d$ and $s_i^{(0)}=\zeta_i/\sqrt d$. The actual spherical experiment multiplies each column of marks by its own common factor, treated in Appendix~\ref{ap:graph}. Define
\[
 \varrho_0=1,\quad \rho_t=\varrho_t^2,\quad \varrho_{t+1}=\varrho_t(1-h\rho_t),\quad
 h_t=h/(1-h\rho_t),\quad y_i^{(t)}=w_i^{(t)}/\varrho_t .
\]
Since $\rho_{t+1}^{-1}-\rho_t^{-1}=h(2-h\rho_t)/(1-h\rho_t)^2$, we have $1+2ht\le1/\rho_t\le1+3ht$ and $\sum_{j<t}\varrho_j\le C_h(1+t)\varrho_t$. For a group of ordinary children let
\[
 q=d^{-1}\sum_v y_v^2,\qquad K=d^{-1}\sum_v g_v y_v.
\]
Its state energy and truth--state product in \eqref{eq:s} are $\rho_t q$ and $\varrho_t K$.

Use a Poisson$(d)$ offspring tree to depth $R=H+5$, with one extra generation if degrees at depth $R$ are tested. At time $t$ we compute states only at depths at most $R-t$, using the previous states through depth $R-t+1$. A whole sibling group leaves this domain at once. In the special tree the root is the bridge, its first $k$ children are centers and its next child is a control vertex. Child order is fixed on discovery before reading marks or descendants. All remaining vertices are ordinary. The control vertex is ordinary with temporary marks $g=0,\ \zeta\in[1,2]$. We also use a completely ordinary tree.

\subsection{A comparison uniform over parent paths}
Write $W_v=1+|g_v|+|\zeta_v|$. Call a branch rooted at $j$ regular in marks if at distance $m\ge0$ below $j$ we have $W_v\le A\sqrt{(m+1)\lambda}$ and all internal truth child energies are at most 2. Here $A$ is a large constant. Remove $j$ and give its children level $m=1$. In this forest project each sibling group at initialization and after each step onto the intersection
\[
              \sum_v s_v^2\le3,\qquad
              |s_v|\le A'\sqrt{Hm\lambda/d},
\]
where $A'$ is a large fixed multiple of $A$. One may instead include $j$ as a singleton at level 1, shifting the other levels by one. An external parent supplies a common damping energy at most 1 and a prescribed additive input at level 1.

\begin{lemma}\label{lem:forest}
For a comparison through time $t_{\mathrm{end}}\le H$, fix the same forest and truth marks in both systems, satisfying the level bounds on $1+|g_v|$ and the child energy bounds above. Project initial states before iterating. With identical initial states and parent truth, two parent paths $s_j,\widehat s_j$ of magnitude at most one give
\begin{equation}\label{eq:parent}
 \|\Del_{\mathrm{level}\,1}^{(t)}\|_2\le C\sum_{i<t}h
 (|s_j^{(i)}|+|\widehat s_j^{(i)}|+|\tau_j|)
 |s_j^{(i)}-\widehat s_j^{(i)}|,
\end{equation}
where $\Del$ denotes the difference of the $s$ states. For the same parent input the first two levels have joint difference at most $e^2$ times the initial Euclidean difference.
\end{lemma}
\begin{proof}
Use weight $\omega_{t,v}=\exp(-tm_v/H)$ on coordinate $v$ at level $m_v$ and norm $\|\D{\omega_t}\Del\|_2$, with $\D{\cdot}$ denoting a diagonal matrix. Projection is nonexpansive since weights agree within each group. At fixed input the Jacobian before projection is
\[
 \id-h\D{S}+h\bm B,\qquad
 \bm B=\D{\tau}\Adj_{\mathrm{forest}}\D{\tau}-2\D{s}\Adj_{\mathrm{forest}}\D{s}.
\]
Here $S_v\le5$ since internal parent energies are $O(H^2\lambda/d)=o(1)$. Conjugate by the output weights, denoting the transformed block by
$\widetilde{\bm B}$. Write $\bm z=\D{\omega_{t+1}}\Del$ and
$T=\sum_v(m_v/H)z_v^2$. Adjacent output weights have ratios at most
$\exp((t+1)/H)\le e$ since $t+1\le t_{\mathrm{end}}\le H$.

For $a_v=\tau_v$ or $s_v$, the child-to-parent square is bounded by $C a_v^2(\sum_{v\to q} a_q^2)\sum_{v\to q} z_q^2$, and the reverse group square by $C a_v^2 z_v^2\sum_{v\to q}a_q^2$. Thus $\|\widetilde{\bm B}\bm z\|_2^2\le C H^2\lambda T/d=o(T)$ by disjointness. In the cross term with $(\id-h\D S)\bm z$ the truth coefficient is $O(\sqrt{m_v\lambda/d})=o(m_v/H)$. The state terms in both directions obey
\[
 C|s_vz_v|\sum_{v\to q}|s_qz_q|
 \le S_v z_v^2/4+C' s_v^2\sum_{v\to q}z_q^2 .
\]
Since $(1-hS_v)^2\le1-hS_v$, the squared output is at most $\sum_v z_v^2+o(T)\le\sum_v e^{2m_v/H}z_v^2$. The last expression is the squared input norm, with slack $2T$ before the
$o(T)$ terms. Integration along line segments in the convex domain thus gives
nonexpansion on any interval. Insert the parent discrepancies one at a time. The extra one-step change at fixed state is
$h(s_j-\widehat s_j)[\tau_j\tau_v-(s_j+\widehat s_j)s_v]_v$ on level 1. Both group norms are bounded. Undoing weights costs at most $e$ on level 1 and $e^2$ on the first two levels.
\end{proof}

\subsection{Removing the projections}
For a branch regular in marks require additionally that, after deleting $j$, the projected forest has
\begin{equation}\label{eq:qual}
       \left|\sum_{j\to v}\tau_v s_v^{(t)}\right|
          \le C_A\sqrt{\lambda/d}\qquad(0\le t\le H).
\end{equation}
Call such a branch good. For this test one can run the finite forest with cut leaves. Conditional on tree and truth satisfying their bounds, the readout is odd in all initial marks and $e\sqrt{2/d}$-Lipschitz in them by Lemma~\ref{lem:forest}. The derivative proof needs only truth bounds and the projected domain. Apply Gaussian concentration \emph{before} imposing initial mark bounds. The probability cost through time $H$ is at most $d^{-100}$ for large $C_A$. The level bounds cost at most $d^{-100}$ by summing Gaussian tails against $d^m$ expected vertices. Truth energy tails are $e^{-cd}$ per group by the compound Poisson moment generating function. Thus a branch fails with probability at most $d^{-90}$. At the control vertex test the upper bound $W=3$ and remove the vertex itself for \eqref{eq:qual}.

\begin{lemma}\label{lem:coarse}
Except with probability $e^{-cH\lambda^2}$ in the ordinary tree, all ordinary child groups in the required domain have energy at most 2 and every good root has $|w_j|\le3W_j$. These estimates hold for the unprojected recursion and for autonomous subtrees obtained by cutting their parent edge. In the special tree they hold with an additional $O(d^{-88})$ exception, simultaneously for bridge truth zero, bridge inputs of magnitude at most 1 and center truths and initial states in $[u-d^{-2},u+d^{-2}]$.
\end{lemma}
\begin{proof}
Use the following whole-tree events. Internal counts differ from $d$ by at most $C\sqrt{dH}\lambda$, all ordinary marks satisfy $W\le C\sqrt H\lambda$, and empirical second moment matrices of ordinary children (divisor $d$) differ from identity by at most $C\sqrt{H/d}\lambda$. At the bridge allow also $C(k+1)/d$ and omit then restore the bounded control. Poisson tails and, given counts, exponential moments of squares and products give the asserted exception by summing over at most $(3d)^{H+8}$ expected vertices.

At each ordinary parent bound the total weight of its bad children
directly. For a sufficiently small fixed $\theta>0$, Cauchy--Schwarz gives
$\EE[(e^{\theta W_v^2}-1)\ind_{\{v\ \mathrm{bad}\}}]\le C d^{-45}$,
without independence between the mark and the test. Different child
branches are independent, so by the Poisson generating function
\[
 \EE\exp\left(\theta\sum_{v\ \mathrm{bad}} W_v^2\right)
 \le \exp(Cd^{-44}).
\]
This estimate is unconditional given existence of the parent.
Thus the bad weight is at most $CH\lambda^2$ simultaneously by
Markov's inequality and the same tree sum. At centers and the bridge
require every ordinary child to be good, costing $O(d^{-88})$ by
the expected number of such children, with the control tested separately.

Induct from the initial energy bound. For $hS_i\le1$, convexity and Cauchy--Schwarz give
\[
 (s_i^+)^2\le(1-hS_i)s_i^2+h\tau_i^2 Q_i^\star
\]
by treating the update as a weighted average, with zero rows immediate. At an ordinary vertex or center both row energies are at most 3 by the previous bounds and the parent contribution. Hence through the new output
\[
 w_i^2\le\zeta_i^2+3htg_i^2,\qquad
 s_{\mathrm{center}}^2\le C(1+hH)(u+d^{-2})^2=o(1).
\]
The ordinary squares in $s$ units are $O(H^2\lambda^2/d)=o(1)$, justifying the parent bound inductively. Regular branches satisfy their coordinate boxes by the level bounds.

Suppose also $|w_j|\le3W_j$ at good roots through the old time. Apply \eqref{eq:parent} to the path of $j$ versus zero. Its children's product sum is bounded by $C_A\sqrt{\lambda/d}+CH\lambda/d$. Here the attached process equals its projected version through the old time by the preceding group and box bounds. The detached comparison only needs \eqref{eq:qual}. Keeping the damping of the parent $i$ of $j$ and dropping child damping in the absolute-value bound gives
\[
 |w_j^{(t)}|\le|\zeta_j|+|g_j|\big[\sqrt{hH}|\tau_i|+
 ChH(\sqrt{\lambda/d}+H\lambda/d)\big]=|\zeta_j|+o(1)|g_j|.
\]
Indeed the tail products $P_q=\prod_{q<j'<t}(1-h(s_i^{(j')})^2)$ satisfy $\sum_{q<t}hP_q(s_i^{(q)})^2\le1$ by telescoping. Use Cauchy--Schwarz and $|\tau_i|\le C\sqrt{H/d}\lambda+u+d^{-2}$, omitting absent parents. In particular the new bound is sharper than $3W_j$. Squaring $|\zeta_j|+o(1)|g_j|$ and using the second moment test, good children contribute at most $1+o(1)$ to the new energy. Bad children contribute at most $CH^2\lambda^2/d=o(1)$ by the bad-weight bound. This closes the induction. Each contraction of the domain retains entire groups, so projections beyond it cannot affect the comparison. Cutting a parent edge removes its contribution throughout this same argument.
\end{proof}

\subsection{A finer estimate at one root}
\begin{lemma}\label{lem:root}
For an autonomous ordinary root $i$ and $m\le H$, except with probability $d^{-30}$,
\[
 |y_i^{(t)}-\zeta_i|\le\delta_t W_i',\quad W_i'=|\zeta_i|+(1+|g_i|)/\lambda,\qquad
 \delta_t\le C_h(1+t)\lambda^4/\sqrt d \quad(0\le t\le m).
\]
For a child row through time $m-1$, either detached from the root or attached to an autonomous ordinary root, except with probability $3d^{-30}$,
\begin{equation}\label{eq:row}
 |K|\le C\lambda^2/\sqrt d,\qquad |q-1|\le C_h(1+H)\lambda^4/\sqrt d.
\end{equation}
The detached test needs no root marks.
\end{lemma}
\begin{proof}
Take $\delta_0=0$ and
\[
 \delta_{t+1}=[1+(2+C_1/\lambda)h_t\rho_t]\delta_t+C_2 h\lambda^3/\sqrt d .
\]
Put $a'=2+C_1/\lambda$. Since $1+h_t\rho_t=\varrho_t/\varrho_{t+1}$, Bernoulli's inequality gives
\[
 \prod_{t=j}^{m-1}(1+a'h_t\rho_t)
 \le (\varrho_j/\varrho_m)^{a'}\lesssim_h(1+m)/(1+j).
\]
Here $\log H\le\lambda$. Summation gives the stated bound and $\delta_t=o(1/\lambda)$.

Induct on $m$ with success defined solely by the root inequalities through $m$. They are measurable and invariant under simultaneous reversal of all initial marks. Conditional on root count $d+O(\sqrt d\,\lambda)$, the autonomous child tests through $m-1$ are independent. The chance of three failures is at most $(2d)^3d^{-90}$. The count restriction, first two levels' $W\le C\lambda$ and the child second moment test with error $C\lambda/\sqrt d$ cost $O(e^{-c\lambda^2})$. For each $t<m$ multiply $g_v\widehat y_v^{(t)}$ by the autonomous success indicator of child $v$, where hats denote detachment. These independent centered variables are bounded in modulus by $2|g_v|W_v$ and have uniform exponential moments. Bernstein's inequality gives absolute sum divided by $d$ at most $C\lambda/\sqrt d$ except with probability $O(He^{-c\lambda^2})$ over all times.

Intersect now with Lemma~\ref{lem:coarse} and root goodness. Even exceptional children obey $|\widehat y_v|\le C_h(1+t)W_v$. Expanding squares and using $d^{-1}\sum|\zeta_v|W_v'\le1+C/\lambda$, $d^{-1}\sum(W_v')^2\le C$, gives
\begin{align*}
 |\widehat K|&\le C[\lambda/\sqrt d+\lambda^2(1+t)/d],\\
 |\widehat q-1|&\le(2+C/\lambda)\delta_t+
 C\lambda/\sqrt d+C\lambda^2(1+t)^2/d .
\end{align*}
The last terms pay for both exceptions. All probabilities just listed sum to less than $d^{-30}$ for large $d$.

Verify the root inequalities forward on this event. Through time $t$, $|s_i^{(j)}|\le C\lambda \varrho_j/\sqrt d$ under the induction in time. Reattachment changes the child state vector at $t$ by at most $C_h\lambda^2(1+t)\varrho_t/d$ by \eqref{eq:parent}. Divide by $\varrho_t$ and use the bounded detached norm to bound both moment changes by $C_h\lambda^2(1+t)/d$. The exact recursion is
\[
 y_i^+=y_i+h_t[\rho_t(1-q)y_i+g_i K].
\]
Use $|y_i|/W_i'\le1+\delta_t$, $|g_i|/W_i'\le\lambda$ and $\rho_t(1+t)^2/d\le C_h/\sqrt d$. The recurrence for $\delta$ dominates for large fixed $C_1,C_2$. This proves the induction without compounding the failure rate over generations. The moment bounds also give \eqref{eq:row}, since $H\lambda^2/\sqrt d=o(1)$. The last row uses only depth $m$.
\end{proof}

\section{From a weak center to an expanding set}\label{ap:trigger}
The construction uses the variables of Appendix~\ref{ap:trees}. Throughout the local calculation $\tau_i=g_i/\sqrt d$ and $s_i^{(0)}=\zeta_i/\sqrt d$ before either common multiplier is applied. We first derive an effective two-dimensional recursion for each center, then choose the bridge trajectory. Let $o$ denote the bridge, $I$ the bridge and its $k$ centers, and $S_i^I=\sum_{v\sim i,\,v\in I}s_v^2$. Define
\[
 \mathcal B=dku^2+k\lambda+H\lambda,\qquad \xi=d^{-40(N+5)} .
\]
\begin{lemma}\label{lem:trigger}
With probability at least $e^{-C\mathcal B}$ in the marked tree, some $m\le N+1$ works simultaneously for all multipliers of the two original mark columns in $[1-\xi,1+\xi]$. At time $m$,
\begin{equation}\label{eq:fire}
 |s_o|>1,\quad Q_i^\star<4,\quad hS_i^I>6,\quad
 |s_i|\sqrt{S_i^I}>16|\tau_i|\quad(i\in I).
\end{equation}
On the full graph $|s_o^{(m+j)}|\ge2^{(3^j-1)/2}$ for all $j\ge0$, regardless of subsequent exterior states.
\end{lemma}

\subsection{Subtracting the autonomous response}
Work in the environment of Lemma~\ref{lem:coarse}. Require \eqref{eq:row} on the detached children of each center and of the control vertex. At every ordinary child of a center require the autonomous root estimate, the attached child-row estimate, goodness and $W\le C\lambda$. Require also $|d^{-1}\sum g_i^2-1|\le C\lambda/\sqrt d$ on each center's children, by the count and Gaussian estimates above. These tests through $N+1$ have enough depth. Their joint cost is $o(1)$ in failure probability by summing over $O(d^2)$ expected positions, whose existence depends only on ancestral counts. They use no marks of the centers, control or bridge.

Fix every center truth $u_i$ and initial state in $u\pm d^{-2}$, with the bridge truth zero. Analyze one center, with state $c$, for arbitrary prefixes of bridge inputs $v$ satisfying
\begin{equation}\label{eq:budget}
 |v|\le\lambda^{-1/2},\qquad \sum_{\mathrm{inputs}} h v^2\le3/\lambda .
\end{equation}
The estimates include the output of the last admissible input. Lemma~\ref{lem:coarse} gives $c^2\le C_h(1+t)u^2$. For an ordinary child write $y^0$ for its autonomous normalized state, and $q^0,K^0$ for the moments of its children in that autonomous system. Then
\[
 |y^0|\le C\lambda,\quad |q^0-1|\le C_h\lambda^{-26},\quad
 |K^0|\le C\lambda^2/\sqrt d .
\]
For this child put $D_m=\max_{j\le m}|y^{(j)}-(y^0)^{(j)}|$. Applying \eqref{eq:parent} one level lower to the two paths of the child bounds the difference of its children's $s$ vectors by
\[
 \frac{C\lambda}{d}\sum_{j<m}h \varrho_j D_m
 \le C_h\lambda(1+m)\varrho_m D_m/d .
\]
After division by $\varrho_m$ this is $o(1)$ even using $D_m\le C_h\lambda\sqrt H$. Thus
\begin{equation}\label{eq:relative}
 |q-q^0|+|K-K^0|\le C_h\lambda H D_m/d .
\end{equation}
Keeping $D_m$ here is essential when the center is small.

Set $C_t=c/\varrho_t$ at time $t$ and define two scalars $A_0=1,\ B_0=0$ by
\[
 P=1-h_t c^2,\qquad A^+=PA,\qquad B^+=PB+h_tu_i C_t,\qquad
 M_m=\max_{j\le m}(|C_j|+|B_j|).
\]
Here $A$ describes the attenuation of the autonomous trajectory, and $B$ is the response along the child truth marks. The time-indexed $B_t$ is local to this calculation. Since $|C_t|\le C_h(1+t)u$, we have $0\le A\le1$, $u/2\le M_m\le C_h\lambda^4$, and $1-A\le C_h\lambda M_m^2$ through $m$, using $\sum h\rho_t=O_h(\lambda)$. For a child of mark $g$ put $\epsilon=y-Ay^0-Bg$. Subtract the autonomous update from
$y^+=Py+h_t u_i C_t g+h_t[\rho_t(1-q)y+gK]$ to obtain
\begin{align*}
 \epsilon^+={}&[P+h_t\rho_t(1-q^0)]\epsilon\\
 &+h_t\{\rho_t(1-q^0)[(1-P)Ay^0+Bg]+\rho_t(q^0-q)y\\
 &\hspace{37mm}+g[(1-PA)K^0+K-K^0]\}.
\end{align*}
The old-error products are bounded by $\exp(C_h\lambda^{-26}\sum h\rho_t)\le2$. Writing $M=M_m$, using $\rho_t|y|\le C\lambda$ and \eqref{eq:relative}, we get
\[
 \max_{j\le m}|\epsilon^{(j)}|
 \le C_h\left[\lambda^{-24}(M+M^2)
 +\frac{\lambda^4 H}{\sqrt d}M^2+\frac{\lambda^2 H^2}{d}D_m\right].
\]
Here are the three sums explicitly. Throughout the prefix,
$h_t\le2h$, $|g|+|y^0|\le C\lambda$, $1-P=h_t\rho_t C_t^2$
and $1-PA\le C_h\lambda M^2$. The last bound follows by summing
$1-P$ through the current input, using $\sum_{t<m}h_t\rho_t=O_h(\lambda)$.
Thus the first forcing term contributes at most
\[
 C_h\lambda^{-26}\sum_{t<m}h_t\rho_t
  \big(h_t\rho_t M^2\lambda+M\lambda\big)
 \le C_h\lambda^{-24}(M+M^2).
\]
For the detached cross moment, the same attenuation estimate gives
\[
 \sum_{t<m} h_t |g|(1-PA)|K^0|
 \le C_h H\lambda\cdot\lambda M^2\cdot\lambda^2/\sqrt d.
\]
Finally the reattachment terms contribute at most
\[
 \sum_{t<m}h_t\big(\rho_t|y|\,|q-q^0|+|g|\,|K-K^0|\big)
 \le C_h H\lambda\cdot\lambda H D_m/d .
\]
These bounds hold for every shorter prefix with the same $M,D_m$.
Using $M\le C_h\lambda^4$ and $H/\sqrt d=O_h(\lambda^{-30})$,
the three bounds are $O_h(\lambda^{-20}M),O_h(\lambda^{-22}M),O_h(\lambda^{-58}D_m)$. Write $E_m=\max_{j\le m}|\epsilon^{(j)}|$.
The decomposition of $y-y^0$ gives
$D_m\le C_h(\lambda^2M^2+\lambda M)+E_m\le C_h\lambda^6M+E_m$.
Consequently $(1-C_h\lambda^{-58})E_m\le C_h\lambda^{-20}M$.
The left coefficient exceeds $1/2$ eventually. This preserves the
relative bound even at the initial scale $M\asymp u$.

Average over the children of the center. Their $A,B$ coincide. For $\omega=\lambda^{-12}$ we obtain
\[
 d^{-1}\sum g y=B+O_h(\omega M_t),\qquad
 d^{-1}\sum y^2=A^2+B^2+O_h(\omega).
\]
Indeed the detached cross term divided by $M_t$ costs at most $C\lambda^2/(u\sqrt d)$, and the square error is bounded by
$C_h[\lambda^{-26}+\lambda^2(1+M_t)^2/\sqrt d+\lambda^{-20}M_t(1+M_t)]$.
Multiplying the two moment estimates by $u_i\varrho_t$ and $\rho_t|c|$, respectively, bounds the forcing and damping errors. Since $u_i\le 2u$, setting $b_c=\varrho_t B_t$ gives
\begin{align}
 c^+&=[1-h(A^2\rho_t+b_c^2+v^2)]c+hu_i b_c+h e_c,\label{eq:center}\\
 b_c^+&=[1-h(\rho_t+c^2)]b_c+hu_i c,\qquad
 |e_c|\le C_h\omega(\rho_t|c|+u\varrho_t M_t).\nonumber
\end{align}

\subsection{Growth and retention of the center amplitude}
We prove $c\ge\sqrt u/8$ from $J$ through the last output allowed by
\eqref{eq:budget}. First we control the imbalance without tracking the
product of the two amplitudes. Write $D=b_c^2-c^2$. We claim that
\[
              0\le b_c\le2\sqrt u,\qquad D_+=o(u)
\]
as long as $c$ is nonnegative at all preceding inputs. Here $D_+$ denotes
the positive part. To see this, the crude center bound and $Nu=O_h(\lambda^2)$
give $|c|\lesssim_h u\sqrt{1+t}\lesssim_h\sqrt u\,\lambda$.
Iterating the second line of \eqref{eq:center} gives
$|b_c|\lesssim_h u^2(1+t)^{3/2}$, since its diagonal lies in $[0,1]$.
Consequently $\rho_t|b_c|\lesssim_h u^{3/2}\lambda$,
$|b_c|\lesssim_h\sqrt u\,\lambda^3$, and
$|\Delta b_c|\lesssim_h u^{3/2}\lambda^5$ for a one-step increment.
Using $M_t\lesssim_h\lambda^4$ and $\varrho_t|c|\lesssim_h u$ gives
\[
 \sum_{t<N+1}\big[(\Delta b_c)^2+2h|ce_c|\big]
 \lesssim_h N(u^3\lambda^{10}+\omega u^2\lambda^4)=o(u),
\]
where sums stop at the end of the prefix.

In $D^+-D$ the mixed forcing and the two cubic contributions
cancel. Dropping $-(\Delta c)^2$ and using $A^2\le1$ yields
\[
 D^+\le[1-2h(\rho_t+v^2)]D+2hv^2 b_c^2+2h|ce_c|+(\Delta b_c)^2.
\]
The coefficient of $D$ lies in $[0,1]$. Hence while $b_c\le2\sqrt u$,
iteration gives $(D^+)_+\le8u\sum hv^2+o(u)=o(u)$.
Conversely, if $b_c\ge 3\sqrt u/2$ and $D_+=o(u)$ then $c\ge0$
implies $cb_c>u_i$, so $0\le b_c^+\le b_c$. Below that threshold
the increment is $o(\sqrt u)$ and $b_c^+\ge0$. This closes the
joint induction from $b_c=0$.

For growth put $T=C_t+B_t$ and stop at the first $c+b_c\ge\sqrt u/2$.
While both components are nonnegative and $M_t\le2T$, the error in
$C_{t+1}$ is at most $C_h h_t\omega[(\rho_t+2u)C_t+2uB_t]$.
The diagonal factors are $1+h_t[(1-A^2)\rho_t-b_c^2-v^2]$ and
$1-h_t c^2$, with cross coefficients $h_tu_i$, so positivity persists.
Since $(c+b_c)^2<u/4$, addition gives
\[
 T^+\ge [1+h_t(u/2-v^2-O_h(\omega)\rho_t)]T .
\]
Every subproduct of these factors is at least $1-o(1)$ by
\eqref{eq:budget} and $\sum h_t\rho_t=O_h(\lambda)$, closing $M_t\le2T$.
As $T_0=(1+o(1))u$ and $\varrho_J\gtrsim_h J^{-1/2}$, failure to hit
by $J$ contradicts $T_J\ge(u/2)\exp(huJ/3)$.
To locate the hit after $j_0=\lceil8/(hu)\rceil$, put $x=|c|+|b_c|$.
By \eqref{eq:center} and $M_t\lesssim_h\lambda^4$,
\[
 x^+\le[1+h(2u+C_h\omega\rho_t)]x+C_h h\omega u\varrho_t\lambda^4.
\]
Through $j_0$ the product is bounded and $\sum h\varrho_t=O_h(u^{-1/2})$.
Thus $x=O_h(u+\omega\lambda^4\sqrt u)=o(\sqrt u)$ there.

At the hit, $D_+=o(u)$ forces $c\ge\sqrt u/5$. Thereafter maintain
$c+b_c\ge\sqrt u/3$ and $c\ge\sqrt u/8$. In fact $\rho_t\le u/16$,
$|e_c|=o(u^{3/2})$ and the diagonal losses are $o(1)$, so both outputs
are nonnegative. Above $\sqrt u/2$ the sum loses at most a fraction
$o(1)$ per step. Between the thresholds, $cb_c\le u/16$ and addition
in \eqref{eq:center} gives a multiplier at least
$1+h[u_i-cb_c-\rho_t-v^2-o(u)]\ge1-hv^2$. The product over any
excursion is at least $1-\sum hv^2\ge1-3/\lambda$. Thus the sum cannot
cross $\sqrt u/3$ and the imbalance bound precludes $c<\sqrt u/8$,
including at the last output.

\subsection{Choosing the bridge input}
Temporarily set the initial bridge state to zero as well as its truth. It stays zero and separates the branches. The control vertex has truth zero and initial mark $\zeta\in[1,2]$. Its value satisfies
\[
 w^{(m)}(\zeta)=\zeta\prod_{j<m}(1-h S_{\mathrm{child}}^{(j)}(\zeta)).
\]
It is bounded by 2. Relative to its detached forest, \eqref{eq:parent} gives child-state difference $O_h(H/d)$. Dividing by $\varrho_j$ and applying \eqref{eq:row} gives
$S_{\mathrm{child}}^{(j)}=\rho_j[1+O_h(\lambda^{-26}+H^{3/2}/d)]$. Hence the product is $(1+o(1))\varrho_m$. Including the control as level 1, Lemma~\ref{lem:forest} bounds the difference of the first two levels in $w$ units by $e^2|\zeta-\zeta'|$. Each child energy therefore changes by at most $C|\zeta-\zeta'|/\sqrt d$. Through $J$ the log product changes by $O_h(J/\sqrt d)|\zeta-\zeta'|$. Since $\log\zeta$ has slope at least $1/2$, the secant slope of $(w^{(m)})^2/d$ is at least $c\rho_m/d$. Other branches are unchanged. Excluding all $\zeta$ for which $|1-hS_o^{(j)}|<d^{-5}$ for some $j<J$ removes length at most $C_h J(1+J)d^{-4}=o(1)$.

Fix a remaining control. Vary $v^{(0)}$ from 0 to $d^{-100J}$. On the unit neighborhood of the zero-bridge inputs, states and truths are bounded by $d+1$. Each edge contributes derivative row sum at most $6h(d+1)^2$ in joint state and truth coordinates, so the update and bridge multiplier have sup-norm Lipschitz constants at most $d^{10}$. Restricting to shrinking levels gives a difference below $d^{-50J}$ through $J$. Thus the right endpoint has
$|v^{(J)}|\ge d^{-100J}(d^{-5}/2)^J\ge d^{-106J}$, and all trial prefixes through $J$ satisfy \eqref{eq:budget}.

Set $v_*=\lambda^{-1/2}$ and $G=hku/64-1\ge\sqrt\kappa$ for large $d$.
From $J$ until first crossing $v_*$ in magnitude, the center bound gives
$|v^+|\ge G|v|$. Indeed the current centers use only earlier inputs.
Summing the earlier gains backwards, the budget including a current
input of magnitude at most $v_*$ is bounded by
$o(\lambda^{-1})+h/[\lambda(1-G^{-2})]<3/\lambda$.
This closes the induction. Without a crossing by $N$, the right
endpoint would satisfy
$\log|v^{(N)}|\ge-106J\lambda+(N-J)\log G\ge4J\lambda$, a contradiction.
The left endpoint remains zero. The maximum magnitude through $N$ is continuous in the initial value since the actual finite trajectories are polynomial. Choose a trial with maximum exactly $v_*$. One step after first attainment, at some $m\le N+1$,
\[
 |v^{(m)}|\ge(hku/64-1)v_*\to\infty,\qquad c_i^{(m)}\ge\sqrt u/8
\]
for every center. Only bounded old inputs were required.

\begin{namedproof}{Completion of Lemma~\ref{lem:trigger}}
Perturb the four Gaussian marks at the bridge and control by at most $\xi$ each and both column multipliers by at most $\xi$. The same derivative estimate bounds the output change by $C d^{10(N+2)+2}\xi=o(d^{-10})$. Full truth energies are below 4 by the child moments and $ku^2=o(1)$. Internal state energies at the bridge and centers exceed $ku/100$ and a quantity tending to infinity, respectively. Center truths are bounded by $2u$, giving \eqref{eq:fire} with slack.

The center marks in each column lie in $\sqrt d(u\pm d^{-2})$. Gaussian density integration costs at most $C(dku^2+k\lambda)$ in negative log probability. For \emph{every} such configuration the four remaining marks have a successful box of half-width $\xi$ with bounded center, costing at most $C(1+H\lambda)$. The event is measurable by taking minima of continuous margins over the compact multiplier square, then a finite union over $m$. Integration of sections needs no measurable choice of the trial value. The ordinary environment has probability $1-o(1)$.

The deterministic criterion \eqref{eq:escape-main} now gives the claimed
growth, since the bridge starts this phase with magnitude above one.
\end{namedproof}

\section{Realizing the local events and covering all times}\label{ap:graph}
We transfer both local tests to the entire graph by one concentration
argument. A single edge can affect few \emph{passing} roots, even on
graphs of unbounded maximum degree.

\paragraph{One budget for both ranges.}
The only remaining scale condition is
\begin{equation}\label{eq:price}
 S=dku^2+k\lambda+H\lambda^2=o(\min\{d,\ell\}).
\end{equation}
In the power range $S=O_h(d^{1-a+b})$ since $a<1/2$ and
$1-a+b<1/\alpha$. Appendix~\ref{ap:explicit} checks the other row.

\subsection{Concentration of local statistics}
Work with the raw Gaussian columns. Require an induced tree to radius
$R=H+5$ and degrees at most $2d$ throughout that ball. Use the child
order given by discovery with ties broken by label. The trigger test
is the simultaneous event of Lemma~\ref{lem:trigger}. For the ordinary
test require $W\le C\sqrt H\lambda$ throughout the ball,
$|s|\le d$ in the shrinking domain, and at the root $i$
\begin{equation}\label{eq:ordinary}
 |w_i^{(t)}/\varrho_t-\zeta_i|\le C_h(1+t)\lambda^4 W_i/\sqrt d
 \qquad(0\le t\le H).
\end{equation}
On the Poisson tree this last test, including the ball requirements,
fails with probability at most $3d^{-30}$ by Lemmas~\ref{lem:coarse}
and~\ref{lem:root} and the mark and degree tails. Imposing the same
degree restriction on triggers costs at most $e^{-\Omega(d)}$.

For one root we can couple the tests to their Poisson versions with
error at most $O(V^2d^2/n+Ve^{-cd})$, where $V=(3d)^{R+3}$.
Indeed breadth-first exploration checks degrees out to depth $R$,
aborting at excess degree or a collision, including a surplus edge
inside the last layer. At most $V$ vertices are discovered before stopping.
At each vertex the fresh count is binomial with $n-O(V)$ trials.
Use the Poisson approximation of \citet{lecam}, replacing each Bernoulli by a Poisson of mean $p$ and adding
the omitted means, at cost $O(np^2+Vp)$ per vertex. At most $V^2$
other unqueried edges between discoveries can cause collisions.
Marks couple exactly in discovery order. Since $\log V=O(H\lambda)=o(S)$,
the error is $o(e^{-C_0 S})$ for every fixed $C_0$.

For any statistic $|Z_i|\le L_0$ of this marked ball and its degrees,
zero on failure of the ball requirements, let $Z=\sum_i Z_i$.
Changing a single mark or edge changes $Z$ by at most $B_0=8L_0 V$.
Indeed an affected root passing before or after the change has a path
of length at most $R$ to a changed endpoint in that passing graph.
For an edge change, the prefix to the nearer endpoint avoids that edge,
so it is present even if the passing graph lacks the edge.
All vertices of this path have degree at most $2d$. Counting such paths
backwards in both graphs gives the bound. Expose the independent edges
and mark pairs one at a time. The conditional-mean increments have
absolute value at most $B_0$ and conditional variances at most $pB_0^2$
per edge (the increment is a centered Bernoulli times a difference
of conditional means) and $B_0^2$ per mark pair. The resulting martingale bound \citep{freedman} is
\begin{equation}\label{eq:tv}
 \PP\{|Z-\EE Z|>x\}\le
 2\exp\left[-c\min\left\{\frac{x^2}{n(1+d)B_0^2},\frac{x}{B_0}\right\}\right].
\end{equation}
Indeed for either sign and $0\le t\le1/B_0$, an increment $D$ has
conditional exponential moment at most $\exp(t^2\EE[D^2\mid\mathrm{past}])$
by $e^y\le1+y+y^2$ on $[-1,1]$. Iterate and optimize.
For $L_0=d^{O(1)}$ and $x=n^{1-o(1)}$ this costs at most $\law$.

For the trigger indicator the coupling gives mean at least
$e^{-CS}$. Take $x=ne^{-CS}/2$. With the stated probability at least $ne^{-CS}/2$
roots pass. Greedily retaining one and deleting its neighbors gives
$m_0=n^{1-o(1)}$ pairwise nonadjacent triggers since each has degree at most $2d$.

\subsection{Early error on ordinary coordinates}
For the ordinary passing set $G_0$, \eqref{eq:tv} on its indicator gives
$|G_0^c|\le nd^{-10}$ (take $x=nd^{-10}/2$). Apply it again with
$x=nd^{-6}$ to $g_i^2,\zeta_i^2,g_iw_i^{(t)}$, each set to zero off
$G_0$, simultaneously for $t\le H$. They are bounded by $CH\lambda^2$.
The first two expectations are $1+O(d^{-15})$ by Cauchy--Schwarz and
the failure probability. The third vanishes by reversing the entire
initial column. Hence on $G_0$ both raw columns have squared norm
$n(1+O(d^{-6}))$ and the signed sum is $O(nd^{-6})$.

Chi-square tails place both normalization factors in $1\pm\xi$
except with probability $4e^{-cn\xi^2}=\law$. Triggers already allow
these changes. On ordinary balls the derivative bound in
Appendix~\ref{ap:trigger} gives perturbation at most
$d^{10H+3}\xi=d^{-20N+3}$ in $w$ units, closing the unit-neighborhood
induction on shrinking levels. Since $\sum_{G_0}W_i^2=O(n)$ and
$(1+H)\lambda^4/\sqrt d=o(1)$, \eqref{eq:ordinary} yields the three
restricted estimates in Section~\ref{sec:analysis} (early stopping).
In particular the full absolute direction cosine is
$O_h(d^{-3}\sqrt H)+O(d^{-3})=o(1)$ by Cauchy--Schwarz on the complement.
On $G_0^2$ the diagonal and observed entries contribute at most $Cn(1+2d)(H\lambda^2/n)^2=o(H^{-2})$.
The restricted distance and outer-product bounds there now give the early
margins since $d^{-3}=o(\rho_t)$ and $d^{-6}=o(\rho_t^2)$.

\subsection{Late error on separated bridges}
At $t=N+1+j$ all $m_0$ triggers have grown for at least $j$ steps. Counting ordered pairs of distinct bridge roots, all missing, gives
\[
 \|\xt t\|_2^2\ge p m_0\,2^{3^j-1},\qquad
 \|\miss(\xt t(\xt t)\tr)\|_{\F}^2
 \ge p^2m_0(m_0-1)2^{2(3^j-1)} .
\]
Both bounds diverge with $j$ and are uniformly large for $j\ge\lceil4\lambda\rceil$ since $3^j\gg\ell$ and $p\ge1/n$. Subtracting the truth costs at most one in norm. This interval starts before $H$, so there is no uncovered time. Taking the union of the preceding exceptional events proves Theorem~\ref{thm:lower}.

\section{Recovery via terminal signal matching}\label{ap:dense}
We now prove Theorem~\ref{thm:upper}, for fixed $h=\eta/2\in(0,1/128]$. In Appendices E and F constants
may depend on $h$. In particular, warm-up and capture lengths may grow
as $h$ decreases. We use $40\ell\le hT_n<40\ell+h$, $T_n=O_h(\ell)$
and $1-16h\ge7/8$. The difficulty is that an iterate depends on every incident row tested against it. We first control the full-vector discrepancy with a trajectory independent of one row for each \emph{fixed} initial parameter. The parameter used for comparison will depend on the row.

\subsection{A family of initial conditions}
Use the scaled inner product $\ip{\bm v}{\bm w}=n^{-1}\bm v\tr\bm w$, norm $|\bm v|=\sqrt{\ip{\bm v}{\bm v}}$, and $\bm v\otimes\bm w$ for $\bm z\mapsto\bm v\ip{\bm w}{\bm z}$. Write $\vX=\sqrt n\,\xs$, $\vV^{(t)}=\sqrt n\,\xt t$. Conditional on two Haar orthogonal columns $\vX,\vU$ of length $\sqrt n$ and the graph, the initial point is
\[
 \vV^{(0)}(a)=a\vX+\sqrt{1-a^2}\vU,\qquad -1\le a\le1,
\]
with $a$ independent of this environment and density at most $C\sqrt n$. This follows by taking the normalized orthogonal component of the start as the second direction. Work simultaneously for the entire arc. With pointwise powers and products let
\begin{align*}
 \cP&=\Adj/d,\quad \cJ=\ind\otimes\ind,\quad \bm B=\cP-\cJ,\quad
 \cM=\D{\vX}\cP\D{\vX},\\
 \bm Q(\bm v)&=\cP\bm v^2,\qquad \bm K(\bm v)=\cP(\vX\bm v),\qquad
 \vV^+=(\ind-h\bm Q(\vV))\vV+h\cM\vV .
\end{align*}
A superscript $\circ$ deletes all edges incident to a specified vertex, keeping the vertex and divisor $d$. For auxiliary iterations only, on either graph use
\begin{equation}\label{eq:cap}
 q_i=\min(Q_i,16),\quad c_i=\min(1,4/\sqrt{Q_i}),\quad
 \Psi_i(\bm v)=(1-hq_i)v_i+h X_i c_i K_i .
\end{equation}
Set $c_i=1$ when $Q_i=0$. Write $\bm Z^{(t)}$ for the deleted iteration from the arc. Put $\nu=\log\ell$, $\delta=\nu/\ell$, $s=\sqrt{\ell/d}$ and use the following choices for a fixed exponent $A_*>6$ fixed below:
\[
 R=\begin{cases}1/(K\nu),&K\ell^2\nu\le d\le\ell^{A_*},\\
 \nu/\ell,& d>\ell^{A_*},\end{cases}\qquad \beta=\sqrt R .
\]
Call these ranges intermediate and dense. In both, $\ell^2/d\le R$, $s\le R$, $\ell R\ge\nu$ for large $n$. Write $\epsilon$ for an arbitrarily small bound of order $C/\sqrt K+o(1)$ in the intermediate range and $o(1)$ in the dense range. Dense estimates up to the choice of $A_*$ hold already for $d\ge\ell^6$, independently of $A_*$. Constants in the intermediate range may depend on the chosen exponent.

\subsection{Uniform environment bounds}
We construct events in the environment with total exceptional probability $O(n^{-50})$. In the estimates below one can first prescribe larger fixed polynomial exponents before taking unions. Set $W_i=1+|X_i|+|U_i|$, $H_*=\{i: W_i^2>L_0\nu\}$, with $L_0$ large. Use subscripts $H_*$ and $L_*$ for zero extensions of restrictions to this set and its complement.

Fix any absolute box constant $C_1>0$ before drawing the environment. The following estimates hold jointly with probability $1-O(n^{-50})$ for that choice, with constants allowed to depend on $C_1$. The deterministic bound following the proof specifies how large to take $C_1$.

\begin{lemma}\label{lem:environment}
Degrees are at most $2d$, $\max W_i\le C\sqrt\ell$, $\max_i |Q_i(\vX)-1|\le Cs$, $\max_i Q_i(\bm W)\le C$, and
\begin{align}
 |\bm W_{H_*}|&\le\ell^{-90},&
 \max_i Q_i(\bm W_{H_*})&\le C(\ell/d+\ell^{-200}).\label{eq:tail}
\end{align}
For all $\bm v,\bm w$ in the box $|v_i|,|w_i|\le C_1\sqrt\ell W_i$,
\begin{align}
 \|\bm B\|_{\op}&\le C/\sqrt d,\quad
 \|\D{\bm W}\bm B\D{\bm W}\|_{\op}\le Cs,\quad
 \|\D{\vX}\bm B\D{\bm v}\|_{\op}\le C\beta,\label{eq:sp}\\
 \|\D{\bm v_{L_*}}\bm B\D{\bm w_{L_*}}\|_{\op}
 &\le C\ell\sqrt{\nu/d},\qquad \max_i Q_i(\bm v_{H_*})\le CR.\nonumber
\end{align}
If $\delta\le|\bm v|^2\le2$, then $\ip{\bm v^2}{\cP\bm v^2}\ge c|\bm v|^4$.
\end{lemma}
\begin{proof}
Apply binomial tails at deviation $C\sqrt{d\ell}$ and chi-square concentration for the Gaussian sums on fixed neighborhoods and for the common denominator. For two independent Gaussian columns collected in $\bm G$, the event $\bm G\tr\bm G/n\succeq\id/2$ fails with probability $e^{-cn}$ by scalar concentration on a fixed net in dimension two. Orthogonalizing gives $W_i^2\le Z_i'=C(1+\|\bm G_{i,\cdot}\|_2^2)$. Use these independent envelopes unconditionally. For a small fixed $c$ and large $L_0$,
$\EE\exp(cZ_i'\ind_{\{Z_i'>L_0\nu\}})\le1+\ell^{-210}$.
The row moment is at most $\exp(d\ell^{-210})$. Chernoff at $C(\ell+d\ell^{-200})$ and globally at $n\ell^{-180}$ proves \eqref{eq:tail}. The second term in the row bound matters even for a complete graph.

Use \citet[Corollary 3.12 and Remark 3.13]{bvh}: for a symmetric matrix with independent centered upper entries bounded by $b_0$, maximum row variance sum $\sigma_0^2$, the operator norm exceeds $C\sigma_0+t$ with probability at most $n\exp(-ct^2/b_0^2)$. Conditional on the columns, the pairs $(\sigma_0,b_0)$ for weights $\ind,\bm W,\bm W_{L_*}$ on both sides of the centered matrix are bounded respectively by constant multiples of
\[
 (d^{-1/2},1/d),\qquad (\sqrt{\ell/d},\ell/d),\qquad
 (\sqrt{\nu/d},\nu/d).
\]
Take $t=Cb_0\sqrt\ell$ and add the missing diagonal mean $O(\ell/n)$. Diagonal contractions and the box factors now give \eqref{eq:sp}, including $\|\cM-\vX\otimes\vX\|_{\op}\le Cs$.

Finally $\bm v_{L_*}^2$ has mass at least $n|\bm v|^2/2$ and entries bounded by $D=C\ell\nu$. After division by $D$ it is a convex combination of indicators of sizes rounding its mass down or up, since a vertex of a box cut by a sum constraint has at most one fractional coordinate. For any two sets of sizes at least $m_*=\lfloor n\delta/(3D)\rfloor$, the sum of adjacency entries across them is at least $p$ times the product of sizes divided by three. Indeed, even for overlapping sets the independent edge weights are at most two and the diagonal omission is negligible. The lower tail $\exp(-cp|I||J'|)$ beats the count since $pm_*\gtrsim K\nu$ in the intermediate range and $\log(en/m_*)=O(\nu)$, with more slack in the dense range. Apply the convex combination twice.
\end{proof}

By Cauchy--Schwarz $(c_i K_i)^2\le Q_i(\vX)q_i$, so
$\Psi_i^2\le(1-hq_i)v_i^2+hX_i^2 Q_i(\vX)$ by convexity. Thus $|v_i^{(j)}|^2\le C(1+hj)W_i^2$ through $T_n$ on all auxiliary arcs. The original trajectory has this bound up to and including any output for which prior rows satisfy $Q_i\le2$. Since $1+hT_n\le 42\ell$ for large $n$, a fixed $C_1$ suffices, with room for sums and differences. Its choice uses only the truth row bound and the initial envelope.

On the box with $|\bm v|\le1.1$ the capped step differs in scaled norm from
$\mathcal G(\bm v)=(1-h|\bm v|^2)\bm v+h\vX\ip{\vX}{\bm v}$
by at most $h\epsilon$. Indeed for damping on high outputs use $16|\bm v_{H_*}|$ up to constants. On low outputs use $|q_i-|\bm v|^2|\le|(\bm B\bm v^2)_i|$. For any two bounded-radius box vectors, splitting inputs in \eqref{eq:sp} gives
\[
 |\D{\bm w_{L_*}}\bm B\bm v^2|\le C\ell\sqrt{\nu/d}\,|\bm v|
 +|\bm w|(\max_iQ_i(\bm v_{H_*})+|\bm v_{H_*}|^2)\le C\epsilon .
\] On saturated rows $D_v=\{Q_i(\bm v)>16\}$ we have $|\vX\ind_{D_v}|\le C|\D{\vX}\bm B\bm v^2|\le C\beta|\bm v|$, controlling the linear cap by the spectral estimate.

Switching graphs at identical input costs at most
\begin{equation}\label{eq:source}
 h\varepsilon_0,\qquad \varepsilon_0=C(\ell+\ell^3/\sqrt d)/\sqrt n .
\end{equation}
The central capped change is $O(h\ell)$. Each neighbor changes $Q,K$ by $O(\ell^2/d),O(\ell^{3/2}/d)$ respectively. Along edge interpolation $|K_i|\le C\sqrt{Q_i}$ controls the derivative of $c_i K_i$ on the saturated branch. Summing squares over $2d$ neighbors gives \eqref{eq:source}. Hence on both graphs the radius stays below $1+C\epsilon\le1.02$ by comparison with $r(1+h(1-r^2))$ at the upper boundary. For true paths this applies while the old rows are safe.

\subsection{Tests independent of the withheld row}
For each deleted vertex $i$, test the coordinatewise maximum $\bm v$ of absolute deleted states on every interval in $[0,T_n]$, including singletons, simultaneously on the entire arc. Always use the full $Q_i$ in these tests. In the dense range
\begin{equation}\label{eq:densetest}
 |\sqrt{Q_i(\bm v)}-|\bm v||=o(\beta).
\end{equation}
In the intermediate range take a sufficiently large fixed $L_b$ and set
\[
 (\bm v_s)_j=\operatorname{sgn}(v_j)\min(|v_j|,L_b\nu W_j),\qquad \bm v_e=\bm v-\bm v_s .
\]
This continuous clipping is nonexpansive coordinatewise. Then
\begin{equation}\label{eq:test}
 |\sqrt{Q_i(\bm v_s)}-|\bm v_s||\le C\beta,\qquad
 |\bm v_e|\le\ell^{-1/6}\ \Longrightarrow\
 \sqrt{Q_i(\bm v_e)}\le C\beta.
\end{equation}

To prove these statements first fix the columns and all nonincident edges. On a deterministic angular grid ($a=\sin\theta$) truncate squared entries in advance to the deterministic box bounds. In the dense case the bound $C\ell^2$ gives by Bernstein a root error $O(\ell\sqrt{\ell/d}+\ell/\sqrt n)$, including diagonal omission. In general a square cap $D$ and low-coordinate mean $\mu$ give deviation $C(\sqrt{\mu D\ell/d}+D\ell/d)$ at polynomial tails, hence root cost $C\sqrt{D\ell/d}$. For low coordinates of $\bm v_s$ use $D=C\nu^3$. For the excess restrict to low-coordinate means $\mu\le4\ell^{-1/3}$ and use $D=C\ell\nu$. Bounding the exponential by its endpoint chord gives
\[
 \PP\left\{\sum_{j\ne i}A_{ij}(\bm v_e)_j^2\ind_{\{j\in L_*\}}/d\ge A R\right\}
 \le\exp\left[-\frac{dAR}{D}\log\frac{AR}{e\mu}\right].
\]
For $\mu=0$ the tail vanishes. Otherwise the logarithm is at least $\nu/4$ eventually and $dR\ge\ell^2$, so fixed $A$ can pay any fixed grid exponent. High coordinates cost $O(\beta)$ by \eqref{eq:tail}. The omitted diagonal costs $O(\ell/\sqrt n)$.

For grid extension, if $|\dot Z_j|\le D'(W_j+|Z_j|)$ in angle, then
$|\dot Q_j|\le CD'\sqrt{Q_j}(1+\sqrt{Q_j})$ and $|\dot K_j|\le CD'(1+\sqrt{Q_j})$. The two branches give $|\dot q_j|+|(c_jK_j)^{\displaystyle\cdot}|\le CD'$, using $|K_j|\le C\sqrt{Q_j}$ on saturation. Also $W_j+|Z_j|\le C(W_j+|Z_j^+|)$ since $1-hq_j\ge7/8$. The derivative coefficient thus grows by at most a fixed factor per step from one. Finite compositions are absolutely continuous along the arc. An angular mesh $n^{-C_2}$ suffices for $o(\ell^{-2})$ errors, also under maxima and truncations. Take the conditional union first over the grid, vertices and intervals, then intersect with the environment bounds to remove the preliminary truncations and extend off-grid. The doubled small-norm allowance covers this extension. No chosen matching parameter occurs in the conditioning.
If $L\ge1$ is the preceding one-step derivative factor, then
$L^{T_n}\le L n^{40\log(L)/h}$. Choose $C_2>40\log(L)/h+5$
to absorb the box factors and the row norm conversion (at most $\sqrt n$),
then choose $A$ and the Bernstein tail constants to cover
$O_h(n^{1+C_2}\ell^2)$ tests with total error $O(n^{-50})$.
These choices are independent of $B_*,M_0,K$.

\subsection{Weak signals and radius control}
Fix any endpoint $t\le T_n$ and assume only at $j<t$ that
\begin{equation}\label{eq:safe}
 \max_i|\sqrt{Q_i(\vV^{(j)})}-|\vV^{(j)}||\le B_*\beta
\end{equation}
for fixed $B_*\ge1$. Induction using the radius bound gives all old rows at most 2. Put $r_j=|\vV^{(j)}|$, $\rho_j=r_j^2$, $\alpha_j=\ip{\vX}{\vV^{(j)}}$ (local notation). Let $w$ be the first $|\alpha_j|\ge b$ or $t$, whichever comes first, for a small fixed $b>0$. Write $D_0=1+h/4$.

\begin{lemma}\label{lem:weak}
With constants independent of $B_*$,
\[
 \rho_j\le C[(1+hj)^{-1}+\delta+D_0^{j-w}]\quad(j\le w),\qquad
 h\sum_{j<w}\rho_j\le C\nu,\quad h\sum_{j<w}|\alpha_j|\le C .
\]
Further $h\sum_{j<w}\max_i Q_i(\vV^{(j)})\le C_{B_*}\ell R$. For a fixed warm-up $J_0$ and $H_0\ge1$,
\[
 h\sum_{J_0\le j\le w-H_0}|\alpha_j|
 \le C(\sqrt\ell\,\nu^2/\sqrt d+\ell^{-50}+D_0^{-H_0}).
\]
\end{lemma}
\begin{proof}
For $\bm N=\cM-\vX\otimes\vX$ and its deleted analogue (subtracting the same rank-one matrix),
$|\bm N\bm v|\le C\nu|\bm v|/\sqrt d+\ell^{-70}$ on the box with bounded radius. Use the unweighted spectral estimate on the low block. High inputs have negligible mass, and high outputs are bounded by $C|X_i|\sqrt\ell$ by the box and row bounds. For a state in this box, $|(\cM-\cM^\circ)\bm v|\le C\ell^3/\sqrt n$: the central coordinate costs at most $C\ell$, and at most $2d$ others cost $C\ell^2/d$ each before the common $1/\sqrt n$ scaling. Expanding the true update gives
\begin{align}
 \alpha_{j+1}&=(1+h(1-\rho_j))\alpha_j+h g_j,\qquad
 |g_j|\le C(\nu r_j+\sqrt\ell\,\nu\rho_j)/\sqrt d+\ell^{-60},\label{eq:drift}\\
 \rho_{j+1}&\le\rho_j-ch\rho_j^2+Ch(\delta^2+\alpha_j^2).\nonumber
\end{align}
Indeed the cubic signal error is $-\ip{\vX\vV}{\bm B\vV^2}$. The low inputs have norms at most $C\sqrt{\nu}r_j$ and $C\sqrt{\ell\nu}\,r_j$, respectively. High terms use \eqref{eq:tail}. In the squared update the damping square costs at most $4h^2\ip{\vV^2}{\cP\vV^2}$ using $Q_i\le2$. Use Lemma~\ref{lem:environment} for the negative term, charging $\rho_j^2$ to $\delta^2$ below $\delta$, and Young's inequality with $\nu/\sqrt d\le\delta$ for linear errors.

While weak, $r^+\le r-hr^3+hb+h\epsilon$ brings the radius below $3/4$ by a fixed time $J_0$ and keeps it there. This also works with threshold $2b$. For $J_0\le j<w$ the multiplier in \eqref{eq:drift} is at least $1+7h/16$. Since $|g_j|\le C\delta+o(1)\rho_j$, Young's inequality gives
\[
 \alpha_{j+1}^2\ge (1+h/2)\alpha_j^2-Ch\delta^2-o(h)\rho_j^2 .
\]
Subtract $M$ times this inequality from the radius bound with $M$ a large fixed constant. For $U_j=\rho_j-M\alpha_j^2$,
\[
 U_{j+1}\le U_j-ch\rho_j^2+Ch\delta^2 .
\]
Hence $U_j\le C u_j$, where $u_j=(1+hj)^{-1}+\delta$. Indeed above a sufficiently large multiple of $\delta$, each step increases $1/U_j$ by at least $ch/2$ while $U$ stays positive. Once below that threshold it can overshoot by at most $Ch\delta^2$. Enlarge $C$ for the fixed prefix.

Now $\rho_j\le C u_j+M\alpha_j^2$. Substituting in the bound on $g_j$ and absorbing $o(1)M\alpha_j^2$ in the signal growth gives $|\alpha_{j+1}|\ge D_0|\alpha_j|-Ch u_j$ after warm-up. Summing backward from $w$ and using $u_{j+k}\le u_j$ yields $|\alpha_j|\le C(u_j+D_0^{j-w})$, hence the claimed radius bound. Its sum and \eqref{eq:safe} give the energy estimates. Cauchy--Schwarz in \eqref{eq:drift} now gives $h\sum_{j<w}|g_j|\le C\sqrt\ell\,\nu^2/\sqrt d+\ell^{-50}$. Summing the backward geometric estimate with these actual errors gives both signal bounds.
\end{proof}
\subsection{Matching the final signal of the weak phase}
For every deleted vertex and each $t$ as above, we claim that a point on the initial arc gives
\begin{equation}\label{eq:matching}
 \ip{\vX}{\bm Z^{(w)}}=\alpha_w,\qquad
 \sqrt n\max_{j\le t}|\vV^{(j)}-\bm Z^{(j)}|\le \exp(C_{B_*}\ell R).
\end{equation}
Both endpoints $\pm\vX$ are fixed on either graph. If $w=0$ use the same start, otherwise use continuity and $|\alpha_w|\le(1+h)b+\epsilon$. The matched deleted signal stays below $2b$ in magnitude before $w$.

Here is the capture argument for this last assertion and for later use. For $\mathcal G$ on the unit ball, absolute signal is nondecreasing and the orthogonal-to-signal ratio decreases by a factor at most $(1+h)^{-1}$ per step. Once the ratio is small, the signal grows by a factor bounded away from one until within any prescribed fixed tolerance of one. Starting at signal magnitude at least $b$ or $2b$, this takes a bounded number of steps. By uniform finite-time continuity, allowing initial norm $1+C\epsilon$ and per-step error $h\epsilon$ preserves capture into any fixed small ball around the same signed target, for sufficiently small $\epsilon$. A slightly larger ball of radius $v$ is invariant since the population contraction factor there is at most $1-h+h(3v+v^2)$. Short prefixes use only the steps present. In particular after reaching $2b$ the signal stays above $1.8b$ in magnitude, contradicting the matched endpoint.

\paragraph{The secant comparison.}
Write $\bm z=\vV^{(j)},\ \bm y=\bm Z^{(j)},\ \Del=\bm z-\bm y,\ \bm m=(\bm z+\bm y)/2$, $\theta=\theta_j=\ip{\vX}{\Del}$, $\bar{\bm q}=(\bm Q(\bm z)+\bm q(\bm y))/2$, $\bar\rho=(|\bm z|^2+|\bm y|^2)/2$. Compare on the original, undeleted graph first, then add \eqref{eq:source}. We have
\begin{align}
 \Del^+&=[\id-h\D{\bar{\bm q}}+h\vX\otimes\vX-2h\bm m\otimes\bm m]\Del+h\bm e,\label{eq:sec}\\
 |\bm e|&\le\epsilon|\Del|+\varepsilon_0,\qquad
 |\D{\vX}(\bar{\bm q}-\bar\rho\ind)|=o(1).\nonumber
\end{align}
For two safe true trajectories set $\varepsilon_0=0$. To verify the formula, on $D_y=\{Q_i(\bm y)>16\}$, $Q_i(\Del)\ge(4-\sqrt2)^2>4.2\ge|\Del|^2$. Thus $|\vX\ind_{D_y}|\le C|\D{\vX}\bm B\Del^2|\le C\beta|\Del|$ by \eqref{eq:sp}. Use $\cM\Del=\theta\vX+O(s|\Del|)$ in scaled norm and bounded $K_i(\bm z)$ to control the linear saturation. The final estimate follows from $|q_i(\bm v)-|\bm v|^2|\le|(\bm B\bm v^2)_i|$.

The damping difference is exactly $\D{\bar{\bm q}}\Del+\D{\bm m}(\bm Q(\bm z)-\bm q(\bm y))$. The parenthesis equals $2\D{\bm a}\cP(\bm m\Del)$ for secants $0\le a_i\le1$, equal to one off $D_y$. The mean secant error costs $O(\epsilon|\Del|)$ since
$|\bm m\ind_{D_y}|\le|\bm m_{H_*}|+C|\D{\bm m_{L_*}}\bm B\bm y^2|\le C\epsilon$
by the same low-output bound used for $\mathcal G$. For high outputs use $|Q_i(\bm z)-q_i(\bm y)|\le8\sqrt{Q_i(\Del)}$ and exchange sums, costing $C\beta|\Del|$. Low-to-low uses \eqref{eq:sp}. For high inputs on low outputs, split $\bm m_{L_*}=\bm z_{L_*}-\Del_{L_*}/2$ and use
\[
 \|\D{\bm z_{L_*}}\cP\D{\bm m_{H_*}}\|_{\op}
 \le\sqrt{\max_i Q_i(\bm z)\max_i Q_i(\bm m_{H_*})}\le C\beta,\quad
 \|\cP(\bm m_{H_*}\Del_{H_*})\|_\infty\le CR .
\]
These follow by weighted Cauchy--Schwarz and symmetry. The corresponding mean uses $|\bm m_{H_*}|=o(1)$. This proves \eqref{eq:sec} even when the deleted trajectory saturates.

Put $W'=|(\id-\vX\otimes\vX)\Del|$. Projecting \eqref{eq:sec} and using $0\preceq\id-h\D{\bar{\bm q}}-2h\bm m\otimes\bm m\preceq\id$ gives, for $j<w$,
\begin{align}
 |\theta^+|&\ge[1+h(1-\bar\rho-8b^2-\epsilon)]|\theta|
 -h(5b+\epsilon)W'-h\varepsilon_0,\label{eq:cone}\\
 (W')^+&\le(1+h\epsilon)W'+h(5b+\epsilon)|\theta|+h\varepsilon_0.\nonumber
\end{align}
On any fixed initial segment of weak states we can maintain $W'\le|\theta|/8+C\varepsilon_0$. Indeed the initial slope is at most $3b$ by the arc formula. With $e_0=10b+C\epsilon$, propagate a slope $k'$ by
$[(1+he_0)k'+he_0]/[1-he_0(1+k')]$ and absorb the additive errors over finitely many steps. First choose the fixed length, then shrink $b,\epsilon$. The same estimates control earlier $|\theta|$ by a constant times the final $|\theta|+\varepsilon_0$ on that segment.

\paragraph{A single reflected energy.}
Let $F_j=\max_i Q_i(\bm z)+r_j^2+R$ and $S=\id-2\vX\otimes\vX$. For $P_j=\ip{\Del}{S\Del}=|\Del|^2-2\theta^2$ we claim
\begin{equation}\label{eq:fine}
 P_{j+1}\le (1+ChF_j)P_j-\tfrac12 h\theta^2+Ch\varepsilon_0^2/R,\qquad J_1\le j<w .
\end{equation}
By the weak radius drift and \eqref{eq:safe}, $|\bm y|$ and $F_j$ here can be made arbitrarily small by fixing $J_1\ge J_0$ large, then $b,\epsilon$ small. We need no prior bound on closeness.

Put $D=\D{\bm q(\bm y)}$, $A=\ip{\Del}{D\Del}$ and write $\Del^+=\Del+h\bm v$ with
\[
 \bm v=\theta\vX-D\Del-\bm f+\bm e',\qquad
 \bm f=\D{\bm z}(\bm Q(\bm z)-\bm q(\bm y)).
\]
The row difference is at most $(\sqrt{Q_i(\bm z)}+\sqrt{q_i(\bm y)})\sqrt{Q_i(\Del)}$. Since $\ip{\bm z^2}{\bm Q(\Del)}\le F_j|\Del|^2$ by symmetry,
\[
 |\bm f|\le C\sqrt{F_j}|\Del|,\qquad
 |\ip{\Del}{\bm f}|\le A/4+CF_j|\Del|^2 .
\]
For the second bound, split the row factor into its two square roots.
The part with $\sqrt{Q_i(\bm z)}$ costs at most
$\sqrt{F_j}|\Del|\sqrt{\ip{\bm z^2}{\bm Q(\Del)}}$.
The other part costs at most $\sqrt A\sqrt{\ip{\bm z^2}{\bm Q(\Del)}}$
by Cauchy--Schwarz, giving $A/4+F_j|\Del|^2$.
The linear difference before switching graphs is $\bm c(\bm y)\cM\Del+(\ind-\bm c(\bm y))\cM\bm z$. Using $|\vX\ind_{D_y}|\le C\beta|\Del|$, $|K_i(\bm z)|\le C\sqrt{F_j}$, $|\Del|\le 2.04$ and $s\le R=\beta^2$ gives
$|\bm e'|\le C(F_j|\Del|+\beta|\theta|)+\varepsilon_0$.

Crucially $|\ip{\vX}{D\Del}|\le\sqrt{A\ip{\bm y^2}{\bm Q(\vX)}}\le 2|\bm y|\sqrt A$. Thus by Young's inequality and $|S\Del|=|\Del|$,
\begin{align*}
 2\ip{S\Del}{\bm v}
 &\le -2\theta^2-3A/2+8|\bm y||\theta|\sqrt A
      + C\sqrt{F_j}|\theta||\Del|+CF_j|\Del|^2+2\varepsilon_0|\Del|\\
 &\le -3\theta^2/2-A+CF_j|\Del|^2+C\varepsilon_0^2/R .
\end{align*}
For clarity, the reflected damping contributes exactly
$-2A+4\theta\ip{\vX}{D\Del}$. The term $-2\ip{\Del}{\bm f}$
uses at most $A/2+CF_j|\Del|^2$.
Bound $8|\bm y||\theta|\sqrt A$ by $A/2+32|\bm y|^2\theta^2$,
with $32|\bm y|^2\le1/4$ after warm-up. The mixed term with
$\sqrt{F_j}$ uses another $\theta^2/4+CF_j|\Del|^2$,
and $2\varepsilon_0|\Del|\le R|\Del|^2+\varepsilon_0^2/R$.
Since $S$ is an isometry and $D^2\preceq16D$,
\[
 P_{j+1}-P_j=2h\ip{S\Del}{\bm v}+h^2\ip{S\bm v}{\bm v}
 \le 2h\ip{S\Del}{\bm v}+h^2|\bm v|^2.
\]
Also $h|\bm v|^2\le4h(\theta^2+16A+CF_j|\Del|^2+C\varepsilon_0^2)$. Expand $P_{j+1}$, use $-1+64h\le-1/2$ for the coefficient of $A$ and $-3/2+4h<-1$ for that of $\theta^2$ after factoring out $h$ and substitute $|\Del|^2=P_j+2\theta^2$. The remaining signal coefficient is at most $-1+2CF_j$.
Choosing $F_j\le1/(4C)$ proves \eqref{eq:fine}. This substitution
does not require $P_j$ to be positive.

At $r=J_1\wedge w$ the initial slope bound gives $P_r\le C\varepsilon_0^2$. Iteration up to $w$ gives $P_j\le B^2=C(1+hT_n/R)\varepsilon_0^2\exp(C_{B_*}\ell R)$ by Lemma~\ref{lem:weak}. Since $P_w\ge0$, \eqref{eq:fine} also gives $P_j\ge-ChT_n\varepsilon_0^2/R$ by backward iteration.
Indeed let $P_j^-=\max(0,-P_j)$. Dropping the nonpositive signal term
in \eqref{eq:fine} gives
$P_j^-\le(P_{j+1}^-+Ch\varepsilon_0^2/R)/(1+ChF_j)$.
Each denominator is at least one, so the errors add without amplification.
Hence $h\theta_j^2\le CB^2$ on $[r,w)$, with $\theta_w=0$. This controls $|\Del|^2=P_j+2\theta_j^2$ through $w$, including the fixed prefix by \eqref{eq:cone}. Absorb fixed powers of $\ell$ using $\ell R\ge\nu$.
Keep the same parameter after $w$. During a fixed transition \eqref{eq:sec} costs a bounded factor. Both trajectories then lie within $0.01$ of the same signed target by capture and closeness. At each remaining old time $j<t$, $\bar q_i\ge0.45$ by the true old row, $\bar q_i\le9$ and $\vX\otimes\vX-2\bm m\otimes\bm m\preceq0.05\id$. Thus \eqref{eq:sec} gives $|\Del^+|\le(1-0.3h)|\Del|+h\varepsilon_0$. This establishes \eqref{eq:matching} through $t$, also for $w=0$.

\subsection{Consequences for a matched row}\label{sec:matched}
In the dense case take $B_*=1$. Equation \eqref{eq:matching} gives $\sqrt n|\Del|\le\ell^{C_*}$ independently of $A_*$. Now fix $A_*>2C_*+6$. Then $\sqrt{Q_i(\Del)}\le\sqrt{n/d}|\Del|=o(\beta)$, so \eqref{eq:densetest} excludes a first violation at $t$.

In the intermediate case take $j_0=\lfloor1/(hR)\rfloor$ and $H_0=\lceil C_5\nu\rceil$ with $C_5$ large. We claim, uniformly for the matched deleted path,
\begin{equation}\label{eq:matchedtest}
 |\sqrt{Q_i(\bm Z^{(j)})}-|\bm Z^{(j)}||\le C\beta\quad(j\le t),\qquad
 \sqrt{Q_i\big(\max_{j_0\le j\le w-H_0}|\bm Z^{(j)}|_{\mathrm{coord}}\big)}\le C\beta .
\end{equation}
The maximum is coordinatewise, zero on empty intervals. We use a single
envelope for all intervals. Constants below are independent of $B_*$.
For any $[a',b']\subseteq[0,t]$, nonnegative damping in \eqref{eq:cap} gives
\[
 \max_{a'\le j\le b'} |Z_k^{(j)}|
 \le |Z_k^{(a')}|+h\sum_{a'\le j<b'}
 \big(|X_k|\,|\ip{\vX}{\bm Z^{(j)}}|+|(\bm N^\circ\bm Z^{(j)})_k|\big).
\]
Up to $w$ the signal sum including $h$ is $O(1)$ by Lemma~\ref{lem:weak}
and \eqref{eq:matching}. The norm of the absolute remainder sum is at most
$C\sqrt\ell\,\nu^{3/2}/\sqrt d+O(\ell^{-60})$ by the bound on $\bm N^\circ$
and Cauchy--Schwarz with $h\sum_{j<w}r_j^2\le C\nu$.
The next $H_0$ steps, when present, add $O(\nu)$ and
$O(\nu^2/\sqrt d+\ell^{-60})$, respectively. After $w+H_0$, contraction
of the true path toward $\sigma\vX$ by \eqref{eq:sec} after bounded
capture, followed by \eqref{eq:matching}, gives
$|\bm Z^{(j)}-\sigma\vX|\le\ell^{-3}$ for $C_5$ large.
Here $w<t$ if this tail is nonempty, and we take $-C_5\log(1-0.3h)>4$.
The norm of the coordinatewise maximum of these deviations is at most
their sum, $O(\ell^{-2})$. Consequently every interval maximum obeys
\[
 0\le \bm v\le C\nu\bm W+\bm b,\qquad
 |\bm b|\le C(\sqrt\ell\,\nu^{3/2}+\nu^2)/\sqrt d+O(\ell^{-2})
 =o(\ell^{-1/6}).
\]
Choose $L_b>C$. Then $|\bm v_e|\le|\bm b|$ and \eqref{eq:test}
gives $|\sqrt{Q_i(\bm v)}-|\bm v||\le C\beta$ by the triangle inequality.
Singletons give the first assertion.

For the middle interval start the same maximum bound at $j_0$.
If nonempty, the initial norm is
$O(\sqrt R+\sqrt\delta+D_0^{-H_0/2})+n^{-1/2+o(1)}=O(\beta)$.
The signal sum is $O(\beta)$ by the last estimate of Lemma~\ref{lem:weak}
and matching. The remainder is $o(\beta)$. Thus $|\bm v|=O(\beta)$,
and the interval estimate gives the second assertion.
This completes both assertions without using safety at the candidate violation time.

\section{Controlling a single row and completing recovery}\label{ap:rows}
In the intermediate range \eqref{eq:matching} alone is too expensive after multiplication by $\sqrt{n/d}$. We show that most of the neighbors of the deleted vertex have a much smaller joint discrepancy. Throughout, $\bm z=\sqrt n\,\xt r$ at time $r$ and $\bm y=\bm Z^{(r)}$ is the comparison state in the same units. The key is to separate the direct response to the removed edges from the response that travels down and back up the branches.

\subsection{Neighborhoods and an exact difference equation}
Take $m_0=\lceil M_0\ell R\rceil$ with $M_0$ sufficiently large after $B_*$. Then take $K$ large so $V_*=(2d)^{m_0+4}\le n^{1/100}$, possible since $d\le\ell^{A_*}$. For every center $i$ we may mark some neighbors $J_i$ so that
\begin{equation}\label{eq:marked}
 \sum_{j\in J_i}W_j^2\le C\ell,\qquad
 W_j^2\le C k\nu\quad\text{at depth }k\text{ in unmarked branches}.
\end{equation}
The unmarked branches through level $m_0+1$ form disjoint trees after center deletion. To see this, explore to $m_0+2$ stopping at $V_*$. On the degree event the stopping cap is redundant. Before conditioning on degrees, at most $V_*^2$ new queries with both endpoints discovered can reveal surplus edges. The probability of 60 such successes is at most $(V_*^2p)^{60}\le n^{-57}$. Mark the first-level branches of all their endpoints. Their cost follows from the maximum mark bound. Given the graph, use the independent envelopes $Z'_v$ of \eqref{eq:tail} to mark any remaining branch having some $Z'_v>Ck\nu$ at level $k$. For its first vertex $j$, Cauchy--Schwarz and the exponential moment give
\[
 \EE\exp(cZ'_j\ind_{\{\text{branch marked by envelopes}\}})
 \le 1+C'\sum_{k\ge1}(2d)^k e^{-c'Ck\nu}.
\]
Take $C$ large depending on $A_*$ so the increment is at most $\ell^{-2A_*-10}$. Multiply over disjoint branches, then use Chernoff and a union over centers. The total additional exceptional probability is $O(n^{-50})$. Constants in \eqref{eq:marked} are independent of $M_0,B_*$.

Fix the matched pair from \eqref{eq:matching}. Within the first $m_0$ unmarked levels use the weights and norms
\[
 \omega_k(r)=2^{1-k}\exp(-A_0 kR\nu\,hr/\ell),\qquad
 \|\bm v\|_{[r]}^2=d^{-1}\sum_j\omega_{k(j)}(r)^2 v_j^2,
\]
where $r$ now indexes time. For one step write $\|\cdot\|_a,(\cdot,\cdot)_a$ with weights at $r+1$ on both sides. For any fixed $A_0$ the adjacent ratios are at most 3 and first weight at least $1/2$ once $K$ is large, since $hT_n\le41\ell$. Write $\bm z,\bm y,\Del,\bm m$ as in \eqref{eq:sec}. At depth $k$ including the boundary set
\[
 U_k=C\sqrt{\ell k\nu},\quad L_k=C\sqrt{k\nu},\quad
 u_k=U_k/\sqrt d,\quad \chi_k=L_k/\sqrt d+u_k^2.
\]
Then $|z_j|+|y_j|\le U_k$, $|X_j|\le L_k$, $\chi_k\le C(1+kR\nu)/\ell$ and $\max\chi_k=o(1)$, by $m_0R\nu/\ell=O(M_0R^2\nu)+o(1)$.

In this section put $q_j^z=Q_j^\circ(\bm z)$, $q_j^y=\min(16,Q_j^\circ(\bm y))$, $q'_j=(q_j^z+q_j^y)/2$, and $c_j=c_j^\circ(\bm y)$. Define $a_r=z_i^2/d$ and $a'_j=\ind_{\{k(j)=1\}}a_r$. For $j$ in the retained tree the exact difference is
\begin{align}
 \Delta_j^+&=(1-h(q'_j+a'_j))\Delta_j+h\sum_{v\sim_\circ j}B'_{jv}\Delta_v
  +h\ind_{\{k(j)=1\}}(X_jX_i z_i/d-a_r y_j),\label{eq:split}\\
 d B'_{jv}&=c_j X_j X_v-2\theta_j m_j m_v-2\kappa_j X_j K_j^\circ(\bm z)m_v.\nonumber
\end{align}
For $D_j=Q_j^\circ(\bm y)-Q_j^\circ(\bm z)$ use $\theta_jD_j=q_j^y-q_j^z$, $\kappa_j D_j=1-c_j$, choosing $(1,0)$ when $D_j=0$. Indeed the linear difference equals $c_jK_j^\circ(\Del)+(1-c_j)K_j^\circ(\bm z)$ and $-a_r z_j=-a_r\Delta_j-a_r y_j$. Since $q_j^z\le2$, we have $0\le q_j'\le9$, $0\le\theta_j\le1$, $0\le\kappa_j$, $\theta_j+\kappa_j\le C/(1+Q_j^\circ(\bm y))$ and $|K_j^\circ(\bm z)|\le C$. Only saturated outputs can have $\kappa_j\ne0$.

In a transfer from parent $v$ to child $j$, replace $m_j$ in the second term of $dB'_{jv}$ by $z_j-\Delta_j/2$. Move the resulting $\theta_j m_v\Delta_v/d$ to the diagonal as a coefficient of $\Delta_j$. Its magnitude is at most $Cu_{k(j)}^2$ and it does not occur at level one. Denote the resulting interior operator by $\bm B_0$ and the input from level $m_0+1$ by $\bm b_{\mathrm{out}}$. By the degree and coordinate bounds all unweighted absolute row and column sums are polynomial in $\ell$. Thus
\[
 \|\bm b_{\mathrm{out}}\|_a\le\ell^{C(A_*)}2^{-m_0}\exp(C_{B_*}\ell R)\le\ell^{-20}
\]
by \eqref{eq:matching} and a sufficiently large $M_0$. Also $\|\Del^{(0)}\|_{[0]}\le n^{-0.4}$. Indeed on the weak arc the coordinate differences are at most $CW_j|a-a'|$ for matched parameters $a,a'$, with $|a-a'|\le|\Del^{(0)}|$ in full scaled norm, and there are at most $n^{1/100}$ vertices. Strong starts have identical initial states.

\subsection{Propagation estimate}
Let $\mathcal E(\bm v)=\|\sqrt{\bm q'}\bm v\|_a^2$ and $\mathcal C(\bm v)=\|\sqrt{\bm\chi}\bm v\|_a^2$ with $\chi_j$ here read at the level of vertex $j$.
\begin{lemma}\label{lem:blocks}
For any fixed $\varepsilon>0$,
\[
 \|\bm B_0\bm v\|_a^2\le C\mathcal C(\bm v),\qquad
 |(\bm v,\bm B_0\bm v)_a|\le\varepsilon\mathcal E(\bm v)+C_\varepsilon\mathcal C(\bm v).
\]
\end{lemma}
\begin{proof}
Work between levels $k,k+1$. Disjoint child sets give operator bounds from the maximum row norm upwards and maximum column norm downwards. Weight changes cost factors at most 3. The truth block has norm at most $CL_k/\sqrt d$ in both directions by the truth row bound. For the remaining upward terms the parent row norm is at most
\[
 C u_k(\theta_j+\kappa_j)\sqrt{Q_j^\circ(\bm z)+Q_j^\circ(\bm y)}
 \le C u_k\sqrt{q'_j},
\]
using the secant denominator on saturation. For downward transmission the column with child factor $z_j$ has norm at most $Cu_k\sqrt{Q_v^\circ(\bm z)}\le Cu_k\sqrt{2q'_v}$ at parent $v$. This is why the diagonal correction was made. The remaining $\kappa_j$ column has norm $O(u_k)$ by the truth row and is supported on $q'_j\ge8$. For the squared norm, $q'_j\le9$ bounds the squared block norms by $C(L_k^2/d+u_k^2)\le C\chi_k$. Adjacent $\chi_k$ are comparable and the squared diagonal correction is $O(u_k^4)$. Each output level receives at most three blocks, so squaring and summing gives $\|\bm B_0\bm v\|_a^2\le C\mathcal C(\bm v)$.

For the quadratic form, each non-truth edge form is bounded by a constant times $u_k$ times one level norm and the other level's square root energy. Apply Young's inequality, add the $O(u_k^2)$ diagonal and sum over level pairs, each level occurring at most twice.
\end{proof}

\subsection{Keeping the direct response on the first level}
Use $\|\bm v\|_{(1)}^2=d^{-1}\sum_{k(j)=1}v_j^2$. Define $\bm b^{(0)}=0$ supported on level one by
\[
 b_j^+=(1-h(q'_j+a_r))b_j+h(X_jX_i z_i/d-a_r y_j).
\]
As $a_r\le CR$, the factors are nonnegative. For $P_{q,r}=\prod_{q\le j<r}(1-ha_j)$ telescoping and Cauchy--Schwarz give
\begin{equation}\label{eq:tel}
 \sum_{q<r}hP_{q+1,r}a_q\le1,\qquad
 \sum_{q<r}hP_{q+1,r}|X_i z_i^{(q)}|/d
 \le\sqrt{hT_nX_i^2/d}\le C\beta .
\end{equation}
Here $z_i^{(q)}$ denotes the true scaled state at time $q$. We need a maximum \emph{inside} the sum of squares:
\begin{equation}\label{eq:bmax}
 \left\|\max_{r\le w}|\bm b^{(r)}|_{\mathrm{coord}}\right\|_{(1)}
 \le C_0\beta.
\end{equation}
The linear input costs at most $C|X_j|\beta$ pointwise. By Lemma~\ref{lem:weak}, \eqref{eq:matching} and \eqref{eq:matchedtest}, the first-level norm of $\bm y$ at $q<w$ is at most
$C[(1+hq)^{-1/2}+\beta+D_0^{(q-w)/2}]$.
For $hq\le R^{-1}$ sum absolute inputs $ha_q|y_j|$ and apply Minkowski, costing $CR(\sqrt{1+1/R}+\beta/R+1)\le C\beta$. On the last $H_0$ steps the corresponding bound is $CR(\sqrt{1+hH_0}+\beta hH_0+1)\le C\beta$ since $R\nu\le1$. For remaining times use the coordinatewise maximum in \eqref{eq:matchedtest} with the first inequality of \eqref{eq:tel}. This proves \eqref{eq:bmax}. During the strong transition of bounded length each additional input costs $O(hR)$ in first-level norm. At subsequent input times $r<t$, $Q_j(\bm z)\ge0.9$ and deleting the center costs at most $CR$, hence $q'_j\ge0.4$. The recursion contracts with $O(hR)$ input, giving $\sup_{r\le t}\|\bm b^{(r)}\|_{(1)}\le(C_0+1)\beta$.

\subsection{Leakage beyond the first level}
Put $\bm v=\Del-\bm b$, $V_r=\|\bm v^{(r)}\|_{[r]}$.
Only the level-two outputs of $\bm B_0\bm b$ can be nonzero.
Write $\bm B_0\bm b=\bm g+\bm g'$, separating the $\kappa$ term
$\bm g'$ supported on $q'_j\ge8$. The column estimates give
\begin{equation}\label{eq:g}
 \|\bm g'\|_a\le Cu_1\beta,\qquad
 \|\bm g\|_a\le C d^{-1/2}
 (L_1\beta+\|\bm b\bm m\sqrt{\bm q^z}\|_{(1)}).
\end{equation}
Separate the part that depends on $\bm v$ by setting
$F_r^2=L_1^2\beta^2+\|\bm b\bm z\sqrt{\bm q^z}\|_{(1)}^2+
\|\bm b\bm y\sqrt{\bm q^y}\|_{(1)}^2$.
Indeed $\sqrt{q_j^z}\le\sqrt{q_j^y}+\sqrt{Q_j^\circ(\Del)}$ even on saturation.
On level one $|b_j|\le CU_1$ by \eqref{eq:tel}. Each grandchild occurs once
in $\sum_{k(j)=1}Q_j^\circ(\Del)$, which is at most $CV_r^2$
since $\Del=\bm v$ on level two and its weight is bounded below. Thus
\[
 \|\bm g\|_a\le C(F_r/\sqrt d+u_1^2 V_r).
\]
The coordinatewise convexity estimate after Lemma~\ref{lem:environment}
gives $h\sum_{r<w}(z_j^2q_j^z+y_j^2q_j^y)\le C\ell W_j^2\le C\ell\nu$
at each retained neighbor, since deleting the center reduces the true row.
Taking the time maximum of $b_j^2$ before summing over $j$ and using
\eqref{eq:bmax} now gives
\begin{equation}\label{eq:feedback}
 \frac{\ell}{d}h\sum_{r<w}F_r^2\le C\frac{\ell^2\nu}{d}\beta^2
 \le C\beta^2/K .
\end{equation}

The recurrence \eqref{eq:split} for $\bm v$ has additive input
$h(\bm g'+\bm g+\bm b_{\mathrm{out}})$. Write $G_r=\|\bm g\|_a+
\|\bm b_{\mathrm{out}}\|_a$. In the next weights Lemma~\ref{lem:blocks} gives
\begin{equation}\label{eq:ene}
 V_{r+1}^2\le\|\bm v\|_a^2+Ch\mathcal C(\bm v)-ch\mathcal E(\bm v)
 +Ch(u_1^2\beta^2+V_r^2/\ell+\ell G_r^2).
\end{equation}
To see the dissipation explicitly, let $D_r=\D{\bm q'+\bm a'}$,
$J_r=(\bm v,D_r\bm v)_a$ and $\bm l=\bm g'+\bm g+\bm b_{\mathrm{out}}$.
Then $J_r\ge\mathcal E(\bm v)$ and
$\|D_r\bm v\|_a^2\le10J_r$. With both sides measured in the new weights,
\begin{align*}
 V_{r+1}^2-\|\bm v\|_a^2
 &=-2hJ_r+2h(\bm v,\bm B_0\bm v)_a+2h(\bm v,\bm l)_a\\
 &\quad+h^2\|{-D_r\bm v+\bm B_0\bm v+\bm l}\|_a^2 .
\end{align*}
Lemma~\ref{lem:blocks} with $\varepsilon=1/8$ bounds the second
term by $hJ_r/4+Ch\mathcal C(\bm v)$. On the support of $\bm g'$,
$q'_j\ge8$, so
\[
 2|(\bm v,\bm g')_a|\le J_r/4+C\|\bm g'\|_a^2
 \le J_r/4+Cu_1^2\beta^2 .
\]
The remaining cross term divided by $h$ is at most
$2V_rG_r\le V_r^2/\ell+\ell G_r^2$ because the weights decrease in time.
Three times the sum of the squared norms bounds the final squared norm
by $30J_r+C(\mathcal C(\bm v)+u_1^2\beta^2+G_r^2)$.
Hence the net coefficient of $hJ_r$ is at most
$-2+1/4+1/4+30h<-1$, giving \eqref{eq:ene}.

Now $\ell u_1^2\le C/K$, so the $V_r$ term from $\ell G_r^2$ costs
only $O(V_r^2/\ell)$. Choose $A_0$ large enough that
$(1+Ch\chi_k)\omega_k(r+1)^2\le e^{C'h/\ell}\omega_k(r)^2$
using the provisional ratio bound 3, then increase $K$.
The resulting growth factor through $T_n$ is bounded.
By \eqref{eq:feedback} and the initial and boundary bounds,
$\max_{r\le w}V_r^2\le C(\beta^2/K+\ell^{-38})\le\beta^2$
for $K,n$ large. Thereafter \eqref{eq:g} gives $G_r\le Cu_1\beta+\ell^{-20}$.
Hence the bounded capture period adds $O(\beta^2/K)+o(\beta^2)$,
and once $q'_j\ge0.4$ the negative term gives contraction by
$1-ch$ up to $O(h\beta^2/K)+o(h\beta^2)$.
Thus $V_r\le2\beta$ throughout. Undoing the first weight and
adding $\bm b$ yields $\sup_{r\le t}\|\Del^{(r)}\|_{(1)}\le(C_0+5)\beta$.

\paragraph{Discharging the row hypothesis.}
The marked neighbors cost at most $C\ell/\sqrt d\le C\beta$ for each state by \eqref{eq:marked}. With \eqref{eq:matchedtest} and \eqref{eq:matching} the discrepancy in \eqref{eq:safe} at $t$ is at most $C_4\beta+n^{-1/2}\exp(C_{B_*}\ell R)$. Choose $C_4$ independently of $B_*,M_0,K$, then $B_*>2C_4+2$, then $M_0$ to make the boundary source small, finally $K$ and $n$ to meet all preceding bounds. At $t=0$ use the same initial state and the small-cap test. A first violation on any arc trajectory is impossible. Together with the dense argument this proves safety through $T_n$ without modifying any original output.

\paragraph{Order of choices for the row estimates.}
Fix $h$ first. The following order separates the two density ranges.
All choices precede the final lower bound on $n$.
\begin{center}
\small
\begin{tabular}{@{}p{.22\linewidth}p{.72\linewidth}@{}}
\toprule
Choice & Inputs and purpose\\\midrule
$C_1,C_2,A$ & The truth-row bound fixes the box. The derivative bound fixes the grid, then the tail exponent pays for all grid tests.\\
$C_*,A_*$ & In the dense range only, set $B_*=1$. Obtain $C_*$ from matching independently of $A_*$ and take $A_*>2C_*+6$.\\
$A_0,C_4$ & In the intermediate range use the provisional adjacent weight ratio $3$. The block and direct response bounds fix $A_0$ and the row constant without $B_*,M_0,K$.\\
$B_*,M_0$ & Choose $B_*>2C_4+2$, then $M_0$ so that $2^{-m_0}$ absorbs the matching factor $\exp(C_{B_*}\ell R)$ and the polynomial loss.\\
$K,n$ & Enforce the weight ratio, volume limit and small errors by increasing $K$, then take $n$ sufficiently large.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The clock and the infinite tail}
\begin{namedproof}{Completion of Theorem~\ref{thm:upper}}
Put $\widetilde h=(1-10^{-5})h$. Compare two true trajectories remaining at signal magnitude below a fixed $b'\le b$ through step $j$. In \eqref{eq:cone} there is no additive source. After a fixed warm-up both radii are below an arbitrarily small fixed $\tau$, by the radius drift. Choose $\tau$ first, then the warm-up length, then $b'$ and $\epsilon$ small. During warm-up the finite slope argument keeps $W'\le|\theta|/2$ with longitudinal difference bounded below by a fixed fraction of the initial difference. Thereafter the longitudinal coefficient is at least $1+h(1-\tau^2-8(b')^2-\epsilon)$ and the cross cost is at most $h(5b'+\epsilon)$. Hence the cone persists and longitudinal difference expands by at least $1+\widetilde h$. The initial parameters remaining weak have diameter at most $C(1+\widetilde h)^{-j}$, with no connectedness requirement.

After crossing $b'$ allow a bounded capture period as in Appendix~\ref{ap:dense}.
For $\bm u=\sigma\vX$ and $\bm e=\bm z-\bm u$ the true step factors exactly as
\[
 \bm e^+=[\id-h\D{\bm Q(\bm z)}-h\D{\bm u}\cP\D{\bm z}]\bm e,
\]
by $z_j z_k-u_j u_k=e_jz_k+u_j e_k$.
Within a fixed radius $v$ of $\bm u$ through $T_n$, safety gives
$\bm Q(\bm z)=\ind+O(v+B_*\beta)$ uniformly, and \eqref{eq:sp} gives
$\D{\bm u}\cP\D{\bm z}=\bm u\otimes\bm u+O_{\op}(v+\beta)$.
Taking $v$ small and $n$ large gives contraction by $1-\widetilde h$.

The clock calculation in Section~\ref{sec:clock} now applies, with
$C_0$ covering capture. For clarity, the exponent there is at least
\[
 (40/h-1/\widetilde h)(\widetilde h-\widetilde h^2/2)-1/2
 \ge (40(1-10^{-5})-1)(1-1/256)-1/2>38 .
\]
Here $-\log(1-\widetilde h)\ge\widetilde h$ and
$\log(1+\widetilde h)\ge\widetilde h-\widetilde h^2/2$.
Rounding and the fixed capture time change only the prefactor.
The environment costs another $O(n^{-50})$.

The same identity applies forever once $a=|\bm e|/\sqrt p\le1/16$.
Indeed $\max_i Q_i(\bm e)\le a^2$ and $M=\max_i Q_i(\bm u)=1+o(1)$.
By row Cauchy--Schwarz and symmetry,
\[
 \|\bm Q(\bm z)-\bm Q(\bm u)\|_\infty\le2\sqrt M\,a+a^2,\qquad
 \|\D{\bm u}\cP\D{\bm e}\|_{\op}\le\sqrt M\,a.
\]
Thus the operator differs from $\id-h(\id+\bm u\otimes\bm u)$ by at most
$h(3\sqrt M\,a+a^2+o(1))<h/2$ by \eqref{eq:sp} and the truth rows.
Since $|\bm e|$ is the original factor error to this sign and
$r_n^{\mathrm{tar}}=1/(100n)\le\sqrt p/16$ for $d\ge1$, induction gives
the claimed ratio $1-h/2$ for the same sign at all future steps.
\end{namedproof}

\section{An explicit extension of the divergence range}\label{ap:explicit}
Constants in this appendix may depend on the fixed step.
\begin{proposition}\label{thm:refined}
For each fixed $0<\eta\le1/64$ and every sequence with
\[
 \ell/2\le d,\qquad d=o\big(\ell^2/(\log\ell)^{66}\big),
\]
\eqref{eq:gap} holds with failure probability at most $\law$, with $H$ from \eqref{eq:pars} (second row). The bound is uniform given any upper envelope $\tau_n\ell^2/(\log\ell)^{66}$ with $\tau_n\to0$ positive. In particular $d\le\ell^2/(\log\ell)^{72}$ suffices under the same lower limit.
\end{proposition}
\begin{proof}
Use the second row in Appendix~\ref{ap:trees}. The two local
arguments are common to both rows, including the gain estimate
$(N-J)\log G\ge110J\lambda$. It remains only to check the probability
budget \eqref{eq:price}. Here
\[
 dku^2=O(\sqrt d\,\lambda^{33}),\qquad
 k\lambda=O(\sqrt d/\lambda^{30}),\qquad
 H\lambda^2=O_h(\sqrt d/\lambda^{28}).
\]
Thus $S=o(d)$ and, since $\lambda\le 2\log\ell$ eventually,
$S/\ell\le C_h\sqrt{\tau_n}=o(1)$. Appendix~\ref{ap:graph} gives
the claim. At a fixed positive multiple of $\ell^2/(\log\ell)^{66}$
the first cost would be of order $\ell$.
\end{proof}

\paragraph{Origin of the logarithmic loss.}
The power 66 is a sufficient budget for this construction. The choice
$u=\lambda^{32}/\sqrt d$ leaves $H/\sqrt d=O_h(\lambda^{-30})$
after allowing two powers of $\lambda$ for preparation and amplification.
This slack is used, for example, in the child response estimate
of Appendix C, where $\lambda^4 HM^2/\sqrt d=O_h(\lambda^{-22}M)$
for $M=O_h(\lambda^4)$. With $\kappa=\lambda$, the leading cost is
$dku^2\asymp d\kappa u=\sqrt d\,\lambda^{33}$. Squaring the comparison
with $\ell$ gives 66. A smaller power in $u$ would require rechecking
both the ordinary branch and the response errors. This argument gives
no necessary logarithmic correction.

\section{Initial descent and eventual instability}\label{ap:descent}

Here $\xt0=r_0\bm u$ with $\bm u$ an independent uniform unit vector.
Write $M(\vx)=\max_i Q_i(\vx)$ and
$\sigma=\inf\{t\ge0:M(\xt t)>2/h\}$.
The zero vector in $f(\bm0)$ is a predictor, distinct from the initial iterate.

\begin{proposition}[Descent before divergence]\label{thm:descent}
Fix $0<r_0\le1$ and $0<\eta\le1/64$. Take either sparse range of
Theorem~\ref{thm:lower} or Proposition~\ref{thm:refined}, with the corresponding
$N,H$ in \eqref{eq:pars}. Put $B=4$ if $d\ge2\ell$ and $B=12$ otherwise.
With high probability, \eqref{eq:gap} holds and
\[
 M(\xt0)\le B,\qquad
 \left\lfloor\frac{1/h-B}{hB^2}\right\rfloor<\sigma\le N+1,
\]\[
 \inf_{t\ge0} f(\xt t)\ge f(\bm0)+c/H^2,\qquad
 \lim_{t\to\infty} f(\xt t)=\infty .
\]
For $0\le t<L=\lceil(36-B)/(hB^2)\rceil$,
\begin{equation}\label{eq:decrease}
 f(\xt{t+1})\le f(\xt t)-(\eta/2)\|\nabla f(\xt t)\|_2^2<f(\xt t).
\end{equation}
In particular, for $r_0=1$, $\eta=1/64$ and $d\ge2\ell$ in these ranges,
$f(\xt{256})<0.52 f(\xt0)$ with high probability.
If $d/\ell\to\infty$, the same decrease holds for all
$0\le t<L'=\lfloor\log(d/\ell)/(56h)\rfloor$ with high probability, and
\[
 \frac{\inf_{t\ge0}f(\xt t)}{f(\xt0)}
 \ \xrightarrow{\ \mathrm{prob.}\ }\ \frac{1}{1+r_0^4}.
\]
Constants may depend on the fixed radius. The joint conclusion only asserts
high probability.
\end{proposition}

\subsection{Changing the radius in the sparse construction}
We give the modifications to Appendices B--D and G, retaining the scales
\eqref{eq:pars}. Draw the same independent standard Gaussian columns.
Before normalization set $w_i^{(0)}=r_0\zeta_i$ and leave $g_i$ unchanged.
Replace $\varrho_0=1$ by $r_0$, retaining
$\varrho_{t+1}=\varrho_t(1-h\rho_t)$ and $\rho_t=\varrho_t^2$. Then
\[
 r_0^{-2}+2ht\le\rho_t^{-1}\le r_0^{-2}+3ht,\qquad
 y_i^{(0)}=\zeta_i,\qquad
 \prod_{j<t}(1-h\rho_j)=\varrho_t/r_0 .
\]
The bounds for $\sum_{j<t}\varrho_j$ and the products of
$1+(2+C_1/\lambda)h_j\rho_j$ in Appendix B follow as before from
$\varrho_j/\varrho_t\lesssim_{h,r_0}\sqrt{(1+t)/(1+j)}$ for $j\le t$.

\paragraph{Ordinary branches.}
The deterministic comparison in Lemma~\ref{lem:forest} concerns the actual
states. The map from the Gaussian initial marks to those states now has
an extra factor $r_0\le1$ in its Lipschitz bound. Sign reversal still
centers the detached products. The initial energy tests on $\zeta$ are
sufficient since $(w_i^{(0)})^2\le\zeta_i^2$.
In Lemma~\ref{lem:coarse} the bound at a good root starts with
$r_0|\zeta_i|+o(1)|g_i|\le3W_i$. For Lemma~\ref{lem:root}, division
by $\varrho_{t+1}$ gives precisely the same normalized recursion,
with initial error zero. In particular the comparison with the empirical
second moment of $\zeta$ still has reference value one. The reattachment
bound uses $\sum_{j<t}\varrho_j\lesssim_{h,r_0}(1+t)\varrho_t$.
Thus the estimates \eqref{eq:row} and \eqref{eq:ordinary} hold with
constants depending on $r_0$.

\paragraph{Centers.}
Keep the physical inputs $s_i^{(0)},\tau_i\in u\pm d^{-2}$ at each center.
The initial Gaussian interval for $\zeta_i$ is therefore
$\sqrt d(u\pm d^{-2})/r_0$. Its negative log cost summed over the centers
is $O_{r_0}(dku^2+k\lambda)$ by integrating the Gaussian density.
The decomposition of the child states in Appendix C starts at
$A_0=1,B_0=0$ because $y^{(0)}=\zeta$. The normalized center now starts
at $C_0=(1+o(1))u/r_0$. In particular its running maximum still dominates
$u/2$. The crude bound $|c|\lesssim_h u\sqrt{1+t}$ from the energy
inequality gives $|C_t|\lesssim_{h,r_0}u(1+t)$, so the bound by a constant
times $\lambda^4$ used in \eqref{eq:center} remains valid.
All error absorptions there use $\rho_t\asymp_{h,r_0}(1+t)^{-1}$
and \eqref{eq:conditions}. In the growth argument
$T_0=(1+o(1))u/r_0\ge u/2$, while $|c|+|b_c|$ still starts at
$(1+o(1))u$. Thus the lower product through $J$ and the upper bound
through $j_0$ give the same hitting interval. The retention argument
uses $\rho_t\le u/16$ after $j_0$, which follows from the new reciprocal
bound. In particular the gain $hku/64-1$ is unchanged.

\paragraph{Control and bridge.}
For a control mark $\zeta\in[1,2]$ the formula in Appendix C becomes
\[
 w^{(m)}(\zeta)=r_0\zeta\prod_{j<m}(1-hS_{\mathrm{child}}^{(j)}(\zeta)).
\]
The product equals $(1+o(1))\varrho_m/r_0$ since the relative row
errors there have sum weighted by $h_j\rho_j$ of order
$O_{h,r_0}((\lambda^{-26}+H^{3/2}/d)\lambda)=o(1)$.
The prefactor $r_0$ cancels in log differences.
The input difference is at most
$|\zeta-\zeta'|$. Thus the lower secant bound $c\rho_m/d$ for
$(w^{(m)})^2/d$ still holds. The bridge trial $v^{(0)}$ corresponds to
the bounded mark $\sqrt d\,v^{(0)}/r_0$. Perturbing this mark by $\xi$
changes the input by at most $\xi/\sqrt d$. The four-mark box and the
two common normalization factors therefore retain their slack and cost.
This proves the trigger estimate with the same escape inequalities.

\paragraph{Transfer.}
The constant multiplying the price in \eqref{eq:price} can now depend on
$r_0$, preserving the comparison to $\ell$ and $d$. The statistics in
Appendix D still use the unscaled $\zeta_i^2$ and the signed sum is odd
under initial reversal. The normalization factors are unchanged. Hence
the restricted iterate mass is $(1+o(1))\rho_t$ and $\rho_t\gtrsim_{h,r_0}1/H$
through $H$. The early margins and late separated pairs in Appendix D
give \eqref{eq:gap}. The Gaussian cost above prevents inferring uniformity
as $r_0$ tends to zero from this argument.

\subsection{A deterministic descent test and two clocks}
For a standard Gaussian column $g$, put $Z_i=\sum_{j\sim i}g_j^2$.
Independence within one row gives
$\EE e^{Z_i/4}=(1+p(\sqrt2-1))^{n-1}\le e^{d(\sqrt2-1)}$.
Outside $\|g\|^2<0.99n$, a row above $B$ after normalization
requires $Z_i>0.99Bd$. Thus
\[
 \PP\{M(g/\|g\|)>B\}\le e^{-cn}
 +n\exp[-d(0.99B/4-\sqrt2+1)]=o(1).
\]
Apply this to both directions. In particular $M(\xs)\le B$.

Let $\bm z=\vx-s\eta\nabla f(\vx)$, $0\le s\le1$.
For $hM(\vx)\le1$, write $z_i$ as a convex combination of $x_i$ and
$x_i^\star K_i(\vx)/Q_i(\vx)$ with second weight $shQ_i(\vx)$.
Zero rows do not move. Cauchy--Schwarz yields
\begin{equation}\label{eq:localconv}
 z_i^2\le (1-shQ_i(\vx))x_i^2+sh(x_i^\star)^2 Q_i(\xs),
 \qquad M(\bm z)\le M(\vx)+shB^2 .
\end{equation}
Iteration gives $M(\xt t)\le B+thB^2$ through the first time
the bound exceeds $1/h$. This proves the lower bound on $\sigma$.
The trigger in \eqref{eq:fire} gives its upper bound since $Q_i\ge S_i^I$.

Write $D_v=\operatorname{diag}(v)$. Direct differentiation gives
\[
 \nabla^2 f(\bm z)=\tfrac12 D_{Q(\bm z)}
 +D_{\bm z}(\Adj/p)D_{\bm z}
 -\tfrac12D_{\xs}(\Adj/p)D_{\xs}.
\]
The middle matrix has operator norm at most $M(\bm z)$ by
$2|z_iv_i z_jv_j|\le z_j^2v_i^2+z_i^2v_j^2$ on every edge.
When $M(\vx)\le36$ the Hessian along the segment has norm at most
$\tfrac32(36+144/128)+6<64$. Taylor's inequality gives
\eqref{eq:decrease} since $\eta\le1/64$ and a stationary iterate would
contradict divergence. This applies at all $t<L$. The test does not
require convexity of the objective or contraction of the update map.

\subsection{A growing interval of descent}
Suppose $d/\ell\to\infty$. Put $\epsilon=C\sqrt{\ell/d}$.
With high probability, uniformly over rows,
\[
 |Q_i(\bm u)-1|,\quad |Q_i(\xs)-1|,\quad |K_i(\bm u)|\le\epsilon .
\]
Indeed for independent standard normals $g,\zeta$ and an independent
Bernoulli variable $A$ of mean $p$, the moment generating functions of
$Ag^2-p$ and $Ag\zeta$ are $e^{-sp}(1-p+p/\sqrt{1-2s})$ and
$1-p+p/\sqrt{1-s^2}$. Both are bounded by $e^{Cps^2}$ for $|s|\le1/4$.
Chernoff bounds at scale $\sqrt{d\ell}$, a union bound, and normalization
by Gaussian lengths $\sqrt n(1+O(\sqrt{\ell/n}))$ give the claim,
including the missing diagonal bias $1/n$.

Use the seminorm $|v|_R=\sqrt{M(v)}$ and put
$\bm y_t=\varrho_t\bm u$, $E_t=|\xt t-\bm y_t|_R$.
For the actual update map $F$, the displayed concentration gives
$|F(\bm y_t)-\bm y_{t+1}|_R\le4h\epsilon$.
While $E_t\le1$, the two row seminorms are at most $3$ and $2$.
The differences of $Q_i$ and $K_i$ are bounded by $5E_t$ and $2E_t$,
respectively, by rowwise Cauchy--Schwarz. The diagonal multiplier
at $\xt t$ has magnitude at most one. Subtraction therefore gives
\[
 E_{t+1}\le (1+14h)E_t+4h\epsilon,\qquad
 \max_{t\le L'}E_t\le (4/14)\epsilon e^{14hL'}
 =O((\ell/d)^{1/4}).
\]
Since $E_0=0$ this closes the induction. In particular $M(\xt t)\le9$
through $L'$, proving the additional decrease and $\sigma>L'$.

\subsection{The minimum training loss}
Strengthen the ordinary test of Appendix D by imposing \eqref{eq:row}
on the attached row through $H-1$ with $m=H$. Call the passing set
$\mathcal U$. The extra failure probability on the tree is at most
$3d^{-30}$. The coupling in Appendix D thus gives
$\PP(i\notin\mathcal U)=O(d^{-30})$. By Cauchy--Schwarz the expectation
of $n^{-1}\sum_{i\notin\mathcal U}(g_i^2+\zeta_i^2)$ is $O(d^{-15})$.
Markov's inequality and normalization bound the total squared mass
of $\xs,\bm u$ there by $O(d^{-6})$ with high probability.

The normalization perturbation $d^{10H+3}\xi$ from Appendix D applies
also at every neighbor through $H-1$ by the shrinking domain.
With at most $2d$ neighbors, $|s|\le d$ and $W\le C\sqrt H\lambda$,
the resulting errors in each row statistic are $o(d^{-10})$.
Thus uniformly for $t<H$, writing $\vx=\xt t$, we have
\[
 Q_i(\vx)=(1+o(1))\rho_t,\quad
 |K_i(\vx)|\lesssim\sqrt{\rho_t}\lambda^2/\sqrt d
 \quad(i\in\mathcal U),\qquad
 \sum_{i\in\mathcal U}x_i^2=(1+o(1))\rho_t.
\]
The last estimate follows by squaring \eqref{eq:ordinary} in aggregate,
using $\sum W_i^2=O(n)$ and $H\lambda^4/\sqrt d=o(1)$.
In the ordered expansion
\[
 8 f(\vx)=\sum_i R_i(\vx),\qquad
 R_i(\vx)=x_i^2 Q_i(\vx)-2x_i x_i^\star K_i(\vx)
                 +(x_i^\star)^2 Q_i(\xs),
\]
each row is nonnegative. Retain all neighbors of each passing root
and discard only the other rows. Their zero-predictor contribution
is at most $O(Bd^{-6})$. Thus
\[
 8(f(\vx)-f(\bm0))\ge (1-o(1))\rho_t^2
 -O(\rho_t\lambda^2/\sqrt d+Bd^{-6})=(1-o(1))\rho_t^2
\]
by $\rho_t\gtrsim1/H$ and \eqref{eq:conditions}.

For $t\ge H$, take a bridge triggered at $m\le N+1$ and write
$a_j=2^{(3^j-1)/2}$. By \eqref{eq:fire} and \eqref{eq:escape-main},
$x_o^2Q_o(\vx)\ge p(6/h)a_{t-m}^4$ for $\vx=\xt t$.
This tends to infinity uniformly there since $t-m\ge N$,
$3^N\gg\ell$ and $p\ge1/n$, and also as $t\to\infty$ for each such instance.
The reverse triangle inequality gives
$\sqrt{R_o(\vx)}\ge |x_o|\sqrt{Q_o(\vx)}-\sqrt B$ and $8f(\bm0)\le B$.
This proves the asserted all-time margin and divergence of the loss.

\paragraph{How much can the loss fall?}
For all the densities under consideration, $8f(\bm0)=1+o(1)$ with
high probability. Indeed, conditional on the truth its mean is
$1-\sum_i(x_i^\star)^4$ and its variance is bounded by
$2(\sum_i(x_i^\star)^4)^2/p$. Use
$\sum_i(x_i^\star)^4=O(1/n)$ with high probability by Gaussian
normalization and the law of large numbers.

Through $L$, and also through $L'$ when $d/\ell\to\infty$,
we have $M(\xt t)\le38$ and
$\sum_{i\notin\mathcal U}x_i^2=O((1+ht)d^{-6})$ by \eqref{eq:localconv}.
Both horizons are $o(H)$. The discarded rows sum to $O((1+ht)d^{-6})$
by $R_i\le2x_i^2Q_i+2(x_i^\star)^2Q_i(\xs)$.
The passing rows therefore give the matching estimate
\[
 8(f(\xt t)-f(\bm0))=(1+o(1))\rho_t^2.
\]
At unit radius and $h=1/128$, $B=4$ gives $L=256$.
The exact reciprocal increment is strictly greater than $2h$
at each step. Hence $\rho_{256}<1/5$ by a fixed amount, and the
loss ratio converges in probability to $(1+\rho_{256}^2)/2<0.52$.
When $d/\ell\to\infty$, evaluating at $0$ and $L'$ and using
$\rho_{L'}=o(1)$ proves the minimum ratio by comparison with the
all-time lower bound. \hfill$\square$

\section{A paired comparison on nested observations}\label{ap:paired}

\begin{proposition}[Shared initial trajectory to leading order]\label{thm:paired}
Use the same independent unit vectors $\xs,\bm u=\xt0$ and step $\eta=1/64$
in two runs. Draw one independent uniform variable on $[0,1]$ per unordered
pair, independently of the vectors. Include the pair in run $b$ if this
variable is at most $p_b=d_b/n$, for $b\in\{-,+\}$. Take
\[
 2\ell\le d_-\le\ell^\alpha,\qquad 1<\alpha<2,\qquad
 K\ell^2\log\ell\le d_+\le n
\]
with $\alpha$ fixed and $K$ as in Theorem~\ref{thm:upper}.
Write $\vx_b^{(t)},f_b$ for each run and its own loss \eqref{eq:loss}.
Put $r_0=1$, $r_{t+1}=r_t(1-hr_t^2)$ and
$T=\max\{992,\lfloor\log(d_-/\ell)/(56h)\rfloor\}$.
Then
\begin{equation}\label{eq:paired}
 \max_{b,\,0\le t\le T}
 \left(\|\vx_b^{(t)}-r_t\bm u\|_2+
 \left|8f_b(\vx_b^{(t)})-1-r_t^4\right|\right)
 \xrightarrow{\ \mathrm{prob.}\ }0 .
\end{equation}
With high probability both losses decrease strictly at each of the first
992 updates and fall by more than $49.8\%$ in total. On the same event both graphs identify
the truth up to sign. The smaller run satisfies \eqref{eq:gap} and the
larger run satisfies \eqref{eq:recover}.
\end{proposition}

\begin{proof}
First consider either marginal with $d\ge2\ell$. We give a direct proof
for the fixed horizon that uses no tree estimates. In the notation of
Appendix~\ref{ap:descent}, with high probability
$M(\bm u),M(\xs)\le4$ and $M(\xt t)\le4+t/8\le128$ through $t=992$,
by \eqref{eq:localconv}. The same bound holds on the segment joining
$\xt t$ and $r_t\bm u$ by convexity. The Hessian estimate there is at
most $194$, so the update map $F$ is Lipschitz on the segment with
constant $1+194\eta$.

We use two mean-square residual bounds at initialization.
\[
 \EE\sum_i u_i^2(Q_i(\bm u)-1)^2\le
 \EE\left[p^{-1}\sum_j u_j^4+\sum_i u_i^6\right]=O(1/d),
 \qquad
 \EE\sum_i (x_i^\star)^2 K_i(\bm u)^2\le 1/d .
\]
For the first, condition on $\bm u$. The bias is $-u_i^2$ and the
variance is at most $p^{-1}\sum_j u_j^4$. Use
$\EE\sum_j u_j^4=3/(n+2)$. For the second, condition on the truth
and graph, use $\EE[\bm u\bm u^\top]=\id/n$, then average the edges.
Consequently $\sup_{0\le r\le1}\|F(r\bm u)-r(1-hr^2)\bm u\|_2
=O_{\mathbb P}(d^{-1/2})$ by \eqref{eq:update}.
Iterating the Lipschitz bound a fixed number of times gives the same
order for the state error. Its implicit constant can be large.

When $d_-/\ell\to\infty$, the longer comparison follows directly from
Appendix~\ref{ap:descent}, Section H.3, whose concentration and recursion
only require $d/\ell\to\infty$. Indeed the minimum degree is at least
$d/2$ with high probability by a binomial union bound. Thus
$\|v\|_2^2/2\le n^{-1}\sum_i Q_i(v)\le M(v)$ for all $v$, converting
the row estimate to Euclidean norm on both graphs. These cases suffice
by passing to subsequences on which $d_-/\ell$ is bounded or tends to infinity.

On the same segments the gradients are bounded uniformly, by the Hessian
bound along rays from zero and the bounded Euclidean norms just proved.
It remains to evaluate the loss at $r\bm u$. In the ordered expansion
in Section H.4 the quartic coefficient is $1+o_{\mathbb P}(1)$ and
the mixed coefficient is $o_{\mathbb P}(1)$ by the two residual bounds
and Cauchy--Schwarz. The constant $8f(\bm0)$ tends to one in probability
by the conditional variance estimate there. This proves \eqref{eq:paired}.

The finite list $1+r_t^4$, $0\le t\le992$, has strictly positive minimum
successive drop. Also $r_{992}^{-2}>1+2h\cdot992=16.5$, so
$(1+r_{992}^4)/2<(1+16.5^{-2})/2<0.502$.
The last assertions follow by intersecting the two marginal events
from Theorems~\ref{thm:lower} and~\ref{thm:upper} and Appendix~\ref{sec:id}.
No independence between runs is needed.
\end{proof}

The comparison is in absolute error under the stated normalization.
It gives neither equality in distribution nor a lower bound for a test
using the graph, the sampling probability or higher precision statistics.

\section{Direction recovery and linear combinations}\label{ap:direction}
We retain the model of Section~\ref{sec:model}. Fix $0<h\le1/128$ and write $\lambda=\log d$.
With Euclidean norms and scaled coordinates $s=\vx/\sqrt p$,
$\tau=\xs/\sqrt p$, \eqref{eq:update} becomes
\begin{equation}\label{eq:dirupdate}
 s_i^+=-h s_i\sum_{j\sim i}s_j^2+e_i,\qquad
 e_i=s_i+h\tau_i\sum_{j\sim i}\tau_j s_j .
\end{equation}
Here $e_i$ denotes the linear part of one step. No step uses a new graph or a normalization. Put $M=\xs(\xs)\tr$
and let $\mathcal P$ retain ordered missing off-diagonal entries.
Write $I_j=\{i:i\ne j,\ i\not\sim j\}$ and $X_T=[\xt{0},\ldots,\xt{T}]$.
For a vector $v$ and row set $I$, write $v_I$ for its restriction.
Projections onto the zero space are zero.

\begin{lemma}[Early linear combinations]\label{th:early}
Suppose $\ell/2\le d\le\ell^2$. For deterministic $T\le n$,
with probability $1-O(n^{-3})$, simultaneously for
$I\in\{[n],I_1,\ldots,I_n\}$,
\[
 \|\operatorname{Proj}_{\mathrm{col}((X_T)_I)}\xs_I\|^2
 \le b_T=C(T+1)\ell^2(1+32d)^{2T}/n .
\]
In particular
\begin{align*}
 \inf_{a\in\R^{T+1}}\|X_T a-\xs\|^2&\ge1-b_T,\\
 \inf_{B\in\R^{(T+1)\times n}}\|\mathcal P(X_TB-M)\|_F^2
 &\ge\|\mathcal P M\|_F^2-b_T .
\end{align*}
Here $b_T=n^{-1+o(1)}$ for $T=o(\ell/\lambda)$, and
$b_T\le n^{-\epsilon+o(1)}$ for
$T\le(1-\epsilon)\ell/(2\lambda)$ with fixed $0<\epsilon<1$.
\end{lemma}

\begin{theorem}[All-time direction bound]\label{th:late}
Assume $\ell/2\le d=o(\ell^2/(\log\ell)^{66})$.
This includes every fixed power $d=\ell^\gamma$, $1\le\gamma<2$.
Take $H$ from the second parameter row in \eqref{eq:pars}.
For a constant $c>0$ put $\delta_n=\exp(-cH\lambda^2)$.
With probability $1-O(d^8/n^2)$, simultaneously,
\begin{align}
 \sup_{t\ge0}\frac{|\langle \xt{t},\xs\rangle|^2}{\|\xt{t}\|^2}
 &\le\delta_n,\label{eq:cos}\\
 \inf_{\substack{t_j\in\mathbb N_0,\,a_j\in\R\\1\le j\le n}}
 \sum_j\|a_j \xt{t_j}_{I_j}-x_j^\star \xs_{I_j}\|^2
 &\ge \|\mathcal P M\|_F^2-\delta_n .\label{eq:col}
\end{align}
Zero iterates have cosine zero. The oracle may see the truth.
In particular the best squared factor error after arbitrary time selection
and scalar rescaling is at least $1-\delta_n$. The best squared full
matrix error for $a \xt{t}(\xt{t})\tr$ is at least $1-\delta_n^2$.
\end{theorem}
For the factor, minimization over a real multiplier subtracts the
squared cosine from one. For the matrix it subtracts its square, since
$\langle vv^\top,M\rangle_F=\langle v,\xs\rangle^2$ and
$\|vv^\top\|_F^2=\|v\|^4$. The columnwise infimum is measurable by
restricting each scalar to rational values and using countable times.
The missing baseline tends to one in probability since the expected removed
squared mass is at most $p+3/(n+2)$. A zero coefficient is allowed, so
strict separation above the baseline would be false for these oracles.

\subsection{Proof of Lemma~\ref{th:early}}
With probability $1-O(n^{-4})$, the maximum degree $\Delta\le32d$
and $\|\xs\|_\infty^2\le C\ell/n$ by binomial and Gaussian tails.
Condition on the graph, truth and initial absolute values.
Color the graph joining pairs at distance at most $2T$ greedily, using
at most $(1+\Delta)^{2T}$ colors. In one class the radius-$T$ balls
are disjoint. Flipping initial signs in one such ball negates the
corresponding row of $X_T$ and leaves all other rows of that class
unchanged, by locality and oddness of \eqref{eq:dirupdate}.
This also holds after restricting to any of the specified sets $I$.

For one restricted class, multiply the rows by fresh independent fair signs.
The resulting matrix has the same conditional law. Its column space has
an orthonormal basis obtained by multiplying any fixed orthonormal basis
of the pre-flip space by those signs. Conditional on that matrix before
the fresh flips, each basis coefficient against the restricted truth has
tail \citep{hoeffding} at most $2\exp(-u^2/(2\|\xs\|_\infty^2))$ at threshold $u$.
There are at most $n$ nonempty classes, $n+1$ restrictions and $T+1$
basis vectors per block. Take $u^2=C'\ell\|\xs\|_\infty^2$
and union bound. No joint independence across classes is needed.
Projection is measurable even when rank changes, by taking the
limit of $X(X^\top X+\alpha I)^{-1}X^\top$ as $\alpha\downarrow0$ for
the corresponding block $X$. The global restricted column space lies in the direct sum of these
block spaces, so the squared projection is at most the sum of the block
bounds. Least squares gives the first inequality and the same argument
column by column with weights $(x_j^\star)^2$ gives the second.
\hfill$\square$

\subsection{Two inputs from the sparse analysis}
Use the second row of Appendix~\ref{ap:trees} and the budget of
Appendix~\ref{ap:explicit}. In particular,
\[
 u=\lambda^{32}/\sqrt d,\quad
 J=\lceil16\lambda/(hu)\rceil,\quad
 N=J+\lceil220J\lambda/\log\lambda\rceil,\quad
 H=2N+20,\quad L=2H .
\]
In particular $L\lambda^2=o(\ell)$, $L\lambda^2=o(d)$,
$L/\sqrt d=O_h(\lambda^{-30})$, and $L/\lambda\to\infty$.
Use the following statistics of the unaltered trajectory:
\[
 B_t=\max_i|s_i^t|,\quad S_i(t)=\sum_{j\sim i}(s_j^t)^2,\quad
 R_t=\max_i |s_i^t|\sqrt{S_i(t)} .
\]
Both inputs below hold jointly except with probability $\law$.
\begin{enumerate}
\item The trigger in Appendix C, transferred in D with the budget of G,
has a bridge $o$ at some $m\le N+1$ with $|s_o^m|>1$ and
internal neighbor energy above $6/h$. All internal amplitudes then
increase relative to time $m$ by at least $2^{(3^j-1)/2}$ after $j$ steps.
Consequently
\begin{equation}\label{eq:R}
 R_L\ge\sqrt{6/h}\,2^{3^{L-N-1}-1}.
\end{equation}
Here the common internal growth follows from the escape criterion
\eqref{eq:escape-main} applied to \eqref{eq:fire}. Appendix D gives failure
at most $\exp(-n^{1-o(1)})$ for existence of such a trigger.
\item Except on a vertex set $S_0$ of size at most
$n\exp(-c_0 L\lambda^2)$, $|s_i^L|\le d^2$.
\end{enumerate}
For the second input use only the ordinary part of Lemma~\ref{lem:coarse} in Appendix B
with horizon $L$ in place of $H$. To detail this change, use depth $L+5$,
level weights with denominator $L$ and boxes with $L$ in place of $H$.
The Jacobian comparison uses $L^2\lambda/d=o(1)$ and
$L\sqrt{\lambda/d}=o(1)$. The ordinary induction uses
$L^2\lambda^2/d=o(1)$ and
$L(\sqrt{\lambda/d}+L\lambda/d)=o(1)$.
The tail union over $\exp(O(L\lambda))$ positions leaves failure
$\exp(-cL\lambda^2)$. A root need not itself pass the finer good-root
test. The coarse energy bound and the mark bound give
$d(s_i^t)^2\le\zeta_i^2+3htg_i^2$ on the raw ordinary ball.
No polynomial-probability exceptional mark test is imposed at this root.

The one-root coupling in D costs
$O(V^2d^2/n+Ve^{-cd})$, $V=(3d)^{L+8}$, negligible here.
On the raw passing ball the states in the shrinking domain and truth
are bounded by $d$, and degrees by $2d$. The two common Gaussian
normalization factors differ from one by at most $d^{-40(L+5)}$
outside an event of probability at most $4\exp(-cn d^{-80(L+5)})$ by chi-square concentration since
$L\lambda=o(\ell)$. The derivative row bound $d^{10}$ in Appendix C
then ensures perturbations below one through $L$ by induction on the
shrinking domain. Let $Z$ count raw passing balls, including the degree cutoff.
Then $\EE(n-Z)\le n\exp(-2c_0 L\lambda^2)$ for small $c_0$.
Apply \eqref{eq:tv} to their indicators with radius $L+5$, $L_0=1$,
$B_0=8V$ and $x=n\exp(-c_0 L\lambda^2)/2$. The passing test uses
only the raw marks and local degrees, so the same change bound applies.
Since $x=n^{1-o(1)}$ and $V=n^{o(1)}$, the probability that
$n-Z>n\exp(-c_0 L\lambda^2)$ is at most $\law$. The common normalization
cost is at most $4\exp(-cn d^{-80(L+5)})=\law$ up to constants in the exponent.
This establishes the second input. In particular
the horizon extension is only for ordinary balls, not a change to the
trigger construction.

\subsection{The size of the largest coordinate relative to the local product}
By binomial and spherical coordinate tails and $d\ge\ell/2$, we may
also impose, at cost $O(n^{-4})$, the bounds
$\Delta\le32d$, $\|\tau\|_\infty+B_0\le C$ and
$\|\xs\|_\infty^2\le C\ell/n$. Constants can depend on $h$.
In estimates below $K=d^{C_h}$ denotes a sufficiently large polynomial
bound, increased a fixed number of times if necessary.

Suppress time and let $a_i=|s_i|$, $B=\max a_i$ and $R=\max a_i\sqrt{S_i}$.
Equation \eqref{eq:dirupdate} gives
$|a_i^+-ha_iS_i|\le K B$ and $\max_i a_i S_i\le \sqrt{\Delta}BR$.
For the purely cubic map, at a maximizing vertex $i$,
\[
 h a_i S_i\left(\sum_{j\sim i} h^2 a_j^2 S_j^2\right)^{1/2}
 \ge h^2 a_i^3 S_i^{3/2}=h^2R^3
\]
since $S_j\ge a_i^2$. Perturbing the two factors costs at most
$K B^2(1+R)$ by the triangle inequality. Thus
\begin{equation}\label{eq:basic}
 B^+\le K B(1+R),\qquad R^+\ge h^2 R^3-K B^2(1+R).
\end{equation}
The coefficient $h^2$ in the second bound will be essential.

Define $W=\max(1,B/\sqrt{\max(1,B,R)})$. We claim
$W^+\le d^{C_h}W^2$. If $R\ge D\max(1,B)$ with
$D\ge 2\sqrt K/h$ polynomial, then $R^+\ge h^2R^3/2$ and
$W^+\le\max(1,B^+/\sqrt{R^+})\le d^{C_h}W$.
Otherwise $B\le D W^2$, $B^+\le d^{C_h}\max(1,B)^2$ and
$W^+\le\max(1,\sqrt{B^+})$, proving the claim. It follows that
$\log W_L\le C_h 2^L\lambda$.

Put $\mathcal D_L=(21/10)^L$. Since $3^{3/4}>21/10>2$,
\eqref{eq:R} implies $\log R_L\ge 200\mathcal D_L$ and
$\log W_L\le \mathcal D_L/100$ for large $n$.
If $B_L\ge R_L$ then $W_L\ge\sqrt{R_L}$, impossible.
Consequently $B_L/\sqrt{R_L}\le e^{\mathcal D_L/100}$.
Also $\mathcal D_L/\ell\to\infty$ because $L/\lambda\to\infty$ and $\ell\le2d$.

Restart the clock at $L$. In this section and the next, $R,B$ at
index $k$ refer to original time $L+k$. Set
\[
 y_i(k)=|s_i^{L+k}|/\sqrt{R_{L+k}},\quad
 U_k=\exp(\mathcal D_L/100+C_1 k\lambda),\quad
 \epsilon_k=\exp(-10\mathcal D_L\,2^k).
\]
Here $R_{L+k}$ always uses the original time index. For a sufficiently
large fixed $C_1$, simultaneously for all $k\ge0$,
\begin{align}
 \log R_{L+k}&\ge 100\mathcal D_L\,2^k,\qquad \|y(k)\|_\infty\le U_k,\label{eq:U}\\
 y_i(k+1)&\le(1+\epsilon_k)y_i(k)\sum_{j\sim i}y_j(k)^2+\epsilon_k,
 \qquad y_i(k)^2\sum_{j\sim i}y_j(k)^2\le1 .\label{eq:y}
\end{align}
Indeed, under \eqref{eq:U} the relative subtraction in \eqref{eq:basic}
is at most $2K U_k^2/(h^2 R_{L+k})\le\epsilon_k/4$.
Thus $R^+\ge h^2 R^3(1-\epsilon_k/4)\ge R^2$, and
$B^+/\sqrt{R^+}\le (4K/h)U_k\le U_{k+1}$.
Division by $\sqrt{R^+}$ controls the linear perturbation by
$2K U_k/(hR)\le\epsilon_k$, yielding \eqref{eq:y}.
The last inequality is exact by definition. A large coordinate by
itself would not give the required comparison between $B$ and $R$.
In particular, using $H$ in place of $L$ would leave $3^{H-N-1}$
smaller than $2^H$, which explains the longer ordinary-ball test. In particular,
\begin{equation}\label{eq:two}
 y_j(k)y_j(k+1)\le1+(1+U_k)\epsilon_k .
\end{equation}

\subsection{A small set that traps all subsequent mass}
\paragraph{Graph closure.}
With high probability every vertex set of size $m\le n d^{-10}$
spans fewer than $4m/3$ edges. For $m\le3$ the forbidden edge count is impossible.
For $m\ge4$ the union bound at size $m$ is at most
\[
 \binom{n}{m}\binom{\binom{m}{2}}{\lceil4m/3\rceil}p^{\lceil4m/3\rceil}
 \le [C d^{4/3}(m/n)^{1/3}]^m\le(Cd^{-2})^m .
\]
Summing the last bound from four gives $O(d^{-8})$. We retain the
dependence on $n$ for a stronger estimate. For $4\le m\le12$, the
first expression is $O(d^{m+\lceil m/3\rceil}n^{-\lceil m/3\rceil})$.
The terms with $m\le6$ total $O(d^8/n^2)$, and the others are
$n^{-3+o(1)}$ or smaller since $d\le\ell^2$. For
$13\le m\le\sqrt n$, sum the geometric bound with base
$Cd^{4/3}n^{-1/6}$ to get $n^{-13/6+o(1)}$. Above $\sqrt n$
the last bound sums to $o(n^{-3})$. This covers trajectory-dependent sets.
Start from $S_0$ and, while possible, add one outside vertex with two
neighbors inside, or add two adjacent outside vertices each having
a neighbor inside. Their inside neighbors may coincide. New edges number
at least $3/2$ times the number of new vertices. Hence the process
cannot reach $9|S_0|$ vertices, since at first passage its size is at most
$9|S_0|+1\le nd^{-10}$ and, writing $s=|S_0|$, its edge count
is at least $\lceil3(m-s)/2\rceil\ge\lceil4m/3\rceil$ for $m\ge9s$.
At $m=9s+1$ this requires at least $12s+2$ edges.
For an empty start no additions are needed.
Write $C$ for the resulting core, $P$ for its external neighborhood
and $F$ for all remaining vertices. Each vertex of $P$ has a unique
neighbor in $C$, and $P$ is independent. Every other neighbor of a vertex
in $P$ is in $F$.

\paragraph{The infinite-time estimate.}
Write $D=\mathcal D_L$, $b_k=\max_{i\in P}y_i(k)$ and
$f_k=\max_{i\in F}y_i(k)$, with empty maxima zero. We prove
\begin{equation}\label{eq:infty}
 b_k\le e^{-4D},\qquad f_k\le e^{-4D-kD}\qquad(k\ge0).
\end{equation}
Both initial maxima are at most $e^{-40D}$ by the ordinary-ball bound.
Equation \eqref{eq:y} gives $b_1\le e^{-30D}$.
While \eqref{eq:infty} holds up to $k$, the far estimate propagates since
\[
 f_{k+1}\le(1+\epsilon_k)\Delta e^{-8D} f_k+\epsilon_k
 \le e^{-4D-(k+1)D}.
\]
For $i\in P$ with unique core neighbor $j$, let
$A_k=(1+\epsilon_k)(y_j(k)^2+\Delta f_k^2)$.
Then $y_i(k+1)\le A_k y_i(k)+\epsilon_k$.
Whenever the far estimate holds at $k,k+1$, we have for large $n$
\begin{equation}\label{eq:sum}
 A_{k+1}A_k\le1+q_k,\qquad
 A_{k+1}\epsilon_k+\epsilon_{k+1}\le q_k,\qquad
 q_k=e^{-6D-kD}.
\end{equation}
In fact the leading product $y_j(k)^2y_j(k+1)^2$ is at most
$(1+(1+U_k)\epsilon_k)^2$ by \eqref{eq:two}.
The remaining terms before the factors $1+\epsilon$ cost at most
$2\Delta U_{k+1}^2 e^{-8D-2kD}+\Delta^2 e^{-16D-4kD}$.
For the additive term use $A_{k+1}\le 2(U_{k+1}^2+\Delta f_{k+1}^2)$.
Since $C_1\lambda=o(D)$ and $2^k\ge k+1$, these bounds give \eqref{eq:sum} uniformly.
Thus $b_{k+2}\le(1+q_k)b_k+q_k$.
For a direct induction, if $b_k\le1$ the last recurrence gives
$b_{k+2}\le b_k+2q_k$. Thus on either parity
\[
 b_k\le e^{-30D}+2\sum_{j<k}q_j<e^{-4D}.
\]
For clarity, at a first putative failure of the boundary estimate at
$k+2$, the far estimate is already valid through $k+1$, so this argument
is a finite induction with a summable bound. This proves \eqref{eq:infty}.
A one-step bound with a fixed multiplicative loss would not suffice.

\subsection{Returning to the original direction and the missing entries}
By definition $\max_i y_i^2\sum_{j\sim i}y_j^2=1$, so
$\max_i y_i\ge\Delta^{-1/4}$. This maximum is in $C$.
The norm of $y$ off $C$ is at most $\sqrt n e^{-4D}$ at every late time.
Let $C^+$ include $C$ and all its neighbors. Then
\[
 \|\xs_{C^+}\|^2\le (1+\Delta)|C|\|\xs\|_\infty^2
 \le C' d\ell e^{-c_0 L\lambda^2}.
\]
For $I=[n]$ or $I=I_j$ with $j\notin C^+$, the restriction retains
the entire core. Uniformly for $t\ge L$,
\[
 \frac{|\langle \xt{t}_I,\xs_I\rangle|}{\|\xt{t}_I\|}
 \le\|\xs_C\|+\Delta^{1/4}\sqrt n e^{-4D}.
\]
For $j\in C^+$ bound the squared projection onto any single column
direction by one and charge its weight $(x_j^\star)^2$.
For all earlier times use Lemma~\ref{th:early} with $T=L$,
where $b_L=n^{-1+o(1)}$. Summing the squared projections with
column weights $(x_j^\star)^2$ proves \eqref{eq:col} and taking the full
restriction proves \eqref{eq:cos}, after reducing $c$.
For a column $j$ the improvement over zero after least squares equals
$(x_j^\star)^2$ times the squared projection of $\xs_{I_j}$
onto the selected span. Thus taking a supremum separately in each
column is legitimate even for different, truth-dependent times.
The graph closure costs $O(d^8/n^2)$, the degree and Gaussian
bounds cost $O(n^{-3})$ for large constants, and the other exceptions
are $\law$ up to constants in the exponent. The proof even allows each column to choose between
an arbitrary linear combination through any prescribed
$T\ge L$, $T=o(\ell/\lambda)$, and one rescaled late iterate.
Indeed, apply Lemma~\ref{th:early} with $\max(T,L)$ in place of
$L$. This also handles prescribed $T<L$. It does not control
arbitrary signed combinations of many late iterates.
\hfill$\square$

\paragraph{Scope.}
The early projection proof uses locality and sign symmetry in addition to degree and truth bounds. Theorem~\ref{th:late}
uses the two indicated inputs from Appendices B--D and G, with the ordinary
estimate rerun for twice the original horizon. Neither theorem changes
the update or covers a trajectory renormalized between steps.

\section{Further comparisons with prior work}\label{ap:literature}

\paragraph{Observation models and identifiability.}
Convex relaxation gives exact completion guarantees under suitable
incoherence and sampling conditions \citep{crecht,ctao}.
\citet[Theorem 1]{gamarnik} obtain approximate Frobenius recovery
by thresholded alternating minimization using a union of independent
random regular bipartite graphs. Their accuracy parameter and sampling
scheme matter when comparing sample counts. In the symmetric rank-one
model, \citet[Lemmas 9--10]{workers} relate identification to odd cycles.
Theorem 11 of that paper proves convergence of projected GD for a positive truth
and positive start under the stated graph and step conditions.
Changing coordinates by the signs of our truth makes it positive but
leaves the independent initial direction uniform. The probability that
the transformed start has a common sign is $2^{1-n}$.

\paragraph{Scale and alignment.}
\citet[Theorem 3.1, (8), and Corollary 3.2]{kim} analyze GD on a fixed symmetric mask that samples the diagonal too. For a unit signal with $\mu=n\|\xs\|_\infty^2$, their Theorem 3.1 assumes $np\gtrsim\mu^5\log^{22}n$ and a Gaussian start of root mean square norm $\beta_0\lesssim(p/(\mu^5\log^{26}n))^{1/4}$. Their analysis gives entry into a local basin and subsequent geometric error bounds, allowing noise. The ratio of cubic to linear gradient terms changes by $r^2$ under rescaling by $r$.

\citet[Condition 1 and Theorems 2--3]{fattahi} use small initialization and a symmetrized operator from independently sampled entries. In their notation the Gaussian part of Lemma 1 takes $d/2\le r'\le d$,
where $d$ is the ambient dimension and $r'$ the search rank. In our
notation the ambient dimension is $n$ and the search rank is one.
Condition 3 of that paper samples ordered entries independently and
Section 2 symmetrizes the resulting operator. For rank one with unit signal, their Theorem~3 uses initial scale $\asymp 1/n$ and step $\asymp\mu/\sqrt{np}$ in their normalization. Our two orientations share
one Bernoulli variable and the diagonal is always absent. Appendix H permits fixed initial norms in $(0,1]$ for divergence, with radius-dependent constants.

\paragraph{What changes when the initial norm is large?}
\citet{largeinit} study large random starts for the fully observed
objective $\|\Sigma-XX^\top\|_F^2$. For one column, the cubic gradient
term there is proportional to $\|x\|_2^2 x$. A single scalar thus measures
the strength of the damping across all coordinates. In \eqref{eq:update}
the corresponding coefficient is $Q_i(x)$ and can vary across rows.
This distinction is essential for the trigger in Appendix C.

\paragraph{Information available at initialization.}
For the rank-one comparison in Table~\ref{tab:starts} we take unit signal, no noise and exact search rank. We report sampling conditions under each source's own step convention. The spectral start in \citet[Algorithm 2 and Theorem 2]{spectral} uses the observations to form the initial subspace. In asymmetric completion,
\citet{asymgd} analyze unregularized GD with a spectral start by
leave-one-out estimates. This shows why removing an explicit penalty
and removing the initial estimate are separate changes.
\citet{cai} study Riemannian methods with multiscale residual initialization. These methods use information absent from an independent start.

\paragraph{Incoherence and the sampling model.}
\citet{incoherent} study the dependence of convex recovery on
incoherence. \citet{metric} propose a complexity measure for generalized
rank-one completion that takes the target and the weights into account.
In our construction the maximum entry alone cannot certify that enough
large entries occur in one neighborhood. The probability calculation
in Appendix C uses the joint law of the marks before normalization.

\paragraph{Geometry and dynamics.}
\citet{yalcin} construct tractable instances with many spurious minima.
\citet{ge} analyze a regularized landscape, and \citet[Appendix A]{cheng}
exhibit failures under semi-random sampling. Here the graph has independent
edges and failure occurs by escape. \citet{bai} relate connectivity to
invariant sets for gradient flow in two-factor models. In our model a
connected graph with an odd cycle ensures uniqueness for nonzero coordinates
but can still support discrete instability.

\citet[Theorem 1]{chenphase} prove convergence for phase retrieval with
Gaussian measurements and an independent Gaussian start of order-one norm.
Each measurement mixes coordinates, whereas a product involves only two.
\citet[Theorems 1--2]{bodin} track overlap and cost under spherical gradient
flow in additive noise. Proposition~\ref{thm:paired} separates initial
loss progress from eventual recovery in the discrete setting.

\paragraph{Relation to the preliminary version.}
The preliminary version \citep[Theorems 1 and 2]{zhang2026} establishes, at $\eta=1/64$, divergence
and no hit for $\ell/2\le d\le\ell^{1+\delta}$ with small $\delta>0$
and recovery for $d\ge\ell^{100}$ with sign given by the initial projection.
Theorems~\ref{thm:lower} and~\ref{thm:upper} cover all fixed steps in
$(0,1/64]$. At $1/64$ we retain the earlier time, accuracy and contraction
factor for $d\ge K\ell^2\log\ell$ without prescribing the sign.
Appendix~J rules out directional recovery in the sparse range even with
oracle selection of the iterate.

\paragraph{Why the earlier estimates stop short.}
In the notation of \citet[Appendix A.1]{zhang2026}, the center scale
is proportional to $1/\max(d/\ell,D_0)$ for fixed $D_0$.
The proof requires $u^{-1},k$ and the exploration radius to be at
most $d^\zeta$ for a small fixed $\zeta<1/100$.
At $d=\ell^\gamma$ with $1<\gamma<2$, the inverse scale grows as
$d^{1-1/\gamma}$, which violates that restriction near two.
This is a limitation of the estimates. The present construction allows
$H$ close to $\sqrt d$ by using depth-dependent weights and subtracting
the detached child response before summing errors. It also controls
the bridge multiplier using a control vertex. A lower bound on one coordinate supplies no upper bound on the mass
elsewhere, which is why Appendix J uses a separate graph argument.

The earlier dense proof controls a family of truncated updates for
fixed paths of the damping coefficients. Here we vary one initial
projection, match the terminal signal and bound the induced change on
the deleted row separately. The resulting small-diameter bound controls
the probability of remaining weak. It does not locate the dividing
initial projection between the two signs relative to zero.
Thus the sign agreement in the earlier high-density theorem remains
a separate guarantee. No such agreement is asserted throughout the
new recovery range.


\begin{thebibliography}{25}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Bai et~al.(2025)Bai, Zhao, and Zhang]{bai}
Zhiwei Bai, Jiajie Zhao, and Yaoyu Zhang.
\newblock Connectivity shapes implicit regularization in matrix factorization
  models for matrix completion, 2025.
\newblock arXiv:2405.13721v2.

\bibitem[Bandeira and {van Handel}(2016)]{bvh}
Afonso~S. Bandeira and Ramon {van Handel}.
\newblock Sharp nonasymptotic bounds on the norm of random matrices with
  independent entries.
\newblock \emph{Annals of Probability}, 44:\penalty0 2479--2506, 2016.

\bibitem[Bodin and Macris(2021)]{bodin}
Antoine Bodin and Nicolas Macris.
\newblock Rank-one matrix estimation: analytic time evolution of gradient
  descent dynamics.
\newblock In \emph{Proceedings of Thirty Fourth Conference on Learning Theory},
  volume 134 of \emph{Proceedings of Machine Learning Research}, pages
  635--678. PMLR, 2021.
\newblock URL \url{https://proceedings.mlr.press/v134/bodin21a.html}.

\bibitem[Cai et~al.(2026)Cai, Lu, and You]{cai}
Jian-Feng Cai, Xiliang Lu, and Juntao You.
\newblock Near-optimal nonconvex matrix completion, 2026.
\newblock arXiv:2609.17048v1.

\bibitem[Cand{\`e}s and Recht(2009)]{crecht}
Emmanuel~J. Cand{\`e}s and Benjamin Recht.
\newblock Exact matrix completion via convex optimization.
\newblock \emph{Foundations of Computational Mathematics}, 9:\penalty0
  717--772, 2009.

\bibitem[Cand{\`e}s and Tao(2010)]{ctao}
Emmanuel~J. Cand{\`e}s and Terence Tao.
\newblock The power of convex relaxation: {Near-Optimal} matrix completion.
\newblock \emph{IEEE Transactions on Information Theory}, 56\penalty0
  (5):\penalty0 2053--2080, 2010.

\bibitem[Chen et~al.(2024)Chen, Chen, Elmasri, and Sun]{largeinit}
Hengchao Chen, Xin Chen, Mohamad Elmasri, and Qiang Sun.
\newblock Gradient descent in matrix factorization: Understanding large
  initialization, 2024.
\newblock arXiv:2305.19206v2.

\bibitem[Chen(2015)]{incoherent}
Yudong Chen.
\newblock Incoherence-optimal matrix completion.
\newblock \emph{IEEE Transactions on Information Theory}, 61\penalty0
  (5):\penalty0 2909--2923, 2015.

\bibitem[Chen et~al.(2019)Chen, Chi, Fan, and Ma]{chenphase}
Yuxin Chen, Yuejie Chi, Jianqing Fan, and Cong Ma.
\newblock Gradient descent with random initialization: fast global convergence
  for nonconvex phase retrieval.
\newblock \emph{Mathematical Programming}, 176:\penalty0 5--37, 2019.

\bibitem[Cheng and Ge(2018)]{cheng}
Yu~Cheng and Rong Ge.
\newblock Non-convex matrix completion against a semi-random adversary.
\newblock In \emph{Proceedings of the 31st Conference on Learning Theory},
  volume~75 of \emph{Proceedings of Machine Learning Research}, pages
  1362--1394. PMLR, 2018.
\newblock URL \url{https://proceedings.mlr.press/v75/cheng18b.html}.

\bibitem[Freedman(1975)]{freedman}
David~A. Freedman.
\newblock On tail probabilities for martingales.
\newblock \emph{Annals of Probability}, 3:\penalty0 100--118, 1975.

\bibitem[Gamarnik et~al.(2017)Gamarnik, Li, and Zhang]{gamarnik}
David Gamarnik, Quan Li, and Hongyi Zhang.
\newblock Matrix completion from {$O(n)$} samples in linear time.
\newblock In \emph{Proceedings of the 2017 Conference on Learning Theory},
  volume~65 of \emph{Proceedings of Machine Learning Research}, pages 940--947.
  PMLR, 2017.
\newblock URL \url{https://proceedings.mlr.press/v65/gamarnik17a.html}.

\bibitem[Ge et~al.(2016)Ge, Lee, and Ma]{ge}
Rong Ge, Jason~D. Lee, and Tengyu Ma.
\newblock Matrix completion has no spurious local minimum.
\newblock In \emph{Advances in Neural Information Processing Systems},
  volume~29, 2016.

\bibitem[Hoeffding(1963)]{hoeffding}
Wassily Hoeffding.
\newblock Probability inequalities for sums of bounded random variables.
\newblock \emph{Journal of the American Statistical Association}, 58:\penalty0
  13--30, 1963.

\bibitem[Jain et~al.(2013)Jain, Netrapalli, and Sanghavi]{jain}
Prateek Jain, Praneeth Netrapalli, and Sujay Sanghavi.
\newblock Low-rank matrix completion using alternating minimization.
\newblock In \emph{Proceedings of the 45th Annual ACM Symposium on Theory of
  Computing}, pages 665--674. ACM, 2013.

\bibitem[Keshavan et~al.(2010)Keshavan, Montanari, and Oh]{kes}
Raghunandan~H. Keshavan, Andrea Montanari, and Sewoong Oh.
\newblock Matrix completion from a few entries.
\newblock \emph{IEEE Transactions on Information Theory}, 56\penalty0
  (6):\penalty0 2980--2998, 2010.

\bibitem[Kim and Chung(2023)]{kim}
Daesung Kim and Hye~Won Chung.
\newblock Rank-1 matrix completion with gradient descent and small random
  initialization.
\newblock In \emph{Advances in Neural Information Processing Systems},
  volume~36, 2023.
\newblock arXiv:2212.09396.

\bibitem[{Le Cam}(1960)]{lecam}
Lucien {Le Cam}.
\newblock An approximation theorem for the {Poisson} binomial distribution.
\newblock \emph{Pacific Journal of Mathematics}, 10:\penalty0 1181--1197, 1960.

\bibitem[Ma et~al.(2020{\natexlab{a}})Ma, Wang, Chi, and Chen]{spectral}
Cong Ma, Kaizheng Wang, Yuejie Chi, and Yuxin Chen.
\newblock Implicit regularization in nonconvex statistical estimation: Gradient
  descent converges linearly for phase retrieval, matrix completion, and blind
  deconvolution.
\newblock \emph{Foundations of Computational Mathematics}, 20:\penalty0
  451--632, 2020{\natexlab{a}}.
\newblock arXiv:1711.10467.

\bibitem[Ma and Fattahi(2024)]{fattahi}
Jianhao Ma and Salar Fattahi.
\newblock Convergence of gradient descent with small initialization for
  unregularized matrix completion.
\newblock In \emph{Proceedings of Thirty Seventh Conference on Learning
  Theory}, volume 247 of \emph{Proceedings of Machine Learning Research}, pages
  3683--3742. PMLR, 2024.
\newblock URL \url{https://proceedings.mlr.press/v247/ma24a.html}.

\bibitem[Ma et~al.(2020{\natexlab{b}})Ma, Olshevsky, Szepesvari, and
  Saligrama]{workers}
Yao Ma, Alex Olshevsky, Csaba Szepesvari, and Venkatesh Saligrama.
\newblock Gradient descent for sparse rank-one matrix completion for
  crowd-sourced aggregation of sparsely interacting workers.
\newblock \emph{Journal of Machine Learning Research}, 21\penalty0
  (133):\penalty0 1--36, 2020{\natexlab{b}}.
\newblock URL \url{https://www.jmlr.org/papers/v21/19-359.html}.

\bibitem[Yalcin et~al.(2021)Yalcin, Zhang, Lavaei, and Sojoudi]{yalcin}
Baturalp Yalcin, Haixiang Zhang, Javad Lavaei, and Somayeh Sojoudi.
\newblock Factorization approach for low-complexity matrix completion problems:
  Exponential number of spurious solutions and failure of gradient methods,
  2021.
\newblock arXiv:2110.10279.

\bibitem[Zhang(2026)]{zhang2026}
Chengzong Zhang.
\newblock When does fixed-step gradient descent diverge in rank-one matrix
  completion?
\newblock Zenodo preprint, version 1.0, 2026.
\newblock
  \href{https://doi.org/10.5281/zenodo.25298060}{doi:10.5281/zenodo.25298060}.

\bibitem[Zhang et~al.(2024)Zhang, Yalcin, Lavaei, and Sojoudi]{metric}
Haixiang Zhang, Baturalp Yalcin, Javad Lavaei, and Somayeh Sojoudi.
\newblock A new complexity metric for nonconvex rank-one generalized matrix
  completion.
\newblock \emph{Mathematical Programming}, 207:\penalty0 227--268, 2024.
\newblock \doi{10.1007/s10107-023-02008-5}.

\bibitem[Zhang et~al.(2025)Zhang, Chen, Li, Pang, and Gong]{asymgd}
Xu~Zhang, Shuo Chen, Jinsheng Li, Xiangying Pang, and Maoguo Gong.
\newblock Global convergence analysis of vanilla gradient descent for
  asymmetric matrix completion, 2025.
\newblock arXiv:2508.09685v1.

\end{thebibliography}
\end{document}